\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Weibel Instability Threshold Proven Exact at Every Amplitude for Equal-Temperature Plasma Beams},
  pdfauthor={Dave Goel}
}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.2ex plus .4ex minus .2ex}{-.7em}{\normalfont\bfseries}}
\makeatother
\dimen\footins=9.2in

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\Avg}[1]{\Big\langle #1\Big\rangle}
\newcommand{\EM}{\mathcal E}
\newcommand{\FE}{\mathcal F}
\newcommand{\Eg}{\mathbb E_g}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\title[Weibel Threshold at Every Amplitude]{Weibel Instability Threshold Proven Exact at Every Amplitude for Equal-Temperature Plasma Beams}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25525234}{December 22, 2026, 11:56 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/KKVMQ.CRSNT}{mathpreprints.org/KKVMQ.CRSNT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Counter-streaming electron beams generate magnetic fields through the Weibel instability. Linear theory gives a critical wavelength, and only longer waves grow. Can a strong disturbance make shorter waves grow? We prove that for thermal beams of one temperature, the same along and across them, the linear threshold is exact at every amplitude: if every wave that fits in the periodic box is shorter than the critical length, the field energy stays below a fixed multiple of the initial free energy, which measures the disturbance, for as long as the solution exists. We assume collisionless electrons, fixed ions, no net current, no variation along the beams, a common temperature parameter in the frame of the box, and initial canonical momenta distributed as in the uniform beams. The result holds in one dimension and, with a modified bound, in two, where the proof uses a new entropy inequality on the torus and is partly computer-assisted; some cases with very fast unsymmetric relativistic beams remain open there. Beams colder along the drift can be linearly stable at every wavelength in this geometry and still have states that stay magnetized.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/KKVMQ.CRSNT}{mathpreprints.org/KKVMQ.CRSNT} and \href{https://github.com/david44hello/paper_weibel_threshold_every_amplitude/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-22, 11:54 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25525234}{doi:10.5281/zenodo.25525234} (latest \href{https://doi.org/10.5281/zenodo.25525233}{25525233}) \textperiodcentered{} \href{https://github.com/david44hello/paper_weibel_threshold_every_amplitude/tree/v1}{GitHub v1} \textperiodcentered{} \href{https://mathpreprints.org/KKVMQ.CRSNT/mv1/}{mv1}
\item \textbf{2026-12-23, 11:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25563816}{doi:10.5281/zenodo.25563816} \textperiodcentered{} \href{https://github.com/david44hello/paper_weibel_threshold_every_amplitude/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 05:48 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25589544}{doi:10.5281/zenodo.25589544} \textperiodcentered{} \href{https://github.com/david44hello/paper_weibel_threshold_every_amplitude/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{{\fontsize{7.4}{9}\selectfont Lean 4 source: \url{https://github.com/david44hello/paper_weibel_threshold_every_amplitude/tree/main/lean}}}

\section{Introduction}\label{sec:intro}

A plasma whose particles move faster along one direction than along the others can turn part of that motion into magnetic field. Weibel~\cite{Weibel1959} found the instability for anisotropic velocity distributions and Fried~\cite{Fried1959} explained it for counter-streaming beams, where the current breaks up into filaments. It is a leading candidate for the origin of the magnetic fields in gamma-ray burst shocks~\cite{MedvedevLoeb1999}, and its ion-driven form has been seen in colliding laser-produced plasmas~\cite{Huntington2015}. Work on its nonlinear saturation, both analytical and numerical, goes back to the 1970s~\cite{Davidson1972}.

We consider only waves whose wavevector is perpendicular to the beams, and all statements about stability in this paper are about these waves. We leave out the two-stream instability, whose waves vary along the beams, and oblique waves. For perpendicular waves linear theory gives a sharp threshold: exactly the waves longer than a critical length are unstable. It says nothing about large disturbances. In many systems, shear flow being the best known, finite disturbances grow well inside the linearly stable range. Can a strong enough seed make a linearly stable collisionless plasma filament? We measure growth by the field energy, and ask whether it stays below a bound that is fixed by the initial disturbance and tends to zero with it. For beams of one temperature it does, apart from one case in two dimensions that we leave open.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/threshold_map.pdf}
\caption{What linear theory decides and what this paper proves, for beams of one temperature in one dimension. Linear theory is about disturbances of vanishing size. We prove that on the stable side the field energy is at most a multiple of the initial free energy $\FE$, which measures the disturbance. The multiple is shown beside the dashed lines (Theorem~\ref{thm:one}). It grows without limit towards the threshold, and the threshold itself is not covered. In two dimensions the threshold is the same, with another measure of the disturbance, except for one case that stays open (Open Question~1 in Section~\ref{sec:scope}). The canonical momenta of the initial state are distributed as in the uniform beams.}\label{fig:map}
\end{figure}

\paragraph{The answer for beams of one temperature.} We consider electrons without collisions, fixed ions, and fields that do not vary along the beams. Let thermal beams of one temperature $T$, the same along and across the beams, drift along the $z$ axis with velocities $V$, without net current, and let $k$ be the wavenumber of the longest wave that fits in a one-dimensional box. For relativistic beams $T$ is a parameter of their distribution in the frame of the box (Section~\ref{sec:one}). Linear theory finds growing modes if and only if $(kc/\omega_p)^2<m\avg{V^2}/T$. We prove that on the other side, where linear theory finds none,
\begin{equation*}
\text{field energy at any time}\ \le\ \frac{\FE}{1-\alpha},\qquad \alpha=\frac{m\avg{V^2}/T}{(kc/\omega_p)^2}<1,
\end{equation*}
for as long as the solution exists (Theorem~\ref{thm:one}). Here $\FE$ is the \emph{free energy} of the initial state: its energy above that of the uniform plasma, corrected for the initial entropy. If the plasma starts without a magnetic field, $\FE$ is the energy of the initial electric field plus $T$ times the relative entropy of the electrons with respect to the uniform plasma. Thus $\FE$ measures the disturbance. It need not be small, and the bound tends to zero with it. The initial state is arbitrary, except that its canonical momenta, defined below, are distributed as in the uniform beams. An initial magnetic field changes this distribution; for uniform nonrelativistic beams it adds to $\avg{V^2}$ (Theorem~\ref{thm:one}(b)). See Figure~\ref{fig:map}.

The reason is that nothing varies along the beams. Every electron therefore keeps its canonical momentum, the sum of its momentum along $z$ and a multiple of the vector potential, and the beams can feed the field only by crowding together electrons of equal canonical momentum. The flow in phase space preserves volume, so electrons that are crowded in space must spread over more momenta across the beams. Because this spread costs kinetic energy (we call it heating, though there are no collisions), only part of the released drift energy is left for the field. A magnetic field with a given vector potential costs more energy the shorter its wave is, and for waves shorter than the critical length what is left is less than the energy of the field. In short, let $G$ be the most free energy that the electrons can release in a given magnetic field. Then the field energy is at most $\FE+G$ (Proposition~\ref{prop:free}). In one dimension an inequality of Lebedev and Milin from the theory of univalent functions shows that $G$ is at most $\alpha$ times the magnetic energy, and the two facts together give the bound above. At the linear threshold $\alpha=1$, and the balance breaks even.

By an \emph{exact threshold} we mean two statements with the same condition: on one side a bound on the field energy at any amplitude, on the other growing modes of the linearized equations. The case of equality is not covered, and we do not prove that nonlinear solutions grow on the unstable side.

\paragraph{Beams colder along the drift.} If the beams are colder along the drift than across it, a linearly stable plasma need not be in its state of lowest free energy. Take two beams that are cold along the drift, with the drift velocities $-0.3$ and $3$ in units of the thermal velocity across them, and with densities in the ratio $10:1$. This plasma has no growing mode at any wavelength, and yet it has magnetized states of \emph{negative} free energy, in which the fast beam is pinched into sheets by its own magnetic field (Proposition~\ref{prop:pinch}). In a solution that starts from such a state the magnetic energy never falls below a positive constant for as long as the solution exists, while small enough disturbances of the uniform plasma stay small (Proposition~\ref{prop:persist}). We do not prove that a disturbance of the unmagnetized plasma can lead to such a state. In a simulation, a strong disturbance without a magnetic field did leave this plasma magnetized for as long as we followed it (Section~\ref{sec:sims}).

If the mean square momentum is large enough, the linear threshold is exact again. In one dimension and without relativity this holds for \emph{every} distribution of the canonical momentum along the beams that has no net current and whose mean square is at least $\frac32\,mT$, with $T$ the temperature across the beams. The number $\frac32$ is optimal (Theorem~\ref{thm:allg}).

\paragraph{Results.} The paper proves the following; Table~\ref{tab:scope} in Section~\ref{sec:scope} collects the hypotheses.
\begin{enumerate}[leftmargin=*,nosep,topsep=3pt]
\item \textbf{One dimension} (Theorem~\ref{thm:one}). The bound above, for nonrelativistic and for relativistic beams. For nonrelativistic beams a magnetic seed is allowed; its mean square then enters the condition.
\item \textbf{The bound is optimal} (Theorem~\ref{thm:sharp}). Take any beam mixture with nonzero mean square drift, any stable wavelength and any $\delta>0$. We construct initial states without a magnetic field, as close to the uniform state as we like, such that every symmetric solution that starts there and exists long enough reaches at least the fraction $1-\delta$ of the bound.
\item \textbf{All wavelengths} (Theorem~\ref{thm:all}). If the momentum distribution along the beams is narrow enough, the field energy never exceeds $\FE$, at any wavelength. If not, every sufficiently long box has states of negative free energy.
\item \textbf{Two dimensions} (Theorems~\ref{thm:two} and~\ref{thm:relbox}). In every rectangular box in the plane across the beams we prove a bound of the same kind under the same condition; it also contains the initial entropy at each canonical momentum. This covers nonrelativistic beams, relativistic beams with a symmetric drift distribution, and, with computer assistance, all relativistic beams with drifts up to $0.9$ of the speed of light. The case of relativistic beams that are unsymmetric \emph{and} faster than $0.9\,c$ remains open, unless one side of the box is at least $\pi/2$ times the other.
\item \textbf{A new entropy inequality on the torus} (Theorem~\ref{thm:torus}). For every probability density $p$ on the square torus, $\tfrac12\sum_{k\neq0}|\hat p_k|^2/|k|^2\le D+\tfrac12D^2$, where $D$ is the entropy of $p$ relative to the uniform density. The coefficient of $D$ is optimal, and it fixes the threshold in two dimensions.
\item \textbf{Beams colder along the drift} (Theorems~\ref{thm:cold} and~\ref{thm:allg}). In one dimension and without relativity the linear threshold is still exact if every beam is fast enough, and also if the mean square momentum has the size named above. If neither holds, it can fail.
\end{enumerate}

\paragraph{Known results.} Earlier work answers two neighbouring questions: which plasmas are stable against small disturbances, and how much field an unstable plasma can develop. We ask whether a large disturbance can make linearly stable wavelengths grow.

\emph{Small disturbances.} Lin and Strauss derived a sharp linear stability criterion for equilibria of the relativistic Vlasov--Maxwell system whose distribution falls with the particle energy and which depend on one space variable or have cylindrical symmetry~\cite{LinStrauss2007a,LinStrauss2008}. In one space dimension it also decides nonlinear stability against small disturbances, for a class of purely magnetic equilibria~\cite{LinStrauss2007b}. Guo had earlier found stable equilibria in one dimension with new invariants~\cite{Guo1997}, and a sufficient condition for stability in bounded domains with a symmetry~\cite{Guo1999}. The nonlinear results extend the energy--Casimir method~\cite{Holm1985}. The conservation of canonical momentum along a symmetry has been used in the linear stability theory of plasmas since Pfirsch~\cite{Pfirsch1962} and Schindler \emph{et al.}~\cite{Schindler1973}, and Morrison and Pfirsch~\cite{MorrisonPfirsch1990} computed the free energy of Vlasov--Maxwell equilibria for small variations that respect all constraints of the dynamics.

\emph{Disturbances of any size.} The general tool is the available energy of Gardner~\cite{Gardner1963}: because phase-space volume is conserved, a plasma can release at most the energy difference from its monotone rearrangement. Helander and co-workers~\cite{Helander2017,Helander2020,Kolmes2020,HelanderMackenbach2024} sharpened this idea by also holding adiabatic invariants fixed. We follow this strategy with the canonical momentum along the beams as the constraint. It is conserved exactly by symmetry, with no adiabatic assumption, and it ties the energy that can be released to the wavelength. For a uniform plasma Gardner's bound does not depend on the size of the box, so by itself it cannot contain a threshold in wavelength.

Bounds on the energy of growing fields from the conservation of total energy and entropy are known as Fowler's method; Davidson and Yoon~\cite{DavidsonYoon1989}, who treated relativistic electrons, credit it to~\cite{Fowler1963}. Davidson and Hammer~\cite{DavidsonHammer1971} derived a second energy constant for transverse electromagnetic instabilities at any amplitude, and Davidson and Tsai~\cite{DavidsonTsai1973} used both constants to bound the magnetic energy of unstable anisotropic plasmas. Lemons, Winske and Gary~\cite{LemonsWinskeGary1979} and Lemons and Winske~\cite{LemonsWinske1980} described the nonlinear stage of the Weibel instability by canonical distributions that evolve quasi-statically. Nechaev \emph{et al.}~\cite{Nechaev2023} derived from the energy invariants a relation between the magnetic energy, its dominant wavenumber and the anisotropy at the nonlinear stage. For a plasma in an external magnetic field, Emelyanov and Kocharovsky~\cite{EmelyanovKocharovsky2025} recently predicted that small-scale Weibel turbulence can make linearly stable long waves grow; our plasma has no external field.

\emph{The inequality.} In another field, Mun and Rosenzweig~\cite{MunRosenzweig2026} used the Lebedev--Milin inequality to show for a class of mean-field free energies on the circle that the uniform distribution is the global minimizer up to its linear threshold. Their free energy contains one density with a pair interaction; here there is one density for each canonical momentum, and all of them are coupled by the electromagnetic field.

\section{Setting and the free-energy inequality}\label{sec:setting}

Both the canonical momentum $P$ along the beams and the entropy of the electrons at each $P$ are conserved. Here we use both to bound the field energy by the initial free energy plus the free energy $G[A]$ that the electrons can release in a potential $A$ (Proposition~\ref{prop:free}). In the rest of the paper we compare $G[A]$ with the magnetic energy of $A$.

\paragraph{Equations.} We use units with electron mass, electron charge and the speed of light equal to one. The ions are a fixed uniform background. All fields and densities depend on a position $x$ in a periodic box of dimension one or two, and on time. The remaining direction $z$ is ignorable. There is no imposed field and no net magnetic flux, so the potential $A(x,t)=A_z$ is periodic. Write $w$ for the momentum across $z$ (one or two components if the box has one dimension, two if it has two), $p$ for the kinetic momentum along $z$, and
\begin{equation}
P=p+A(x,t)
\end{equation}
for the canonical momentum along $z$. The sign of $A$ is chosen to absorb the electron charge: the magnetic field perpendicular to $z$ is $-\nabla\times(A\hat z)$, and $E_z=\partial_tA$. The kinetic energy is
\begin{equation}
\eps(w,p)=\tfrac12\big(|w|^2+p^2\big)\ \text{(nonrelativistic)}\qquad\text{or}\qquad \eps(w,p)=\sqrt{1+|w|^2+p^2}-1\ \text{(relativistic)}.
\end{equation}
Spatial averages are written $\avg{\cdot}$. Energies are per electron. Here $\lambda=c/\omega_p$ is the skin depth for the mean density in the frame of the box, and $\EM(t)$ is the total electromagnetic energy. It contains the magnetic part $\tfrac{\lambda^2}{2}\avg{|\nabla A|^2}$ and the electric part $\tfrac{\lambda^2}2\avg{(\partial_tA)^2}$ of $A$, and the energy of the electric field in the plane of $x$ and of the magnetic field along $z$.

Let $f$ be the density of the electrons in phase space, first as a function of $x$, the kinetic momentum $\mathbf p=(w,p)$ and $t$; later we use $P$ in place of $p$. With $\mathbf v=\nabla_{\mathbf p}\eps$ the equations are
\begin{equation}\label{eq:VM}
\begin{gathered}
\partial_tf+\mathbf v\cdot\nabla_xf-(\mathbf E+\mathbf v\times\mathbf B)\cdot\nabla_{\mathbf p}f=0,\\
\partial_t\mathbf B=-\nabla\times\mathbf E,\qquad\lambda^2(\partial_t\mathbf E-\nabla\times\mathbf B)=\int\mathbf vf\dd\mathbf p,\qquad\lambda^2\nabla\cdot\mathbf E=1-\int f\dd\mathbf p,\qquad\nabla\cdot\mathbf B=0 .
\end{gathered}
\end{equation}

\paragraph{Conserved quantities.} Since $z$ is ignorable, $P$ is constant along every orbit. Hence the distribution $g(\mathrm dP)$ of canonical momentum is constant in time. Let $\rho_P(x,w,t)$ be the density of the electrons with canonical momentum $P$, normalized by $\avg{\int\rho_P\dd w}=1$, and write $\Eg$ for the average over $g$. The particle measure is thus $g(\mathrm dP)\,\rho_P\dd w$, averaged over $x$. At fixed $P$ the orbit map in $(x,w)$ preserves volume. A \emph{classical solution} is one with continuously differentiable $\rho_P$, for $g$-almost every $P$, and fields, and with enough decay in momentum for the following conservation laws. This includes beams that are cold along $z$, for which $g$ consists of point masses. For each $P$,
\begin{equation}\label{eq:casimir}
S_P(t)=\Avg{\int\rho_P\ln\rho_P\dd w}\quad\text{is constant,}
\end{equation}
and the total energy is constant. In the usual sense of the word $-S_P$ is the entropy at $P$. The upper bounds on the field energy only use that the total energy and each $S_P$ do not increase; in one dimension it is enough that $\Eg S_P$ does not increase. (Proposition~\ref{prop:persist}(b) also uses that the magnetic energy is continuous in time.) We assume throughout that the solution exists on the time interval considered and that energies and entropies are finite. Global weak solutions exist under integrability conditions on the initial density~\cite{DiPernaLions1989}, which exclude cold beams, and they are not known to have all these properties; for smooth solutions of the relativistic equations with one space and two momentum dimensions see~\cite{GlasseySchaeffer1990}. The initial fields, electric and magnetic, are arbitrary within Maxwell's constraints.

\paragraph{Free energy.} Let $K$ be the kinetic energy. Fix $b>0$ and put $Z(p)=\int e^{-b\eps(w,p)}\dd w$. The reference state has $\rho_P=e^{-b\eps(w,P)}/Z(P)$, uniform in $x$, no fields, and the given $g$. The \emph{free energy} of the initial state is
\begin{equation}\label{eq:budget}
\FE=\EM(0)+K(0)+\frac1b\,\Eg\big[S_P(0)+\ln Z(P)\big]
\end{equation}
measured from the reference state. If $A(x,0)=0$, then
\begin{equation}\label{eq:H0}
\FE=\EM(0)+\frac{H_0}b,\qquad H_0=\Eg\Avg{\int\rho_P(0)\,\ln\!\frac{\rho_P(0)\,Z(P)}{e^{-b\eps(w,P)}}\dd w}\ \ge\ 0,
\end{equation}
where $H_0$ is the relative entropy of the initial state with respect to the reference state. In particular $\FE=\EM(0)$ if the electrons start in the reference state and only the electric field is disturbed. For a periodic potential $A$ let
\begin{equation}\label{eq:gain}
G[A]=\frac1b\,\Eg\ln\Avg{\frac{Z(P-A)}{Z(P)}} .
\end{equation}
This is the largest amount by which the free energy of the electrons in the potential $A$ can fall below that of the uniform plasma. The next proposition says that the field energy is at most the initial free energy plus this amount.

\begin{proposition}[Free-energy inequality]\label{prop:free}
At every time $\EM(t)+\mathcal D(t)/b\le \FE+G[A(\cdot,t)]$, where $\mathcal D(t)\ge0$ is the relative entropy of the state at time $t$ with respect to $\rho_P^*=e^{-b\eps(w,P-A(x,t))}/\avg{Z(P-A(\cdot,t))}$. In particular
\begin{equation}\label{eq:free}
\EM(t)\le \FE+G[A(\cdot,t)].
\end{equation}
At $t=0$ the first relation is an equality.
\end{proposition}
\begin{proof}
Let $Q(P)=\avg{Z(P-A)}$. The density $\rho_P^*$ is normalized, and $\mathcal D=\Eg\avg{\int\rho_P\ln(\rho_P/\rho_P^*)\dd w}$. The kinetic energy at time $t$ is $K=\Eg\avg{\int\eps(w,P-A)\rho_P\dd w}$, so
\[
K+\frac1b\Eg S_P=-\frac1b\Eg\ln Q(P)+\frac1b\,\mathcal D .
\]
Add $\EM$ and use that $\EM+K$ and $\Eg S_P$ do not increase: the sum is at most $\EM(0)+K(0)+\frac1b\Eg S_P(0)=\FE-\frac1b\Eg\ln Z(P)$, with equality at $t=0$.
\end{proof}

\section{One dimension}\label{sec:one}

\paragraph{Drifting thermal beams.} Let $\nu$ be a probability distribution of drift velocities $u$ and let the uniform state be
\begin{equation}\label{eq:beams}
f_0(w,P)=\int\nu(\mathrm du)\,\frac{e^{-b\,\eps(w,P)+b\,uP}}{N(u)},\qquad N(u)=\int Z(p)\,e^{b\,up}\dd p .
\end{equation}
In the nonrelativistic case each term is a Maxwellian of temperature $T=1/b$ drifting along $z$ with velocity $u$. In the relativistic case it is a drifting Maxwell--J\"uttner distribution with drift velocity $u$. There $T=1/b$ is a common parameter in the frame of the box, and the rest-frame temperature of the beam is $T(1-u^2)^{-1/2}$. Two opposite beams of equal density and equal rest-frame temperature, and nonrelativistic bi-Maxwellians hotter along $z$, are of this form. What matters below is the factor $e^{b\,uP}$: it turns a shift of $P$ by $A$ into a factor $e^{b\,uA}$, whatever the kinetic energy is. Here $\int u^2\nu(\mathrm du)<\infty$ in the nonrelativistic case, and $\nu$ is supported in $|u|\le1-\delta$ for some $\delta>0$ in the relativistic case; Theorem~\ref{thm:one} needs only $|u|<1$ and the finiteness assumed in Section~\ref{sec:setting}. Each beam has mean velocity $u$, so zero net current means $\avg{u}_\nu=0$, which we assume. In ordinary units $b\avg{u^2}_\nu=m\avg{V^2}/T$: this number compares the energy of the drift with the temperature.

\begin{theorem}[Exact threshold in one dimension]\label{thm:one}
Let the box be one-dimensional with length $L$, and $k=2\pi/L$.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item Let $g$ be the canonical momentum distribution of \eqref{eq:beams}. If $(k\lambda)^2>b\avg{u^2}_\nu$, then for as long as the solution exists, at any amplitude,
\begin{equation}\label{eq:one}
\EM(t)\ \le\ \frac{\FE}{1-b\avg{u^2}_\nu/(k\lambda)^2}.
\end{equation}
\item (Magnetic seed.) Let nonrelativistic electrons start with the uniform kinetic momentum distribution \eqref{eq:beams}, with $P$ replaced by $p$, in any initial electric field that satisfies Gauss's law and a magnetic field with potential $A_0(x)$, $\avg{A_0}=0$. If $(k\lambda)^2>b\big(\avg{u^2}_\nu+\avg{A_0^2}\big)$, then for as long as the solution exists
\begin{equation}\label{eq:seed}
\EM(t)\ \le\ \frac{\EM(0)}{1-b\big(\avg{u^2}_\nu+\avg{A_0^2}\big)/(k\lambda)^2}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Under the beam with drift $u$, $P$ has density $Z(P)e^{b\,uP}/N(u)$. Jensen's inequality for each beam and the shift $P\to P+A$ at each $x$ give
\begin{equation}\label{eq:shift}
b\,G[A]=\Eg\ln\Avg{\frac{Z(P-A)}{Z(P)}}\le\int\nu(\mathrm du)\,\ln\Avg{\int\frac{Z(P-A)e^{b\,uP}}{N(u)}\dd P}=\int\nu(\mathrm du)\,\ln\avg{e^{b\,uA}} .
\end{equation}
The form of the kinetic energy has dropped out. The Lebedev--Milin inequality (\cite{Milin1977}; also \cite[Proposition~1.5 with $n=0$]{MunRosenzweig2026}) states that for real $f\in H^1$ on the circle, with Fourier coefficients $\hat f_n$,
\begin{equation}\label{eq:LM}
\ln\avg{e^f}\le\avg f+\sum_{n\ge1}n|\hat f_n|^2 .
\end{equation}
Since $n\le n^2$, $\ln\avg{e^{b\,uA}}\le b\,u\avg A+\frac{b^2u^2}{2k^2}\avg{A'^2}$. For $n=1$, the longest wave, nothing is lost here, and this is the wave that decides the linear threshold. That is why the two thresholds agree. The first term averages to zero because $\avg u_\nu=0$. So
\begin{equation}\label{eq:gainbound}
G[A]\le\frac{b\avg{u^2}_\nu}{(k\lambda)^2}\cdot\frac{\lambda^2}2\avg{A'^2} .
\end{equation}
Insert this in \eqref{eq:free}. The last factor is at most $\EM(t)$.

(b) Now $P=p+A_0(x)$, where $p$ is a drift $u$ plus a thermal part. Hence $g$ is again the canonical momentum distribution of a mixture \eqref{eq:beams}, with $\nu$ replaced by the distribution of $u+A_0(x)$, $x$ uniform in the box. Its mean is zero and its mean square is $\avg{u^2}_\nu+\avg{A_0^2}$. It remains to show $\FE\le\EM(0)$, which follows from the convexity of relative entropy (Appendix~\ref{app:seed}).
\end{proof}

The proof of (a) gives slightly more: $\EM(t)-\alpha\,\frac{\lambda^2}2\avg{A'^2}\le \FE$ with $\alpha=b\avg{u^2}_\nu/(k\lambda)^2$, so only the magnetic part of the energy is multiplied by $1/(1-\alpha)$, not the electric part.

For $t=0$, Proposition~\ref{prop:free} and \eqref{eq:gainbound} show that $\FE\ge\big(1-b\avg{u^2}_\nu/(k\lambda)^2\big)\EM(0)$ in case (a), so $\FE$ is not negative. In ordinary units a magnetic seed adds $\avg{(eA_0/mc)^2}$ to the mean square drift velocity. The condition in (b) limits the strength of the seed, but not the disturbance of the plasma or of the electric field in (a).

\begin{proposition}[Linear threshold]\label{prop:linear}
Consider the equations linearized about \eqref{eq:beams} with $\avg u_\nu=0$, and perturbations with density $f_0(1+y)$, $y$ square integrable with respect to $f_0$, and square integrable fields, so that the quadratic form \eqref{eq:Q} below is finite. For $k\neq0$ a mode proportional to $e^{\sigma t+ikx}$ with real $\sigma>0$ exists if and only if $(k\lambda)^2<b\avg{u^2}_\nu$. If $(k\lambda)^2>b\avg{u^2}_\nu$ for the smallest wavenumber $k\ne0$ in the box, there is no growing mode, with real or complex $\sigma$.
\end{proposition}
The proof is in Appendix~\ref{app:linear}. The number $b\avg{u^2}_\nu$ comes in as it did for the bound: at zero growth rate the coefficient of $A$ in Amp\`ere's law is $(k\lambda)^2-b\avg{u^2}_\nu$, and a growing mode exists when it is negative. The stable side follows from a quadratic form that the linearized equations conserve. For a wave of wavenumber $k$ with the electrostatic potential energy $\varphi$, and with $v=\partial\eps/\partial(w,p)$ and $\tilde y=y-b\,v_zA$, it is
\begin{equation}\label{eq:Q}
\mathcal Q=\frac{\lambda^2}2\avg{(\partial_tA)^2+(\partial_x\varphi)^2}+\frac{(k\lambda)^2-b\avg{u^2}_\nu}2\,\avg{A^2}+\frac1{2b}\Avg{\int f_0\,\tilde y^2\dd w\dd P} .
\end{equation}
This is the free energy up to second order in the disturbance. On the stable side none of its terms is negative, so the fields stay bounded and no mode grows.

For relativistic beams with one component of $w$, the threshold of Proposition~\ref{prop:linear} also follows from the criterion of Lin and Strauss~\cite{LinStrauss2007a,LinStrauss2008}: for the uniform state \eqref{eq:beams} their operator multiplies a wave of wavenumber $k\ne0$ by $k^2-b\avg{u^2}_\nu/\lambda^2$.

The condition of Theorem~\ref{thm:one}(a) is therefore exactly the condition for linear stability, apart from the marginal case of equality. There no mode with real $\sigma>0$ exists, but our bound degenerates, and we do not treat it. In two dimensions a plane wave along any direction in the plane is the same problem, because $f_0$ is isotropic in $w$. In a rectangle the linear threshold is therefore $(k_1\lambda)^2=b\avg{u^2}_\nu$ with the smallest wavenumber $k_1$.

The bound cannot be improved, even for plasmas that start without a magnetic field. The idea is to use that the equations are reversible. Equality in the bound requires that all field energy is magnetic and that the electrons are in equilibrium with the potential. We take such a state of small amplitude and follow the linearized equations backwards in time. This state is not stationary, because on the stable side the current of these electrons is too weak to hold the field. Since the form $\mathcal Q$ is conserved and no other state with this wavenumber is stationary either, the magnetic potential has almost vanished at some earlier time. We remove what is left of it and take the result as the initial state. Forward in time, the plasma then builds up the field by itself.

\begin{theorem}[The bound is optimal]\label{thm:sharp}
Let $\avg{u^2}_\nu>0$ and $(k\lambda)^2>b\avg{u^2}_\nu$. For every $\delta>0$ there are a time $t_1$ and smooth initial states with $A(x,0)=0$, the given $g$, and free energy $\FE=\EM(0)+H_0/b$ as small as we like, which are symmetric under $(x,w_x)\to(-x,-w_x)$ and, if $w$ has a second component, under $w_y\to-w_y$. Every classical solution that starts from them, keeps these symmetries and exists up to time $t_1$ satisfies
\begin{equation}
\EM(t_1)\ \ge\ (1-\delta)\,\frac \FE{1-b\avg{u^2}_\nu/(k\lambda)^2}.
\end{equation}
If $\int e^{c|u|}\nu(\mathrm du)<\infty$ for some $c>0$, such a solution exists up to time $t_1$. This covers all relativistic beams considered here, and nonrelativistic bi-Maxwellians.
\end{theorem}
The proof is in Appendix~\ref{app:start}, and Appendix~\ref{app:limit} passes from the linearized to the nonlinear equations.

The condition $A(x,0)=0$ is the point of this theorem. An initial state that already holds a weak magnetic field can be close to equality at $t=0$; the theorem says that the plasma can build up such a field by itself.

For a finite disturbance the same inequality gives more.

\begin{corollary}[Ceiling at finite free energy]\label{cor:finite}
Under the assumptions of Theorem~\ref{thm:one}(a), at every time
\begin{equation}\label{eq:ceiling}
\EM(t)\le U(\FE):=\sup\Big\{\FE+G[A]\ :\ \tfrac{\lambda^2}2\avg{A'^2}\le \FE+G[A]\Big\}\le\frac \FE{1-b\avg{u^2}_\nu/(k\lambda)^2},
\end{equation}
where $A$ runs over the periodic potentials with $\avg{A'^2}<\infty$. As $\FE\to0$, $U(\FE)/\FE$ tends to the factor of Theorem~\ref{thm:one}.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:free} reads $\EM(t)\le \FE+G[A(t)]$, and $\frac{\lambda^2}2\avg{A'^2}\le\EM(t)$, so $A(t)$ is one of the potentials in \eqref{eq:ceiling}. For each of them \eqref{eq:gainbound} gives the last inequality. The limit is computed in Appendix~\ref{app:ceiling}.
\end{proof}

When does the bound hold at every wavelength? In a very long box a magnetic field costs almost no energy, so a potential must not release energy even when it acts only on a small part of the box. If $A$ has the value $a$ on a small fraction $\delta$ of the box and vanishes elsewhere, then $G[A]\approx\frac\delta b\big(\Eg[Z(P-a)/Z(P)]-1\big)$. The sign of this expression decides.

\begin{theorem}[A bound at every wavelength]\label{thm:all}
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item Let the box have dimension one or two and any size, and suppose $\Eg\big[Z(P-a)/Z(P)\big]\le1$ for every real $a$. Then $\EM(t)\le \FE$. In the nonrelativistic case the condition reads $\Eg e^{b\,aP}\le e^{b\,a^2/2}$.
\item The condition is sharp. Let $\Eg|P|<\infty$, in the nonrelativistic case also $\Eg P^2<\infty$, so that the energy is finite, and suppose $\Eg\big[Z(P-a)/Z(P)\big]>1$ for some real $a$. Then in every box with a sufficiently long side there is a neutral state without electric field that has this $g$ and negative free energy.
\item For two nonrelativistic beams that are cold along $z$, with speeds $0<u_1\le u_2$ in opposite directions and zero mean momentum, the condition in (a) reads
\begin{equation}\label{eq:twobeams}
\tfrac b2\,(u_2^2-u_1^2)\le\ln\frac{u_2}{u_1}\quad\text{if }u_1<u_2,\qquad\qquad b\,u_1^2\le1\quad\text{if }u_1=u_2 .
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Apply Jensen's inequality to the last term of \eqref{eq:free} and exchange the averages.

(b) The idea is to fill a thin strip of the box with the most favourable shifted densities. In the strip the free energy falls by an amount proportional to its width $\delta$. In the rest of the box it rises only by $O(\delta^2)$, and the magnetic energy is of order $k^2$, so it is negligible in a long box. Appendix~\ref{app:long-box} gives the details.

(c) This is an elementary calculation together with an inequality of Kearns and Saul~\cite{KearnsSaul1998}; see Appendix~\ref{app:long-box}.
\end{proof}

So even a very dilute beam must not be too fast: if $u_2\gg u_1$, condition \eqref{eq:twobeams} allows $\sqrt b\,u_2$ to grow only like $(2\ln\frac{u_2}{u_1})^{1/2}$.

\section{An entropy inequality on the torus}\label{sec:torus}

In one dimension the Lebedev--Milin inequality turned the free energy that the plasma can release into a multiple of the magnetic energy, and its constant gave the threshold. In two dimensions we need an inequality with the same constant for densities on a torus. This section proves it. Inequality \eqref{eq:D}, which controls a density on the circle by its entropy, handles one direction of the torus, and the chain rule for the entropy splits off the other one. The section contains no plasma physics, and a reader who accepts Theorem~\ref{thm:torus} can go on to Section~\ref{sec:two}.

Let $\T=\R/2\pi\mathbb Z$, with normalized averages. For a probability density $q$ (mean one) let $D(q)=\avg{q\ln q}$.

\begin{theorem}\label{thm:torus}
For every density $p$ on $\T\times\T$ with $D=D(p)<\infty$,
\begin{equation}\label{eq:torus}
\frac12\sum_{k\neq0}\frac{|\hat p_k|^2}{|k|^2}\le D+\frac{D^2}{2} .
\end{equation}
\end{theorem}

The coefficient of $D$ is optimal: for $p=1+\epsilon\cos x$ the left side is $\epsilon^2/4$ and $D=\epsilon^2/4+O(\epsilon^4)$. The known sharp inequality of Lin and Lucia~\cite{LinLucia2007} gives, by duality, $\frac{\pi}{2}D$ on the right side; it is better for $D>\pi-2$, but it misses the constant one at small $D$, which is the constant that fixes the threshold. For logarithmic Hardy--Littlewood--Sobolev inequalities on the sphere see~\cite{CarlenLoss1992}, and on the torus with other metrics~\cite{Okikiolu2008}; for the related mean-field equation on general flat tori see~\cite{Gu2020}. The proof reduces the problem to the circle, one direction at a time. The best coefficient of $D^2$ is $\frac5{12}$; the longer proof is in Appendix~\ref{app:sharp}. The thresholds in Section~\ref{sec:two} depend only on the coefficient of $D$, so we use the simpler form \eqref{eq:torus} there. Only the proof of Theorem~\ref{thm:relbox}(b) needs the better coefficient.

Convolutions are normalized averages. The identities below are first used for trigonometric polynomials and extend to $H^1(\T)$ by continuity. The goal of the two lemmas is \eqref{eq:D}, a bound on $\avg{q\phi^2}$ by the entropy of $q$. It comes from the Lebedev--Milin inequality \eqref{eq:LM} for multiples of $\phi^2$, whose right side contains the Fourier coefficients of $\phi^2$. The first lemma estimates them.

\begin{lemma}\label{lem:B}
For real $\phi\in H^1(\T)$ and $\mathcal P=\avg{\phi'^2}$,\quad $\sum_n|n|\,|(\widehat{\phi^2})_n|^2\le4\mathcal P\,(\mathcal P+\avg{\phi^2})$.
\end{lemma}
The proof, a calculation with Fourier coefficients, is in Appendix~\ref{app:sharp}.

\begin{lemma}\label{lem:C}
For real $\phi\in H^1(\T)$, $\phi\not\equiv0$, and $N=\avg{\phi'^2+\phi^2}$,\quad $\avg{e^{\phi^2/(2N)}}\le e^{1/2}$, with equality for constants. Consequently, for every density $q$ on $\T$ with $D(q)<\infty$,
\begin{equation}\label{eq:D}
\avg{q\phi^2}\le\big(1+2D(q)\big)\,\avg{\phi'^2+\phi^2}.
\end{equation}
\end{lemma}
\begin{proof}
Scale to $N=1$, so $\avg{\phi^2}=1-\mathcal P$. By \eqref{eq:LM} with $f=\phi^2/2$ and Lemma~\ref{lem:B}, $\ln\avg{e^f}\le\frac{1-\mathcal P}2+\frac18\cdot4\mathcal P=\frac12$. For \eqref{eq:D} use $\avg{qf}\le D(q)+\ln\avg{e^f}$ with $f=\phi^2/(2N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus}]
The heat flow lowers $D$ and its Fourier coefficients converge as the time tends to zero, so by Fatou's lemma we may take $p$ smooth and positive.

\emph{Kernels.} For $n\ge1$ let $K_n(z)=\sum_m\frac{e^{imz}}{m^2+n^2}=\frac\pi n\,\frac{\cosh(n(\pi-|z|))}{\sinh(n\pi)}$, $|z|\le\pi$. Then $K_n>0$ and $nK_n\le K_1$, because $\cosh(nt)/\cosh t$ increases on $[0,\pi]$ and $\coth(n\pi)\le\coth\pi$. Convolution with $K_1$ inverts $\mathcal H=1-\partial_x^2$, and $q^{1/2}\mathcal H^{-1}q^{1/2}$ has the same norm as $\mathcal H^{-1/2}q\,\mathcal H^{-1/2}$. By \eqref{eq:D} this norm is at most $1+2D(q)$. Hence, for complex $f$, replacing $f$ by $|f|$,
\begin{equation}\label{eq:K}
\avg{q\bar f\,K_n*(qf)}\le\frac{1+2D(q)}n\,\avg{q|f|^2} .
\end{equation}

\emph{Chain rule.} Let $q(x)=\avg{p(x,\cdot)}$ be the marginal, $d=D(q)$, and $p(x,y)=q(x)r_x(y)$. Then $D=d+\avg{q\,D(r_x)}$. Taking $f=2\,\mathrm{Re}\sum_{n\ge1}n^{-1}\hat q_ne^{inx}$ in $\avg{qf}\le D(q)+\ln\avg{e^f}$ and using \eqref{eq:LM} gives the dual form $\sum_{n\ge1}|\hat q_n|^2/n\le D(q)$. The terms of \eqref{eq:torus} with second index zero add up to $\sum_{m\ge1}|\hat q_m|^2/m^2\le d$. The others, by \eqref{eq:K} with $f(x)=(\hat r_x)_n$, add up to
\[
\sum_{n\ge1}\sum_m\frac{|\hat p_{mn}|^2}{m^2+n^2}\le(1+2d)\,\Avg{q\sum_{n\ge1}\frac{|(\hat r_x)_n|^2}n}\le(1+2d)(D-d).
\]
The total is at most $D+2d(D-d)\le D+D^2/2$.
\end{proof}

\section{Two dimensions}\label{sec:two}

In two dimensions the inequality for $\ln\avg{e^f}$ behind Theorem~\ref{thm:one} has a worse constant: in a square box it misses the threshold by the factor $\pi/2$ (Remark~\ref{rem:linlucia}). We therefore use more of the dynamics: the entropy is conserved not only in total but at each canonical momentum.

Let the box be a rectangle in the plane across the beams, with $k_1=2\pi/(\text{longest side})$. We begin with nonrelativistic beams. The wavevector with indices $(m,n)$ satisfies $|q_{mn}|^2\ge k_1^2(m^2+n^2)$, so \eqref{eq:torus} gives on the rectangle
\begin{equation}\label{eq:rectangle}
\frac12\sum_{q\ne0}\frac{|\hat p_q|^2}{|q|^2}\le\frac1{k_1^2}\Big(D+\frac{D^2}2\Big).
\end{equation}

\paragraph{The idea.} We follow the electrons of one canonical momentum $P$. Let $p(x)$ be their density in the plane, with mean one, and $D=\avg{p\ln p}$. When these electrons gather in space, they lose entropy there, in the usual sense of the word. Their total entropy is fixed, so they must gain it in momentum: they become hotter in the plane. Suppose that they start as in the uniform plasma, with a Maxwellian of temperature $T$ in the plane. With two momentum dimensions their temperature must then rise at least to $Te^D$, and this costs at least
\[
\tfrac1b\big(e^D-1\big)\ \ge\ \tfrac1b\big(D+\tfrac12D^2\big)
\]
per electron. (The function $\kappa$ below takes care of other initial states.) In return the electrons release at most the drift energy $\avg{pA}P$. The part $\avg AP$ of it vanishes in the average over all electrons, because there is no net current. For the rest let $f=bP(A-\avg A)$ and $X^2=\avg{|\nabla f|^2}/k_1^2$. By the Cauchy--Schwarz inequality and \eqref{eq:rectangle}, $\avg{pf}\le X\sqrt{2D+D^2}$. So what is left for the field is at most
\[
\frac1b\Big[X\sqrt{2D+D^2}-\tfrac12\big(2D+D^2\big)\Big]\ \le\ \frac{X^2}{2b}\ =\ \frac{b\,P^2}{2k_1^2}\,\avg{|\nabla A|^2} .
\]
This is the multiple of the magnetic energy that we met in \eqref{eq:gainbound}, with $P^2$ in place of $\avg{u^2}_\nu$. The cost of the heating and the torus inequality fit together, because both contain $D+\frac12D^2$. The proof also keeps the term with $A^2$ that we have just dropped. It removes what the thermal spread adds: if $P$ is $u$ plus a Gaussian part of variance $1/b$, the average of $e^{b(PA-A^2/2)}$ is $e^{b\,uA}$. So the average over the thermal spread of a beam with drift $u$ has $u^2$ in place of $P^2$.

For the exact statement let $w\in\R^2$, and for the electrons with canonical momentum $P$ let
\begin{equation}\label{eq:kappa}
h_P=S_P(0)+\ln\frac{2\pi e}b,\qquad \kappa(h)=\sup_{D\ge0}\Big[D+\frac{D^2}2-e^{-h}\big(e^D-1\big)\Big].
\end{equation}
The number $h_P$ compares the entropy at $P$ with that of the uniform plasma. It is zero for the undisturbed state, and positive if the electrons with this $P$ start colder or more ordered. The function $\kappa$ is the price for replacing the true cost of heating, $e^{-h}(e^D-1)$, by the simpler expression $D+\frac12D^2$. It vanishes for $h\le0$, and it is of the order $h^{3/2}$ for small $h>0$ (Appendix~\ref{app:spread}).

\begin{theorem}[Exact threshold in two dimensions]\label{thm:two}
Let $g$ be the canonical momentum distribution of the nonrelativistic beams \eqref{eq:beams}. Assume $\Eg\kappa(h_P)<\infty$. If $(k_1\lambda)^2>b\avg{u^2}_\nu$, then for as long as the solution exists, at any amplitude,
\begin{equation}\label{eq:two}
\EM(t)\le\frac{\mathcal N}{1-b\avg{u^2}_\nu/(k_1\lambda)^2},\qquad \mathcal N=\EM(0)+K(0)-\tfrac12\Eg P^2-\tfrac1b\Eg e^{-h_P}+\tfrac1b\Eg\kappa(h_P) .
\end{equation}
In general $\mathcal N\le \FE+\frac1b\Eg\kappa(h_P)$, and $\kappa(h)=O(h^{3/2})$ as $h\downarrow0$. If only the electric field is disturbed, $\mathcal N=\EM(0)$. For a magnetic seed as in Theorem~\ref{thm:one}(b), the condition is $(k_1\lambda)^2>b(\avg{u^2}_\nu+\avg{A_0^2})$, this sum replaces $\avg{u^2}_\nu$ in \eqref{eq:two}, and $\mathcal N\le\EM(0)+\frac1b\Eg\kappa(h_P)$, with $g$ and $h_P$ those of the state with the seed, and again $\Eg\kappa(h_P)<\infty$. (It is finite for bounded $A_0$ and bounded drifts.)
\end{theorem}
\begin{proof}
\emph{Heating.} Let $p_P(x,t)=\int\rho_P\dd w$ and $D_P=D(p_P)$. At given $S_P$ and $p_P$ the kinetic energy in the plane is smallest for a Maxwellian without drift and with uniform temperature. Indeed, in two momentum dimensions a density with kinetic energy $K_P(x)$ per particle has entropy integral at least $-\ln(2\pi eK_P(x))$, and by concavity of the logarithm $S_P\ge D_P-\ln(2\pi e\avg{p_PK_P})$. So by \eqref{eq:casimir} the energy is at least $\frac1be^{D_P-h_P}$. In particular $\Eg e^{-h_P}<\infty$. This is where conservation of the entropy at \emph{each} $P$ is needed. Concentrating particles of one canonical momentum raises $D_P$ and therefore heats them. The kinetic energy along $z$ is $\Eg\frac{P^2}2-\Eg\avg{p_P(AP-\frac{A^2}2)}$. Energy conservation gives
\begin{equation}\label{eq:heat}
\EM(t)\le\EM(0)+K(0)-\tfrac12\Eg P^2-\tfrac1b\Eg e^{-h_P}+\tfrac1b\Eg\Big\{b\,\Avg{p_P\big(AP-\tfrac{A^2}2\big)}-e^{-h_P}\big(e^{D_P}-1\big)\Big\},
\end{equation}
and $e^{-h}(e^D-1)\ge D+\frac12D^2-\kappa(h)$ by the definition of $\kappa$.

\emph{The energy released at one canonical momentum.} It remains to bound the average over $g$ of
\[
\mathcal G_P=\sup_p\Big\{b\,\Avg{p\big(AP-\tfrac{A^2}2\big)}-D(p)-\tfrac12D(p)^2\Big\},
\]
where $p$ runs over all densities on the rectangle. In Appendix~\ref{app:spread} we average over the thermal spread of each beam and find
\begin{equation}\label{eq:gainP}
\Eg\mathcal G_P\le\frac{b^2\avg{u^2}_\nu}{2k_1^2}\,\avg{|\nabla A|^2} .
\end{equation}

\emph{Conclusion.} We insert \eqref{eq:gainP} in \eqref{eq:heat} and use $\frac{\lambda^2}2\avg{|\nabla A|^2}\le\EM(t)$. This proves \eqref{eq:two}. The other statements are proved in Appendix~\ref{app:spread}.
\end{proof}

For given beams on the stable side, the bound vanishes with the disturbance if $\FE\to0$ and $\Eg\kappa(h_P)\to0$, for example if $\FE\to0$ and $h_P\to0$ uniformly in $P$. In contrast to one dimension, $\FE\to0$ alone is not enough. Appendix~\ref{app:spread} gives an example. This is a limit of the method.

\begin{remark}\label{rem:opttwo}
The bound \eqref{eq:two} is optimal in the same sense as that of Theorem~\ref{thm:one}. The states of Theorem~\ref{thm:sharp} with two components of $w$, varying along the longest side only, solve the two-dimensional equations, and $\mathcal N=\FE+O(\epsilon^3)$ for them (Appendix~\ref{app:spread}).
\end{remark}
\begin{remark}\label{rem:total}
The entropy at each $P$ is needed. In a square box the total entropy $\Eg S_P$ and the total energy alone do not imply \eqref{eq:two}: Appendix~\ref{app:spread} constructs a state with field energy whose total entropy equals that of the reference state and whose total energy is not larger, for $(k_1\lambda)^2>b\avg{u^2}_\nu$, while $\mathcal N=0$ for the reference state.
\end{remark}
\begin{remark}\label{rem:linlucia}
For relativistic beams in two dimensions \eqref{eq:shift} still holds, for every $\nu$ with $\avg u_\nu=0$. For a rectangle with sides $L_1\ge L_2$, Lin and Lucia~\cite[Theorem~1.1 and (1.4)]{LinLucia2007} prove
\[
\ln\avg{e^f}-\avg f\le\frac{\gamma^2}{2k_1^2}\avg{|\nabla f|^2},\qquad \gamma^2=\max\Big(1,\frac{\pi L_2}{2L_1}\Big).
\]
This gives \eqref{eq:one} with $b\avg{u^2}_\nu$ replaced by $\gamma^2b\avg{u^2}_\nu$, which is the linear condition when $L_1/L_2\ge\pi/2$. The next theorem gives, for symmetric $\nu$ and for $|u|\le\frac9{10}$, the linear condition in every rectangle.
\end{remark}

\paragraph{Relativistic beams.} Now let $\eps(w,p)=\sqrt{1+|w|^2+p^2}-1$ with $w\in\R^2$. Put $T=1/b$, $M=\sqrt{1+P^2}$ and, for $\beta>0$,
\begin{equation}\label{eq:relZ}
Z_\beta(P)=\int e^{-\beta\eps(w,P)}\dd w=\frac{2\pi}{\beta^2}\,(1+\beta M)\,e^{-\beta(M-1)},\qquad U_\beta=-\partial_\beta\ln Z_\beta ,
\end{equation}
so that $Z=Z_b$. Let $h_P=S_P(0)+\ln Z_b(P)+b\,U_b(P)$. It vanishes for the undisturbed state, and in the nonrelativistic case it is the $h_P$ used above. Let $\kappa_1(h)=0$ for $h\le0$ and $\kappa_1(h)=\frac12t^2-h$ for $h>0$, where $t>0$ solves $t-\ln(1+t)=h$. Then $\kappa_1(h)=\frac13t^3+O(t^4)=O(h^{3/2})$ as $h\downarrow0$.

\begin{theorem}[Relativistic beams in two dimensions]\label{thm:relbox}
Let the box be a rectangle and $k_1=2\pi/(\text{longest side})$. Let $g$ be the canonical momentum distribution of the relativistic beams \eqref{eq:beams}, where $\nu$ has zero mean, and let $(k_1\lambda)^2>b\avg{u^2}_\nu$.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item (Symmetric drifts.) Let $\nu$ be supported in $|u|\le1-\delta$ for some $\delta>0$ and symmetric under $u\to-u$, and let $\Eg\kappa_1(h_P)<\infty$. Then for as long as the solution exists, at any amplitude,
\begin{equation}\label{eq:relbox}
\EM(t)\le\frac{\FE+\frac1b\Eg\kappa_1(h_P)}{1-b\avg{u^2}_\nu/(k_1\lambda)^2}.
\end{equation}
\item (Drifts up to $0.9\,c$; computer-assisted.) Let $\nu$ be supported in $|u|\le\frac9{10}$, and let $\Eg(h_P^+)^2<\infty$, $h^+=\max(h,0)$. Then for as long as the solution exists, at any amplitude,
\begin{equation}\label{eq:unsym}
\EM(t)\le\frac{\FE+\frac5b\Eg(h_P^+)^2}{1-b\avg{u^2}_\nu/(k_1\lambda)^2}.
\end{equation}
\end{enumerate}
\end{theorem}

Here $\FE$ is the free energy \eqref{eq:budget} with the relativistic $\eps$ and $Z$, and the initial fields are arbitrary. If $A(x,0)=0$, $\FE$ is given by \eqref{eq:H0}. If only the electric field is disturbed, both numerators are $\EM(0)$. Two opposite beams of equal density and equal rest-frame temperature are included in (a). With the nonrelativistic energy the numerator in (a) is the $\mathcal N$ of Theorem~\ref{thm:two} when all $h_P\ge0$. The proof of (a) needs only $|u|<1$ for $\nu$-almost every $u$; we assume a uniform limit on $|u|$ only for the decay condition of Section~\ref{sec:setting}.

We prove both parts in Appendix~\ref{app:unsym}. Part (a) follows the proof of Theorem~\ref{thm:two}, with one new step: we allow each beam its own final temperature. Heating a relativistic beam at fixed canonical momentum lowers its velocity along the drift, because this velocity is the momentum divided by an energy that grows. A slower beam releases less drift energy, which helps the bound and pays for the relativistic part of the cost of heating. For symmetric drifts the mean of the potential drops out; without symmetry it stays, because different beams slow down by different factors. In (b) we compare each beam with a beam of a different drift, chosen so that all of them slow down by the same factor. This comparison needs an elementary inequality in four variables, which we verify by interval arithmetic for $|u|\le\frac9{10}$; both this limit and the factor $5$ in \eqref{eq:unsym} come from our estimates. The same argument as for \eqref{eq:two} shows that \eqref{eq:relbox} is optimal in the sense of Theorem~\ref{thm:sharp}, since the states constructed there have $\Eg\kappa_1(h_P)=O(\epsilon^3)$.

\section{Beams that are colder along the drift}\label{sec:cold}

So far the temperature parameter $T=1/b$ was the same along the beams and across them. If the beams are colder along the drift, a linearly stable plasma need not be in its state of lowest free energy, and linear theory can mislead. In this section we examine when it does. If all beams are fast, the linear threshold is still exact (Theorem~\ref{thm:cold}). Slow beams can have magnetized states that linear theory does not see (Propositions~\ref{prop:pinch} and~\ref{prop:persist}). If only the mean square momentum is known, the number $\frac32$ decides (Theorem~\ref{thm:allg}). Figure~\ref{fig:colder} shows the result.

Let the box be one-dimensional and the electrons nonrelativistic, with temperature $T$ in the components $w$, internal temperature $T_\parallel\le T$ along $z$, and drift velocities $u$ distributed by $\nu$ with $\avg u_\nu=0$ and $\avg{u^2}_\nu<\infty$. So $g$ is the distribution of $u+\sqrt{T_\parallel}\,\xi$ with an independent standard Gaussian $\xi$, and $\Eg P^2=\avg{u^2}_\nu+T_\parallel$. The proof of Proposition~\ref{prop:linear} in Appendix~\ref{app:linear} applies, with $1-b\,\Eg P^2$ in place of $-b\avg{u^2}_\nu$. There the electric potential decouples from $A$, because $w$ and $P$ are independent and $\Eg P=0$. Hence a mode with real $\sigma>0$ exists if and only if $(k\lambda)^2<b\,\Eg P^2-1$. If the smallest $k\ne0$ satisfies $(k\lambda)^2>b\,\Eg P^2-1$, there is no growing mode at all, as in Proposition~\ref{prop:linear}.

\begin{figure}[t]
\centering
\includegraphics[width=.92\textwidth]{figures/colder_beams_map.pdf}
\caption{Every distribution of the canonical momentum along the beams without net current, in one dimension and without relativity. The horizontal axis shows the mean square $s=b\,\Eg P^2$ and the vertical axis $(k\lambda)^2$ for the longest wave in the box. The dashed line is the linear threshold $s-1$; for $s\le1$ no mode grows. The solid curve is the largest of the numbers $(sn-1)/n^2$, $n=1,2,\dots$, called $\kappa_*(s)$ in Theorem~\ref{thm:allg}. Above the curve the field energy is bounded at any amplitude. From $s=\frac32$ on the two lines are the same. In the grey region Theorem~\ref{thm:allg} does not decide. There the bound holds for some distributions, for example for two equal opposite beams (Theorems~\ref{thm:all} and~\ref{thm:cold}), and fails for others, for example for the two beams at the red mark (Proposition~\ref{prop:pinch}).}\label{fig:colder}
\end{figure}

\begin{theorem}[Beams colder along $z$]\label{thm:cold}
Let $|u|\ge(T-T_\parallel)^{1/2}$ for $\nu$-almost every $u$. If $(k\lambda)^2>b\,\Eg P^2-1$, then for as long as the solution exists, at any amplitude,
\begin{equation}\label{eq:cold}
\EM(t)\le\frac \FE{1-(b\,\Eg P^2-1)/(k\lambda)^2} .
\end{equation}
\end{theorem}

The linear threshold is thus exact again. Two equal opposite beams with any $T_\parallel\le T$ satisfy the condition as soon as $b\,\Eg P^2\ge1$; for $b\,\Eg P^2\le1$ they satisfy that of Theorem~\ref{thm:all}. The condition implies $b\,\Eg P^2\ge1$, because $\avg{u^2}_\nu\ge T-T_\parallel$. The proof rests on the following inequality, which bounds the second derivative of $v\mapsto\ln\avg{e^{b(vA-A^2/2)}}$ by a multiple of the magnetic energy. For $V(x)=-vx$ it says that the second derivative of $v\mapsto\ln\avg{e^{vx}}$ is at most $\avg{x'^2}$, and two integrations give back the form of the Lebedev--Milin inequality used above. We have not found it in the literature.

\begin{lemma}\label{lem:var}
Let $x$ be a real function in $H^1$ on the circle of length $2\pi$, let $V:\R\to\R$ be convex, and $p=e^{-V(x)}/\avg{e^{-V(x)}}$. Then $\avg{p\,x^2}-\avg{p\,x}^2\le\avg{x'^2}$.
\end{lemma}
\begin{proof}
The function $q=p^{2/3}/\avg{p^{2/3}}$ is positive and continuous and has mean one. So $\mathrm d\tau=q\,\mathrm d\vartheta$ defines a new coordinate on the same circle. Let $\gamma:\R\to\R$ have the derivative $\gamma'=e^{-V/3}/\avg{e^{-V(x)}}^{1/3}$. Then $\gamma(x)'=p^{1/3}x'$. Wirtinger's inequality for $\gamma(x)$ as a function of $\tau$ is
\[
\tfrac12\Avg{\!\Avg{(\gamma(x)-\gamma(\bar x))^2\,q\,\bar q}\!}\le\Avg{\frac{(p^{1/3}x')^2}q}=\avg{p^{2/3}}\avg{x'^2} ,
\]
where the bar denotes an independent second point. Multiply by $\avg{p^{2/3}}^2$ and use $\avg{p^{2/3}}\le\avg p^{2/3}=1$:
\[
\tfrac12\Avg{\!\Avg{(\gamma(x)-\gamma(\bar x))^2\,p^{2/3}\,\bar p^{\,2/3}}\!}\le\avg{x'^2} .
\]
On the interval between $\bar x$ and $x$ the mean value of $V$ is at most $\frac12(V(x)+V(\bar x))$, because $V$ is convex. So by Jensen's inequality $|\gamma(x)-\gamma(\bar x)|\ge|x-\bar x|\,p^{1/6}\,\bar p^{\,1/6}$, and the left side is at least $\frac12\avg{\!\avg{(x-\bar x)^2p\,\bar p}\!}$, which is $\avg{px^2}-\avg{px}^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cold}]
Let $\Psi(v)=\ln\avg{e^{b(vA-A^2/2)}}$, so $b\,G[A]=\Eg\Psi(P)$. The derivative $\Psi''(v)$ is $b^2$ times the variance of $A$ with the weight $e^{b(vA-A^2/2)}$. By Lemma~\ref{lem:var}, $\Psi''\le\kappa:=b^2\avg{A'^2}/k^2$. So for each $\xi$ the function $H(u)=\Psi\big(u+\sqrt{T_\parallel}\,\xi\big)-\frac\kappa2u^2$ is concave.

Let $V_1=(T-T_\parallel)^{1/2}$. Outside the interval $(-V_1,V_1)$ a concave function is not larger than the affine function that agrees with it at $\pm V_1$ (for $V_1=0$, a tangent at $0$). The average of this affine function over $\nu$ is its value at $\avg u_\nu=0$. Hence $\avg H_\nu\le\frac12H(V_1)+\frac12H(-V_1)$. Average this over $\xi$. With a random sign $\sigma=\pm1$ of mean zero, independent of $\xi$,
\[
\Eg\Psi(P)\le\mathbb E\,\Psi\big(\sigma V_1+\sqrt{T_\parallel}\,\xi\big)+\tfrac\kappa2\big(\avg{u^2}_\nu-V_1^2\big),\qquad\avg{u^2}_\nu-V_1^2=\Eg P^2-T .
\]
By Jensen's inequality the first term on the right is at most the logarithm of
\[
\Avg{\cosh(bV_1A)\,e^{b^2T_\parallel A^2/2}\,e^{-bA^2/2}}\le\Avg{e^{b^2(V_1^2+T_\parallel)A^2/2-bA^2/2}}=1 .
\]
Together $G[A]\le\frac{b\,\Eg P^2-1}{(k\lambda)^2}\cdot\frac{\lambda^2}2\avg{A'^2}$, which replaces \eqref{eq:gainbound}. Insert it in \eqref{eq:free}.
\end{proof}

For $T_\parallel=T$ this is a second proof of Theorem~\ref{thm:one}(a) for nonrelativistic beams. The condition that all beams are fast cannot simply be dropped, as the next proposition shows. Theorem~\ref{thm:allg} below says when it is not needed.

\begin{proposition}[Pinched states]\label{prop:pinch}
Let $T_\parallel=0$. For every $s>0$ there are two beams with $b\,\Eg P^2=s$, a wavelength, and a neutral state without electric field that has the same $g$ and negative free energy. The same is true for electrons at rest between two equal opposite beams. An example with two beams has the drift velocities $-0.3$ and $3$ in units of $T^{1/2}$, the density ratio $10:1$ and $(k\lambda)^2=\frac1{20}$. Here $b\,\Eg P^2=0.9$, so there is no growing mode at any wavelength, but there is a state with $\FE<-0.0047\,T$ per electron.
\end{proposition}
\begin{proof}
The idea is to pinch the faster beam into thin sheets. Let the beams have the drift velocities $-u_1$ and $u_1/q$ with $0<q<1$, and the density fractions $\frac1{1+q}$ and $\frac q{1+q}$, so $\Eg P^2=u_1^2/q$. We give the fast beam a density in $x$ with one sharp maximum per wavelength, and the slow beam the density that makes the total density constant, so there is no electric field. In $w$ both are Maxwellians of temperature $T$. Then we choose the potential $A$ that minimizes the free energy. By Amp\`ere's law this is the field that the current of the two beams produces. The crowding costs entropy, but the field lowers the energy of the drift by more than its own energy. If the density of the fast beam is a Poisson kernel, all integrals can be evaluated in closed form. In the example the entropy costs less than $0.11379\,T$ per electron and the field gains more than $0.11849\,T$, so $\FE<-0.0047\,T$. The calculation is in Appendix~\ref{app:pinch}, which also proves the other statements by letting $q\to0$.
\end{proof}

In these states the fast beam is concentrated in current sheets, whose magnetic field pulls it together against its pressure across $z$, and the slow electrons fill the space between them. The states need not be stationary. Bennett~\cite{Bennett1934} described such a pinch for a round beam. Since $\FE$ is negative and $\EM$ is positive, no bound of the form $\EM\le C\,\FE$ can hold for this $g$. The next proposition says what this means for solutions.

\begin{proposition}[Persistent fields and small disturbances]\label{prop:persist}
Let the box be one-dimensional, the electrons nonrelativistic, and let $g$ have mean zero and finite second moment.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item If $\FE<0$, then $b\,\Eg P^2>(k\lambda)^2$, and for as long as the solution exists
\begin{equation}\label{eq:persist}
\frac{\lambda^2}2\avg{A'^2}\ \ge\ \frac{|\FE|}{b\,\Eg P^2/(k\lambda)^2-1} .
\end{equation}
\item Let $(k\lambda)^2>b\,\Eg P^2-1$ and $\delta=1-\max(b\,\Eg P^2-1,0)/(k\lambda)^2$. There is $\eta>0$, depending on $g$, $b$, $k$ and $\lambda$, such that $\EM(t)\le2\FE/\delta$ for as long as the solution exists, if $\FE<\eta$ and the magnetic energy at $t=0$ is less than $\eta$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\mathcal M=\frac{\lambda^2}2\avg{A'^2}$ be the magnetic energy. If we drop the square of $A$ in the exponent, the Lebedev--Milin inequality \eqref{eq:LM} gives, for every real $v$ and every potential $A$,
\begin{equation}\label{eq:dropsquare}
\ln\avg{e^{b(vA-A^2/2)}}\le\ln\avg{e^{b\,vA}}\le b\,v\avg A+\frac{b^2v^2}{2k^2}\avg{A'^2} .
\end{equation}

(a) We take $v=P$ in \eqref{eq:dropsquare} and average over $g$. Since $\Eg P=0$, we find $G[A]\le\frac{b\,\Eg P^2}{(k\lambda)^2}\,\mathcal M$. With \eqref{eq:free} and $\FE<0$ this gives
\[
\mathcal M+|\FE|\le\EM+|\FE|\le G[A]\le\frac{b\,\Eg P^2}{(k\lambda)^2}\,\mathcal M ,
\]
and both statements follow.

(b) The proof is in Appendix~\ref{app:small-disturbances}. For small potentials $G[A]$ is at most its quadratic part, which is at most $(1-\delta)\,\mathcal M$, plus a small fraction of $\mathcal M$. With \eqref{eq:free} this gives $\mathcal M\le2\FE/\delta$ whenever $\mathcal M$ is below a fixed level. If $\FE$ is small enough and $\mathcal M$ starts below that level, it can never reach it, because it is continuous in time.
\end{proof}

For the beams of the example in Proposition~\ref{prop:pinch} both parts apply. The uniform plasma is stable at every wavelength, and small disturbances stay small for as long as the solution exists. But the pinched field of the example never dies out: its magnetic energy is initially $0.022\,T$ per electron and stays above $|\FE|/17>2.7\cdot10^{-4}\,T$. How strong a disturbance must be to reach such a state is not known. Energy conservation gives a necessary condition. For a potential $A$ let $\mathcal M_A=\frac{\lambda^2}2\avg{A'^2}$, and let
\begin{equation}\label{eq:F}
\FE_*(\mathcal M)=\mathcal M-\max\{G[A]:\ \mathcal M_A\le\mathcal M\} .
\end{equation}
The maximum is attained (Appendix~\ref{app:barrier}). By \eqref{eq:free}, the magnetic energy $\mathcal M$ of a solution satisfies $\FE_*(\mathcal M)\le\FE$ at every time. In particular, a state with the magnetic energy $\mathcal M$ has at least the free energy $\FE_*(\mathcal M)$. If $\FE<\FE_*(\mathcal M_1)$ and the magnetic energy is initially below $\mathcal M_1$, it stays below $\mathcal M_1$, because it is continuous in time. For the example we prove in Appendix~\ref{app:barrier} that
\begin{equation}\label{eq:barrier}
\FE_*(7\cdot10^{-4}\,T)\ge4.2\cdot10^{-4}\,T .
\end{equation}
In the example $\FE_*$ therefore has a maximum between the uniform plasma and the pinched state (Figure~\ref{fig:beams}): it is zero at $\mathcal M=0$, at least $4.2\cdot10^{-4}\,T$ at $\mathcal M=7\cdot10^{-4}\,T$, and negative at the magnetic energy of the pinched state. We know its height only from a numerical search, which puts the top at $8.5\cdot10^{-4}\,T$, reached at $\mathcal M=1.7\cdot10^{-3}\,T$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/beams_landscape.pdf}
\caption{Two cold beams with speeds $10:1$ and densities $1:10$, linearly stable at every wavelength ($b\,\Eg P^2=0.9$, $(k\lambda)^2=\frac1{20}$). The dashed curve is $\FE_*(\mathcal M)$ of \eqref{eq:F}; a state with the magnetic energy $\mathcal M$ has at least this free energy. The solid curve is the same with the electrostatic energy included. Both curves come from a numerical search and are estimates from above, so what they exclude is not proved. The horizontal lines are runs of the particle code, drawn at their free energy; they begin with the potential $aA_1$, where $A_1$ belongs to the state of least free energy that we found among those with uniform density. The symbol marks the initial state, the thick part shows what the run visits, and the thin part what the solid curve allows. The field stays small in the blue run. It cannot die out in the orange runs (for $a=0.4$ this is numerical). In the grey runs the free energy is above the barrier, and the curve gives no lower limit. The small frame in the right panel marks the region shown on the left.}\label{fig:beams}
\end{figure}

States of negative free energy can also exist for waves only slightly shorter than the critical length. Appendix~\ref{app:small} constructs such states with a small amplitude. For a distribution $g$ with bounded support they exist if $b\,\Eg P^2>1$ and if its third moment is large enough; \eqref{eq:subcrit} there is the precise condition.

\paragraph{Every momentum distribution.} If the mean square momentum is large enough, no condition on slow beams is needed: for a given mean square $\Eg P^2>0$ the linear threshold is exact for all distributions if and only if $b\,\Eg P^2\ge\frac32$. With $T_\parallel=0$ and $\nu=g$ the setting of this section contains every distribution $g$ of canonical momentum with mean zero and finite second moment. Let
\[
s=b\,\Eg P^2>0,\qquad\kappa_*(s)=\max_{n\ge1}\frac{sn-1}{n^2} ,
\]
where $n$ runs over the integers; the maximum is attained and positive, because the terms are positive for $n>1/s$ and tend to zero. A growing mode exists if and only if $(k\lambda)^2<s-1$ for the smallest $k\ne0$.

The integer $n$ numbers the harmonics of the potential, and the number $\frac32$ comes from the second one. A small disturbance in the $n$-th harmonic does not grow if $1+n^2(k\lambda)^2>s$. The Lebedev--Milin inequality also holds for large potentials, but it has the factor $n$ in front of the $n$-th harmonic, so our estimate requires $1+n^2(k\lambda)^2\ge sn$. For $n=1$ the two conditions agree, apart from equality. For $n\ge2$ the second one is stronger, and $\kappa_*(s)$ is the smallest $(k\lambda)^2$ that satisfies it for every $n$. For the second harmonic this condition reads $(k\lambda)^2\ge\frac{2s-1}4$, which exceeds $s-1$ exactly when $s<\frac32$. This is a condition of our estimate, not the linear threshold of the second harmonic, which is $\frac{s-1}4$. But part (c) of the theorem shows that the linear threshold does fail for some distributions with $s<\frac32$.

\begin{theorem}[Every momentum distribution]\label{thm:allg}
Let the box be one-dimensional, the electrons nonrelativistic, and let $g$ have mean zero and $0<s=b\,\Eg P^2<\infty$. (For $s=0$ all electrons have $P=0$, and Theorem~\ref{thm:all}(a) gives $\EM\le \FE$.)
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item If $(k\lambda)^2>\kappa_*(s)$, then $\EM(t)\le \FE/\big(1-\kappa_*(s)/(k\lambda)^2\big)$ for as long as the solution exists, at any amplitude.
\item If $s\ge\frac32$, then $\kappa_*(s)=s-1$. So the linear threshold is exact for every $g$ with $b\,\Eg P^2\ge\frac32$.
\item The number $\frac32$ is optimal: for every $s\in(0,\frac32)$ there are two beams with $T_\parallel=0$ and $b\,\Eg P^2=s$, and a wavelength with $(k\lambda)^2>\max(s-1,0)$, for which a neutral state without electric field has negative free energy.
\end{enumerate}
\end{theorem}

For $s<\frac32$ part (a) is a bound for shorter wavelengths only. For $\frac56\le s\le\frac32$ we have $\kappa_*(s)=\frac{2s-1}4$: since $\frac{sn-1}{n^2}=\frac sn-\frac1{n^2}$ is concave in $\frac1n$, the value at $n=2$ only has to be compared with those at $n=1$ and $n=3$. Always $\kappa_*(s)\le\frac{s^2}4$, because $sn-1\le\frac{s^2n^2}4$.

In the proof the factor $e^{-bA^2/2}$ in $G[A]$ stands in the way of the Lebedev--Milin inequality. We absorb it into a new coordinate $\tau$ on the circle, which depends on $A$. Then the harmonics belong to $\tau$, but the magnetic energy belongs to the position. The next proposition compares the two; there $x$ stands for $\sqrt b\,A$. Its proof is in Appendix~\ref{app:tau}. The index $\tau$ marks averages in the new coordinate.

\begin{proposition}\label{prop:tau}
Let $s,\kappa>0$ with $1+\kappa n^2\ge sn$ for all integers $n\ge1$. Let $x(\vartheta)$ be a real function in $H^1$ on the circle of length $2\pi$. Put $W=e^{x^2/2}$, $Z_0=\avg{1/W}$, $\mathrm d\tau=\mathrm d\vartheta/(Z_0W)$, and $\mathcal L(x)=\sum_{n\ge1}n|\hat x_n|^2$ with the Fourier coefficients $\hat x_n$ of $x$ as a function of $\tau$. Then
\begin{equation}\label{eq:tau}
s\,\mathcal L(x)\le-\ln Z_0+\tfrac\kappa2\avg{x'^2} .
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:allg}]
(a) Let $\vartheta$ be $k$ times the position, $x=\sqrt b\,A$, and measure $P$ in units of $T^{1/2}$. For each $P$, \eqref{eq:LM} in the coordinate $\tau$ gives
\[
\ln\avg{e^{Px-x^2/2}}=\ln Z_0+\ln\avg{e^{Px}}_\tau\le\ln Z_0+P\avg x_\tau+P^2\mathcal L(x) .
\]
Average over $g$ and use \eqref{eq:tau} with $\kappa=\kappa_*(s)$: $b\,G[A]\le\ln Z_0+s\,\mathcal L(x)\le\frac{\kappa_*}2\avg{x'^2}$. So $G[A]\le\frac{\kappa_*}{(k\lambda)^2}\cdot\frac{\lambda^2}2\avg{A'^2}$, where now the prime is the derivative with respect to the position. The last factor is the magnetic energy, which is at most $\EM$. Insert this in \eqref{eq:free}.

(b) $1+(s-1)n^2-sn=(n-1)\big((s-1)n-1\big)\ge0$ for all integers $n\ge1$ if $s-1\ge\frac12$, with equality at $n=1$.

(c) For $s\le1$ this is Proposition~\ref{prop:pinch}. For $1<s<\frac32$ the states of small amplitude of Appendix~\ref{app:small} have negative free energy, if one of the two beams is slow enough.
\end{proof}

In summary, in one dimension and for nonrelativistic electrons with a Maxwellian in $w$, the linear threshold is the exact nonlinear one for all $g$ with mean zero and a given $s=b\,\Eg P^2>0$ if and only if $s\ge\frac32$. As everywhere in this paper, the marginal case, here $(k\lambda)^2=s-1$, is left open. For $s<\frac32$ the nonlinear threshold depends on more than $s$. If all beams are fast, Theorem~\ref{thm:cold} still gives the linear one. For slow beams it lies between $\max(s-1,0)$ and $\kappa_*(s)$, and we do not know it exactly. For the two beams of the example in Proposition~\ref{prop:pinch}, $\kappa_*(0.9)=\frac15$, and a numerical search found potentials with $G[A]$ larger than the magnetic energy up to $(k\lambda)^2=0.074$. It does not exclude them at larger values.

The number $\frac32$ is also known from a simpler problem. Take a self-gravitating gas in one dimension at fixed temperature whose attraction is screened at the length $\lambda$, and measure the strength of the attraction by a number $s$ such that the uniform state is linearly unstable for $(k\lambda)^2<s-1$. The bifurcation at this threshold is supercritical for $(k\lambda)^2>\frac12$ and subcritical for $(k\lambda)^2<\frac12$, that is, for $s>\frac32$ and $s<\frac32$; Chavanis and Delfini~\cite{ChavanisDelfini2010}, who show this, credit the first observation to Childress and Percus~\cite{ChildressPercus1981}. For $(k\lambda)^2\ge\frac12$ the theorem of Mun and Rosenzweig~\cite{MunRosenzweig2026} applies to this problem as well: up to the linear threshold the uniform state is the global minimizer.

\section{Simulations}\label{sec:sims}

In this section we compare the bounds with numerical solutions of the nonlinear equations, first for ordinary disturbances, then for initial states that come close to the bounds, and last for the two unequal cold beams of Proposition~\ref{prop:pinch}. The theorems do not depend on these simulations. What the runs show is numerical evidence; where a statement about exact solutions is proved, we say so. We solved the nonrelativistic Vlasov--Maxwell equations, with displacement current, with three independent codes: one on a grid in phase space, one with particles, and one with a Hermite expansion in velocity. Appendix~\ref{app:numerics} describes the codes, the resolutions and the errors. Unless we say otherwise the plasma is a bi-Maxwellian with $b\avg{u^2}_\nu=1$, and $\xi=(k_1\lambda)^2/b\avg{u^2}_\nu$ measures the distance to the threshold: the stable side is $\xi>1$.

\paragraph{Ordinary disturbances.} Table~\ref{tab:sims} shows the largest magnetic energy reached from initial states without a magnetic field, divided by the numerator $\mathcal N$ of the bound, which is $\FE$ in \eqref{eq:one} and the longer expression in \eqref{eq:two}. In one dimension the peak over $\mathcal N$ for the same weak seed falls as $\xi$ approaches one from below, and for the three values on the stable side it is nearly the same. In the two unstable two-dimensional runs the peak magnetic energy is more than $200$ times the initial field energy $\EM(0)$, in the stable ones at most $2.2$ times (not shown in the table). All runs on the stable side stay within the bound, and in the runs of the table the magnetic energy uses at most $0.433$ of it. Runs of finite length on a few points do not locate the threshold more closely than the spacing of $\xi$.

\begin{table}[ht]
\centering
\caption{Peak magnetic energy over the numerator $\mathcal N$ of the bound. One dimension: to $t=900\,\omega_p^{-1}$; two dimensions: to $t=150\,\omega_p^{-1}$. ``Used'' is the peak as a fraction of the bound. Here and in Table~\ref{tab:sharp} it is computed from unrounded values.}\label{tab:sims}
\begin{tabular}{@{}llccc@{}}
\toprule
Geometry & Initial state & $\xi$ & Peak$/\mathcal N$ & Used\\
\midrule
1D & weak plasma seed & 0.70 & 1608 & unstable\\
1D & weak plasma seed & 0.85 & 145 & unstable\\
1D & weak plasma seed & 0.93 & 15.8 & unstable\\
1D & weak plasma seed & 1.07 & 1.917 & 0.125\\
1D & weak plasma seed & 1.15 & 1.905 & 0.249\\
1D & weak plasma seed & 1.30 & 1.876 & 0.433\\
\midrule
2D square & weak plasma seed & 0.60 & 5.56 & unstable\\
2D box 1.6:1 & weak plasma seed & 0.60 & 3.29 & unstable\\
2D square & strong plasma disturbance & 1.15 & 0.53 & 0.07\\
2D square & field kick & 1.15 & 0.62 & 0.08\\
2D square & strong plasma disturbance & 2.00 & 0.56 & 0.28\\
2D box 1.6:1 & strong plasma disturbance & 1.15 & 0.49 & 0.06\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Initial states that reach the bound.} The states constructed in the proof of Theorem~\ref{thm:sharp} do come close to the bound at small amplitude. At $\xi=1.15$ the magnetic energy of a linearly stable plasma reaches $7.665$ times the initial free energy, where the bound is $7.667$ times (Table~\ref{tab:sharp} in Appendix~\ref{app:numerics}). In two dimensions, on the square at $\xi=2$, such a state of size $0.01$ that varies in both directions uses $0.986$ of the bound \eqref{eq:two}. As the amplitude grows, these states use less of the bound. This is a property of the construction, not of the plasma: at larger $\FE$ too, initial states found by numerical optimization come close to the ceiling $U(\FE)$ of Corollary~\ref{cor:finite} (Figure~\ref{fig:use}). The energies reached are lower limits for the optimum, because the search may have missed better states.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/bound_use.pdf}
\caption{Largest field energy $\EM(t)$ reached in nonlinear one-dimensional runs, as a fraction of the bound of Theorem~\ref{thm:one}, against the initial free energy $\FE$, for $b\avg{u^2}_\nu=1$ and three values of $\xi=(k\lambda)^2$. The dashed line is the bound, $\frac\xi{\xi-1}\FE$, and the black curve is the numerical estimate of the ceiling $U(\FE)$ of Corollary~\ref{cor:finite}. The blue points belong to initial states constructed backwards in time as in Theorem~\ref{thm:sharp}, computed with the Hermite code (circles) and with the particle code (squares; only states whose sampled entropy agrees with the exact one within $0.4\,\%$). Where both codes ran the same state, the square covers the circle. The orange points show the best initial state found at each $\FE$ by numerical optimization (Appendix~\ref{app:numerics}). They are lower limits for the largest possible energy. On the dotted line the field energy equals $\FE$.}\label{fig:use}
\end{figure}

\paragraph{Magnetic seeds.} Four runs start from uniform beams and a field that satisfies the condition of Theorem~\ref{thm:one}(b). The total field energy never exceeds its initial value by more than a fraction $10^{-5}$, which is less than the energy error of the runs, while the bound \eqref{eq:seed} would allow more than a doubling. The same is true for a stronger seed that violates the condition. The condition in Theorem~\ref{thm:one}(b) is sufficient, and we have no evidence that it is necessary.

\paragraph{Two unequal cold beams.} Figure~\ref{fig:beams} in Section~\ref{sec:cold} compares runs of the plasma of Proposition~\ref{prop:pinch}, which is linearly stable at every wavelength, with the function $\FE_*(\mathcal M)$ of \eqref{eq:F}. The runs start from the potential $aA_1$, where $A_1$ belongs to the state of least free energy that we found among those with uniform density. Three statements about exact solutions are proved. The field cannot die out if $\FE<0$ (Proposition~\ref{prop:persist}(a)); for $a=0.5$, $0.7$ and $0.9$ the computed free energy is negative. Small enough disturbances stay small (Proposition~\ref{prop:persist}(b)). And by \eqref{eq:barrier}, if $\FE<4.2\cdot10^{-4}\,T$ and the magnetic energy is initially below $7\cdot10^{-4}\,T$, it stays below this value for as long as the solution exists. The initial state with $a=0.1$ satisfies both conditions, and in the run the magnetic energy never exceeds its initial value.

One more run starts without any field, from the beam densities of the state $a=0.3$. Its free energy is $0.017\,T$, about twenty times the numerical barrier in Figure~\ref{fig:beams}. A light wave starts at once and goes on oscillating, but about a steady field: the field averaged over the times from $1125$ to $1500\,\omega_p^{-1}$ has the magnetic energy $0.0025\,T$, while the barrier is at $0.0017\,T$; at individual times the magnetic energy still falls to $0.0003\,T$. A strong disturbance without a magnetic field can thus leave this linearly stable plasma magnetized, as far as we could follow it.

\section{Discussion}\label{sec:scope}

For beams of one temperature, the linear threshold limits large disturbances as well. In the cases proved here, the field energy of a linearly stable plasma stays below a bound that is fixed by its initial state, however strong the disturbance is. This is not a general law for anisotropic plasmas. Slow beams that are colder along the drift can support magnetic fields that linear theory misses, and whether they do depends on the full distribution of the canonical momentum rather than on its mean square alone. Our results have four main limitations.

\begin{enumerate}[leftmargin=*,nosep,topsep=3pt]
\item In one dimension the field energy is bounded by a multiple of the initial free energy $\FE$, which can be larger than $\EM(0)$. In two dimensions the initial entropy at each canonical momentum enters as well. The bounds do not cover the marginal case of equality, and they do not claim that the distribution function stays close to its initial form. On the unstable side we prove growing modes of the linearized equations, not growth of nonlinear solutions.
\item The beams share one temperature parameter $T$, which is also the temperature across them. Beams that are colder along $z$ are covered by Theorem~\ref{thm:all} and, in one dimension and without relativity, by Section~\ref{sec:cold}.
\item The mean square drift $\avg{u^2}_\nu$ in the threshold belongs to the mixture \eqref{eq:beams} that gives the canonical momentum distribution $g$, not to the kinetic momenta. An initial magnetic field changes $g$, so Theorem~\ref{thm:one}(b) covers magnetic seeds only up to a strength that shrinks to zero at the threshold. We do not know whether stronger seeds can grow.
\item The ions are fixed and one direction is ignorable. Fully three-dimensional fields break the conservation of $P$ and are outside this method.
\end{enumerate}

Table~\ref{tab:scope} lists the main bounds with their hypotheses. All of them assume fixed ions, one ignorable direction, no imposed field and a uniform state without net current, and they hold for as long as a solution in the sense of Section~\ref{sec:setting} exists. The conditions of rows 1 and 4 to 9 are exact: with the opposite strict inequality the linearized equations have growing modes. In rows 2 and 10 the condition is only known to be sufficient, and row 3 has no threshold.

\begin{table}[ht]
\centering
\caption{The bounds and their hypotheses. $k$ and $k_1$ belong to the longest wavelength in the box. The uniform state has no net current in every row: $\avg u_\nu=0$ for the beams \eqref{eq:beams}, and $\Eg P=0$ in rows 8 to 10. ``Any'' means any initial state whose canonical momenta have the distribution $g$ of the row, with any initial fields and any initial entropy that make the numerator of the bound finite. The factor in row 1 is optimal if $\int e^{c|u|}\nu(\mathrm du)<\infty$ for some $c>0$ (Theorem~\ref{thm:sharp}).}\label{tab:scope}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
 & Statement & Box & Electrons along $z$ & Initial state; condition\\
\midrule
1 & Th.~\ref{thm:one}(a) & 1D & beams \eqref{eq:beams}, nonrelativistic or relativistic & any; $(k\lambda)^2>b\avg{u^2}_\nu$\\
2 & Th.~\ref{thm:one}(b) & 1D & beams \eqref{eq:beams}, nonrelativistic & uniform beams, magnetic seed $A_0$, any electric field; $(k\lambda)^2>b(\avg{u^2}_\nu+\avg{A_0^2})$\\
3 & Th.~\ref{thm:all}(a) & 1D, 2D & any $g$ with $\Eg[Z(P-a)/Z(P)]\le1$ for all $a$ & any; every wavelength\\
4 & Th.~\ref{thm:two} & rectangle & beams \eqref{eq:beams}, nonrelativistic & any; $(k_1\lambda)^2>b\avg{u^2}_\nu$\\
5 & Th.~\ref{thm:relbox}(a) & rectangle & beams \eqref{eq:beams}, relativistic, $\nu$ symmetric & any; $(k_1\lambda)^2>b\avg{u^2}_\nu$\\
6 & Th.~\ref{thm:relbox}(b) & rectangle & beams \eqref{eq:beams}, relativistic, $|u|\le0.9$ (computer-assisted) & any; $(k_1\lambda)^2>b\avg{u^2}_\nu$\\
7 & Remark~\ref{rem:linlucia} & rectangle, $L_1\ge\frac\pi2L_2$ & beams \eqref{eq:beams}, relativistic & any; $(k_1\lambda)^2>b\avg{u^2}_\nu$\\
8 & Th.~\ref{thm:cold} & 1D & nonrelativistic, $T_\parallel\le T$ and all $|u|\ge(T-T_\parallel)^{1/2}$ & any; $(k\lambda)^2>b\,\Eg P^2-1$\\
9 & Th.~\ref{thm:allg}(b) & 1D & nonrelativistic, any $g$ with $\frac32\le b\,\Eg P^2<\infty$ & any; $(k\lambda)^2>b\,\Eg P^2-1$\\
10 & Th.~\ref{thm:allg}(a) & 1D & nonrelativistic, any $g$ with $0<b\,\Eg P^2<\frac32$ & any; $(k\lambda)^2>\kappa_*(b\,\Eg P^2)$\\
\bottomrule
\end{tabular}
\end{table}

The bound of Theorem~\ref{thm:one} is optimal for small disturbances. For a nonrelativistic bi-Maxwellian that is hotter along $z$, no solution with free energy $\FE>0$ reaches even the lower ceiling of Corollary~\ref{cor:finite}.

\begin{proposition}[The ceiling is not reached]\label{prop:ceiling}
Let the plasma be a nonrelativistic bi-Maxwellian with $\avg{u^2}_\nu>0$ under the condition of Theorem~\ref{thm:one}(a). Then for every $\FE>0$ there is $\eta>0$ such that $\EM(t)\le U(\FE)-\eta$ at all times for all solutions with free energy $\FE$.
\end{proposition}
The proof is in Appendix~\ref{app:ceiling}.

\paragraph{Open Question 1: very fast beams without symmetry.} \emph{Is the threshold of Theorem~\ref{thm:relbox} also exact for relativistic beams whose drift distribution is not symmetric and which are faster than $0.9\,c$, in rectangles whose sides have a ratio below $\pi/2$?} It is exact for symmetric drifts, for drifts up to $0.9\,c$, and in all longer rectangles. We also expanded the least energy to fourth order in the field at the threshold and evaluated it numerically at sample values of $b$ from $10^{-3}$ to $10^3$ and drift velocities up to $0.999$. We see no sign of a subcritical branch starting at the threshold: a sufficient condition for its absence holds at every sample point, though only narrowly near $b=6$ and $|u|=0.98$. This is a test for small fields only: the two cold beams of Proposition~\ref{prop:pinch} show that states of negative free energy can exist far from the uniform plasma although nothing branches off from it.

\paragraph{Open Question 2: slow colder beams.} \emph{What is the exact nonlinear threshold when $b\,\Eg P^2<\frac32$ and some beams are slower than $(T-T_\parallel)^{1/2}$, and how strong must a disturbance of the uniform plasma be to reach a state whose field persists?} This is the grey region of Figure~\ref{fig:colder}.

\paragraph{Open Question 3: initial states without a magnetic field.} \emph{How much field energy can a plasma reach at a given free energy if it starts without a magnetic field?} Every state can serve as an initial state, so without this condition the answer is the largest field energy of all states with free energy $\FE$. Gauss's law puts it below $U(\FE)$, but not by much. With $A(x,0)=0$, Theorem~\ref{thm:sharp} says that all of $U(\FE)$ can be reached as $\FE\to0$. At finite $\FE$ our runs reach most of the computed $U(\FE)$, but only $85$ to $92\,\%$ of it at smaller $\FE$ close to the threshold, and longer searches did not close this gap. Appendix~\ref{app:numerics} gives the numbers, which are numerical estimates.

\appendix
\section{The linear threshold and the optimal initial states}

\subsection{The linear threshold (Proposition~\ref{prop:linear})}\label{app:linear}
\begin{proof}[Proof of Proposition~\ref{prop:linear}]
Let $v=\partial\eps/\partial(w,p)$, and let $\varphi$ be the electrostatic potential energy. We write the density as a function of $x$, $w$ and $P$. An electron feels the force $v_z\,\partial_xA-\partial_x\varphi$ along $x$, and $\partial_{w_x}f_0=-b\,v_xf_0$. So the linearized Vlasov equation is
\begin{equation}\label{eq:linvlasov}
\partial_ty+v_x\,\partial_xy=b\,v_x\,\big(v_z\,\partial_xA-\partial_x\varphi\big) .
\end{equation}
For a mode proportional to $e^{\sigma t+ikx}$ it gives $y=-b\,\frac{ikv_x}{\sigma+ikv_x}\,(\varphi-v_zA)$. The part of $y$ that is even in $v_x$ is $-b\,\theta\,(\varphi-v_zA)$ with $\theta=k^2v_x^2/(\sigma^2+k^2v_x^2)$, and only this part contributes to the charge and to the current along $z$. Amp\`ere's law and Poisson's equation become
\[
\begin{pmatrix}a_{11}&a_{12}\\-a_{12}&a_{22}\end{pmatrix}\begin{pmatrix}A\\ \varphi\end{pmatrix}=0,\qquad a_{12}=b\int v_zf_0\theta,\qquad a_{22}=(k\lambda)^2+b\int f_0\theta>0,
\]
where all integrals are over $w$ and $P$. Integration by parts gives $\int f_0\,\partial_pv_z=b\int v_z^2f_0-b\avg{u^2}_\nu$, and therefore
\begin{equation}\label{eq:disp}
a_{11}=(k\lambda)^2+\frac{\sigma^2}{\omega_p^2}-b\avg{u^2}_\nu+b\int v_z^2f_0\,\frac{\sigma^2}{\sigma^2+k^2v_x^2}.
\end{equation}
Here $\omega_p=1/\lambda$, because $c=1$ in our units. The determinant is $a_{11}a_{22}+a_{12}^2$. If $(k\lambda)^2\ge b\avg{u^2}_\nu$ then $a_{11}>0$ for all $\sigma>0$ and there is no root. If $(k\lambda)^2<b\avg{u^2}_\nu$, let $\sigma\to0$. Then $a_{12}\to b\int v_zf_0=b\avg u_\nu=0$ and the determinant tends to $\big((k\lambda)^2-b\avg{u^2}_\nu\big)\big((k\lambda)^2+b\big)<0$. It is positive for large $\sigma$, so a root exists. For a null vector $(A,\varphi)$ of the matrix put $y=-b\,\frac{ikv_x}{\sigma+ikv_x}(\varphi-v_zA)$. The fraction is at most one in absolute value, so $y$ is square integrable with respect to $f_0$. It solves the linearized Vlasov equation, its even part gives the two field equations, and Amp\`ere's law along $x$ follows from Poisson's equation and the conservation of particles. If $w$ has a second component $w_y$, the reflection $w_y\to-w_y$ decouples the field polarized along $y$. Its equation is $a_{11}=0$ with $v_y$ in place of $v_z$ and without the term $-b\avg{u^2}_\nu$, because the beams do not drift along $y$ and $\int f_0\,\partial_{w_y}v_y=b\int v_y^2f_0$. It has no root $\sigma>0$.

For the last statement let $(y,A,\varphi)$ be a real solution of the linearized equations with wavenumber $k\ne0$, and let $\tilde y=y-b\,v_zA$. By \eqref{eq:linvlasov} and by the integration by parts above,
\begin{gather}
\partial_t\tilde y=-v_x\,\partial_x\tilde y-b\,v_x\,\partial_x\varphi-b\,v_z\,\partial_tA,\label{eq:tildey}\\
\lambda^2\partial_t^2A=-\big((k\lambda)^2-b\avg{u^2}_\nu\big)A+\int v_zf_0\,\tilde y\dd w\dd P .\label{eq:linampere}
\end{gather}
We claim that the quadratic form $\mathcal Q$ of \eqref{eq:Q} does not change in time. We multiply \eqref{eq:tildey} by $f_0\tilde y/b$ and average. The first term on the right gives zero, and we find
\[
\frac{\mathrm d}{\mathrm dt}\,\frac1{2b}\Avg{\int f_0\,\tilde y^2}=-\Avg{\partial_x\varphi\int v_xf_0\,\tilde y}-\Avg{\partial_tA\int v_zf_0\,\tilde y} .
\]
By \eqref{eq:linampere} the last term cancels the time derivative of the two terms with $A$ in $\mathcal Q$. Poisson's equation and the conservation of particles give $\lambda^2\partial_t\partial_x\varphi=\int v_xf_0\,y$. This is equal to $\int v_xf_0\,\tilde y$, because $\int v_xv_zf_0=0$. So the first term on the right cancels the time derivative of the term with $\varphi$, and $\mathcal Q$ is constant.

Now let $(k\lambda)^2>b\avg{u^2}_\nu$ for the smallest wavenumber $k\ne0$ in the box. Then no term of $\mathcal Q$ is negative for any wavenumber $k\ne0$, so $\avg{A^2}$ and $\avg{(\partial_x\varphi)^2}$ stay bounded. The real part of a mode with $\mathrm{Re}\,\sigma>0$ solves the equations, and its fields would grow without bound. So a growing mode has $A=0$ and $\varphi=0$. But without fields the perturbation streams freely and does not grow. The field polarized along $y$ is treated in the same way. There we also use the canonical momentum along $y$, we replace $v_z$ by $v_y$, and $(k\lambda)^2-b\avg{u^2}_\nu$ is replaced by $(k\lambda)^2$. Perturbations that are uniform in $x$ remain. For a growing one \eqref{eq:linvlasov}, with the force $-E$ of a uniform field $E$ along $x$, gives $y=-b\,v_xE/\sigma$. This $y$ carries no current along $z$. So $\lambda^2\sigma^2A=-A\int f_0\,\partial_pv_z$ and $\lambda^2\sigma^2E=-b\,E\int v_x^2f_0$, and the same holds for the field along $y$. Since both integrals are positive, there is no solution with $\mathrm{Re}\,\sigma>0$ except zero.
\end{proof}

\subsection{The optimal initial states (Theorem~\ref{thm:sharp})}\label{app:start}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Equality in \eqref{eq:free} requires $\mathcal D=0$, that is $\rho_P=\rho_P^*$, and equality in \eqref{eq:one} also requires that all field energy is magnetic. We prepare such a state to leading order in the amplitude, and use that the equations are reversible.

\emph{The linear flow is unitary.} We write the perturbed density at fixed $P$ as $f_0\,(1+y)$, with $y$, $A$ and the electrostatic potential energy $\varphi$ of wavenumber $k$. By the assumption on $k$ the quadratic form $\mathcal Q$ of \eqref{eq:Q} is positive definite. The states $(y,A,\partial_tA)$ of wavenumber $k$, with $\varphi$ determined by $y$ through Poisson's equation, form a Hilbert space with norm $\mathcal Q^{1/2}$. The first term on the right of \eqref{eq:tildey} is free streaming, a skew-adjoint operator on $L^2(f_0)$ with its natural domain. All other terms there and in \eqref{eq:linampere} are bounded operators, because $v_x$ and $v_z$ are square integrable with respect to $f_0$. So the equations generate a group, and since $\mathcal Q$ is conserved the group is unitary. Let $U_0$ be the state $A=\cos kx$, $\partial_tA=0$, $y=b\,v_zA$. It has $\varphi=0$, because $\int f_0v_z=\avg u_\nu=0$. By reflection symmetry the solution through $U_0$ has $A=a(t)\cos kx$. In the scalar product of $\mathcal Q$, every term of $(U,U_0)$ except the one with $A$ vanishes, so $a(t)=(U(t),U_0)/(U_0,U_0)$.

\emph{The amplitude $a$ comes arbitrarily close to zero.} By the mean ergodic theorem, applied backwards in time, the average of $a$ over $[-t,0]$ tends to $(\Pi U_0,U_0)/(U_0,U_0)$, where $\Pi$ projects on the stationary states. In a stationary state $\partial_tA=0$ and $v_x\,\partial_x(y-b\,v_zA+b\varphi)=0$, so $y=b(v_zA-\varphi)$. Poisson's equation then gives $\varphi=0$, and Amp\`ere's law gives $\big((k\lambda)^2-b\avg{u^2}_\nu\big)A=0$, so $A=0$. The average therefore tends to zero. Since $a$ is continuous and $a(0)=1$, for every $\eta>0$ there is a $t_1$ with $|a(-t_1)|\le\eta$.

\emph{Linear optimality.} Take the state $U(-t_1)$ and replace $A$ by zero. This changes it by $O(\eta)$, and the unitary flow keeps the change of that size. So at time $t_1$ after this initial state, $A=\cos kx+O(\eta)$, and $\EM\ge\frac{(k\lambda)^2}2\avg{\cos^2kx}(1-O(\eta))$. For an initial state with $A=0$, $\mathcal Q$ is the second-order part of $\FE$. Its value is $\mathcal Q(U_0)(1+O(\eta))$, and $\mathcal Q(U_0)=\frac{(k\lambda)^2-b\avg{u^2}_\nu}2\avg{\cos^2kx}$. The ratio is the one claimed.

\emph{Nonlinear equations.} Appendix~\ref{app:limit} shows that solutions exist as stated and that nonlinear solutions started from $\epsilon$ times this linear state satisfy $\FE=\epsilon^2(\mathcal Q+o(1))$, with $\mathcal Q$ the value for the linear initial state, and $\liminf_{\epsilon\to0}\epsilon^{-2}\EM(t_1)\ge\frac{(k\lambda)^2}2\avg{\cos^2kx}\,(1-O(\eta))$. Choose first $\eta$ and then $\epsilon$ small.
\end{proof}

\subsection{From the linearized to the nonlinear equations}\label{app:limit}

We complete the proof of Theorem~\ref{thm:sharp}. Fix $\eta$ and $t_1$. Constants $C$ may depend on them, on the box and on $f_0$, but not on $\epsilon$. With $v=\partial\eps/\partial(w,p)$ at $(w,P)$, $v^A$ its value at $(w,P-A)$, and integrals over $w$ and $P$, the equations are
\begin{equation}\label{eq:system}
\begin{gathered}
\partial_tf+v^A_x\,\partial_xf+\Gamma\,\partial_{w_x}f=0,\qquad \Gamma=v^A_z\,\partial_xA-\partial_x\varphi,\\
\lambda^2(\partial_t^2-\partial_x^2)A=\int v^A_zf,\qquad -\lambda^2\partial_x^2\varphi=\int f-1 .
\end{gathered}
\end{equation}
Two field components are absent. The initial states below are symmetric under $(x,w_x)\to(-x,-w_x)$ and, if $w$ has a second component $w_y$, under $w_y\to-w_y$. We consider solutions that keep these symmetries. The solution constructed below does, because every step of its iteration does. Hence the longitudinal electric field is odd in $x$ and has no spatial mean, and the field polarized along $y$ stays zero.

\emph{Step 1. The initial state.} Let $(y,\partial_tA)$ with $A=0$ be the linear initial state found in the proof. Functions of wavenumber $k$ that are smooth with compact support in $(w,P)$ and have the symmetries above are dense in the admissible $y$ with respect to the norm of $L^2(f_0)$, and Poisson's equation is a bounded map. So we can replace $y$ by such a function and change the state by at most $\eta$ in the norm $\mathcal Q^{1/2}$. By unitarity the linear solution at time $t_1$ also changes by at most $\eta$. From now on $y$ is smooth and bounded, and ``the linear solution'' is the one with this initial state. Put $\rho^0_P=e^{-b\eps(w,P)}/Z(P)$ and
\[
\rho_P(0)=\rho_P^0\,e^{\epsilon y}\big/\avg{\textstyle\int\rho_P^0e^{\epsilon y}\dd w},\qquad A(0)=0,\qquad \partial_tA(0)=\epsilon\,\partial_tA_{\rm lin},
\]
with the electrostatic field from Poisson's equation, which can be solved because the total charge is zero. Since $\avg{\int\rho^0_Py\dd w}=0$ at each $P$, $\rho_P(0)=\rho^0_P(1+\epsilon y+O(\epsilon^2))$ uniformly. The initial state is smooth in $(x,w,P)$, because $\eps$ and $Z$ are. The relative entropy at $P$ is $\frac{\epsilon^2}2\avg{\int\rho_P^0y^2\dd w}+O(\epsilon^3)$ uniformly, and the electrostatic field is $\epsilon$ times its linear value up to $O(\epsilon^2)$. Hence the free energy is $\FE_\epsilon=\epsilon^2\mathcal Q+O(\epsilon^3)$.

\emph{Existence.} Let $\int e^{c|u|}\nu(\mathrm du)<\infty$ for some $c>0$; for relativistic beams $|u|\le1-\delta$ was assumed. Then $f_0$ and all its derivatives up to any fixed order are at most $Ce^{-2a\langle q\rangle}$ for some $a>0$, where $q=(w,P)$ and $\langle q\rangle=(1+|q|^2)^{1/2}$; in the nonrelativistic case this follows from $\frac b2(P-u)^2+c|u|\ge c|P|-\frac{c^2}{2b}$. We show that for small $\epsilon$ a classical solution exists on $[0,t_1]$, with exponential decay in $q$, so that the conservation laws of Section~\ref{sec:setting} hold. Put $F=f-f_0$. By \eqref{eq:system},
\[
\partial_tF+v_x^A\partial_xF+\Gamma\partial_{w_x}F=b\,v_x\,\Gamma f_0 ,
\]
because $\partial_{w_x}f_0=-b\,v_xf_0$ for every drift $u$.
Let $m$ be an integer larger than $2+d/2$, where $d$ is the number of components of $w$ and the box has one dimension, and $\vartheta(t)=a(1-t/(2t_1))$. Let $Y(t)$ be the sum of $\iint e^{2\vartheta(t)\langle q\rangle}|\partial^\alpha F|^2\dd x\dd q$ over all derivatives in $(x,w,P)$ of order $|\alpha|\le m$, and of the squared norms of $A$, $\partial_tA$ and $\partial_xA$ in $H^m(x)$. Let $W(t)$ be the first sum with the additional weight $\langle q\rangle$. Then $Y$ controls $F$ in $C^1$, and $Y(0)\le C\epsilon^2$. We claim that as long as $Y\le1$,
\begin{equation}\label{eq:Yestimate}
Y'\le CY+\big(CY^{1/2}-\tfrac a{t_1}\big)\,W .
\end{equation}
The term $-\frac a{t_1}W$ comes from the decreasing weight. The terms with $\Gamma\partial_{w_x}F$, its commutators and the derivative of the weight contribute $CY^{1/2}W$. To see this, apply $\partial^\alpha$ to the equation, multiply by $e^{2\vartheta\langle q\rangle}\partial^\alpha F$ and integrate. Since $\partial_xv_x^A+\partial_{w_x}\Gamma=0$, the transport terms with all derivatives on $F$ integrate to zero, except where $\partial_{w_x}$ acts on the weight, and there $|\partial_{w_x}\langle q\rangle|\le1$. In every other term of the transport part a derivative of $v_x^A$ or $\Gamma$ of an order between $1$ and $|\alpha|$ multiplies a derivative of $F$ of order at most $m$. Derivatives of $\Gamma$ of order less than $m$ are at most $CY^{1/2}\langle q\rangle$, and half of the factor $\langle q\rangle$ goes to each factor $\partial^\alpha F$. If all $m$ derivatives act on $\Gamma$, they are of this size only in $L^2(x)$, and we estimate the product by
\[
\Big\|\frac{\partial_x^m\Gamma}{\langle q\rangle}\Big\|_{L^2_xL^\infty_q}\,
\big\|e^{\vartheta\langle q\rangle}\langle q\rangle^{1/2}\partial_{w_x}F\big\|_{L^\infty_xL^2_q}\,
\big\|e^{\vartheta\langle q\rangle}\langle q\rangle^{1/2}\partial^\alpha F\big\|_{L^2_{x,q}}\le CY^{1/2}W ,
\]
where the middle factor is bounded by the one-dimensional Sobolev inequality in $x$ with derivatives of $F$ of order at most two. All other terms are at most $CY$: the derivatives of $v^A_x$ of positive order are bounded, or bounded in $L^2(x)$ for the highest one, the charge and current of $F$ are at most $CY^{1/2}$ in $H^m(x)$, and so is the current $\int v_z^Af_0$ of the uniform state, because $\int v_zf_0=0$. By \eqref{eq:Yestimate}, $Y\le C\epsilon^2e^{Ct}$ as long as $CY^{1/2}\le a/t_1$ and $Y\le 1$, which for small $\epsilon$ includes all of $[0,t_1]$. 

The solution is the limit of the following iteration. It starts with the functions $F^0(t)=F(0)$, $A^0(t)=t\,\partial_tA(0)$ and $\varphi^0(t)=\varphi(0)$, and it has the same initial data at every step:
\begin{gather*}
\partial_tF^{j+1}+v_x^{A^j}\partial_xF^{j+1}+\Gamma^j\partial_{w_x}F^{j+1}=b\,v_x\,\Gamma^jf_0,\\
\lambda^2(\partial_t^2-\partial_x^2)A^{j+1}=\int v_z^{A^j}(f_0+F^{j+1}),\qquad-\lambda^2\partial_x^2\varphi^{j+1}=\int F^{j+1}.
\end{gather*}
The function $f_0+F^{j+1}$ is constant along the characteristics of a field without divergence, whose components grow at most linearly in $q$. So it stays nonnegative and keeps its mass at each $P$. In particular $\int F^{j+1}$ has mean zero and Poisson's equation can be solved. As above, $Y_{j+1}'\le C(Y_{j+1}+Y_j)+(CY_j^{1/2}-\frac a{t_1})W_{j+1}$. For small $\epsilon$, by induction, $CY_j^{1/2}\le\frac a{2t_1}$ and $Y_j\le C\epsilon^2e^{Ct}$ on $[0,t_1]$ for all $j$ with the same constants (if $C$ is the constant of the first inequality and $Y_j\le2Y(0)e^{3Ct}$, Gronwall's inequality gives the same bound for $Y_{j+1}$; for $j=0$ it holds if $C$ is large enough), and then $\int_0^{t_1}W_j\dd t\le C\epsilon^2$, for $j=0$ by the decay of $F(0)$. Let $\delta_{j+1}$ be the quantity $Y$ with $m-1$ in place of $m$ for the difference of steps $j+1$ and $j$, so $\delta_{j+1}(0)=0$. One order is lost, because the differences of the coefficients multiply $\partial_xF^j$ and $\partial_{w_x}F^j$. The same estimates give $\delta_{j+1}'\le C(\delta_{j+1}+\delta_j)+C\delta_jW_j$: the part of the force difference that grows with $\langle q\rangle$ contributes $C\delta_j^{1/2}W_j^{1/2}$ times the square root of the dissipated quantity, which is absorbed. Hence $\delta_{j+1}(t)\le C\int_0^t(1+W_j)\delta_j\dd\tau$. Divide $[0,t_1]$ into finitely many intervals, independent of $j$, on each of which $C\int(1+W_j)\dd t\le\frac14$; this is possible for small $\epsilon$. With $\Delta_j^i$ the supremum of $\delta_j$ on the $i$-th interval, $\Delta^i_{j+1}\le\frac14(\Delta^1_j+\dots+\Delta^i_j)$. By induction on $i$, $\Delta_j^i\le C_i2^{-j}$. So the iteration converges, first with $m-1$ derivatives, then by interpolation with every order below $m$, also a fractional one above $2+d/2$, and therefore in $C^1$. By the uniform bounds the limit has $m$ derivatives in the weighted space and is a classical solution.

\emph{Step 2. Uniform bounds.} Let $f=f_\epsilon$ be a classical solution on $[0,t_1]$ with this initial state, and $\alpha=b\avg{u^2}_\nu/(k\lambda)^2<1$. Proposition~\ref{prop:free} and \eqref{eq:gainbound} give
\begin{equation}\label{eq:keep}
(1-\alpha)\,\EM(t)+\tfrac1b\,\mathcal D(t)\le \FE_\epsilon\le C\epsilon^2 .
\end{equation}
So $\partial_xA$, $\partial_tA$ and $\partial_x\varphi$ are at most $C\epsilon$ in $L^2(x)$ at all times. Since $A(0)=0$, $|\avg{A(t)}|\le\int_0^t|\avg{\partial_tA}|\le C\epsilon$, and therefore $\sup|A|\le C\epsilon$ on $[0,t_1]$.

Write $f=f_0(1+s)^2$ with $s\ge-1$, and let $f^*$ be the density with $\rho_P^*$ and the given $g$. Relative entropy bounds the squared distance of square roots, because $-\ln z\ge2(1-\sqrt z)$, so $\avg{\int(\sqrt f-\sqrt{f^*})^2}\le\mathcal D\le C\epsilon^2$. At each $P$ the ratio of $\rho^*_P$ to $\rho^0_P$ is $e^{h}$ divided by its mean, with $h=-b[\eps(w,P-A)-\eps(w,P)]$ and $|h|\le d:=C\epsilon(1+|P|)$. If $d\le1$, the square root of this ratio differs from one by at most $Cd$. If $d>1$, the squared distance of the square roots of two probability densities is still at most $2$. So the squared distance is at most $C\epsilon^2(1+P^2)$ for every $P$, and $\Eg P^2<\infty$. No exponential moment of $g$ is needed. By the triangle inequality
\begin{equation}\label{eq:sbound}
\Avg{\int f_0\,s^2\dd w\dd P}\le C\epsilon^2\qquad\text{on }[0,t_1].
\end{equation}

\emph{Step 3. Limits.} From any sequence $\epsilon\to0$ we can choose a subsequence such that $2s/\epsilon\to\tilde y$ weakly-$*$ in $L^\infty(0,t_1;L^2(f_0))$, and $\partial_x\varphi/\epsilon$, $\partial_xA/\epsilon$ and $\partial_tA/\epsilon$ converge weakly-$*$ in $L^\infty(0,t_1;L^2)$. By Step 2, $A/\epsilon$ is bounded in $H^1(x)$ and Lipschitz continuous in time with values in $L^2(x)$. Since $\sup|a|^2\le C\|a\|_{L^2}\|a\|_{H^1}$ in one dimension, this gives $\sup_x|A(t)-A(t')|\le C\epsilon|t-t'|^{1/2}$, so $A/\epsilon$ converges to a limit $\tilde A$ uniformly on $[0,t_1]$, both ends included.

\emph{Step 4. The kinetic equation.} The density is initially positive and constant along the orbits, so it stays positive. Hence $\sqrt f$ is continuously differentiable and satisfies the same transport equation \eqref{eq:system} as $f$. This gives
\[
\partial_ts+v_x^A\partial_xs+\Gamma\,\partial_{w_x}s=\tfrac b2\,v_x\,\Gamma\,(1+s).
\]
Multiply by a smooth test function $\zeta(t,x,w,P)$ that vanishes for large $(w,P)$ and near $t=t_1$, integrate with respect to $\mathrm dt\,\mathrm dx\,\mathrm dw\,\mathrm dP$, and move all derivatives to $\zeta$. This is possible without extra terms because $\partial_xv^A_x+\partial_{w_x}\Gamma=0$. On the support of $\zeta$, $f_0$ is bounded below, $\Gamma$ and $s$ are at most $C\epsilon$ in $L^2$, and $v^A-v=O(\epsilon)$ uniformly. So after division by $\epsilon$ the terms with $\Gamma s$ and with $v^A-v$ are $O(\epsilon)$. The initial term converges because $2s(0)/\epsilon\to y$ uniformly on the support. The limit is the weak form of
\[
\partial_t\tilde y+v_x\partial_x\tilde y=b\,v_x\,(v_z\partial_x\tilde A-\partial_x\tilde\varphi),\qquad\tilde y(0)=y .
\]

\emph{Step 5. Charge and current.} We have $(f-f_0)/\epsilon=f_0\,(2s/\epsilon)+f_0s^2/\epsilon$, and the last term is $O(\epsilon)$ in $L^1$ by \eqref{eq:sbound}. This gives the limit of the charge and of Poisson's equation. For the current write
\[
\frac1\epsilon\int v^A_zf=\frac1\epsilon\int v_z(f-f_0)+\frac1\epsilon\int(v^A_z-v_z)f ,
\]
where the integrals are over $w$ and $P$ and $\int v_zf_0=0$ was used. The second term tends to $-\tilde A\int f_0\,\partial_pv_z$ in $L^1$, because $v^A_z-v_z=-A\,\partial_pv_z+O(A^2)$ with bounded coefficients. In the first term the part from $|P|\le R$ converges to its linear value as the charge does. The part from $|P|>R$ is, in $L^1(x)$, at most
\[
\frac1\epsilon\Avg{\int(\sqrt f-\sqrt{f_0})^2}^{1/2}\Avg{\int_{|P|>R}2v_z^2(f+f_0)}^{1/2}\le C\Big(\int_{|P|>R}(1+P^2)\,g(\mathrm dP)\Big)^{1/2},
\]
because the average of $f$ over $x$ and $w$ at fixed $P$ is $g$ at all times. This is small for large $R$, uniformly in $\epsilon$. So the wave equation for $A$ passes to the limit in its weak form, integrated against test functions $\chi(t,x)$ that need not vanish at $t=0$. The boundary terms there are $\avg{\chi\,\partial_tA(0)}$ and $\avg{\partial_t\chi\,A(0)}$, so the limit has the initial values $\tilde A=0$ and $\partial_t\tilde A=\partial_tA_{\rm lin}$.

\emph{Step 6. Conclusion.} The limit has bounded energy norm and is a weak solution of the linearized initial value problem. It may at first contain other wavenumbers and a spatial mean of $A$, for which $\mathcal Q$ need not be positive. But in the variables $\tilde y-b\,v_z\tilde A$, $\partial_t\tilde A$, $\partial_x\tilde A$ and $\avg{\tilde A}$ the linearized equations are free streaming and free wave propagation, plus couplings that are bounded on $L^2$ (the terms $b\,v_xv_z\partial_x\tilde A$ cancel), for all wavenumbers together. By Duhamel's formula and Gronwall's inequality their solution in $L^\infty(0,t_1;L^2)$ with given initial data is unique. So the limit is the linear solution of Step 1, its other parts are zero, and all subsequences have the same limit. In particular $A(\cdot,t_1)/\epsilon\to\tilde A(\cdot,t_1)$ uniformly. Since $A(\cdot,t_1)/\epsilon$ is also bounded in $H^1$, its derivative converges weakly in $L^2$, and
\[
\liminf_{\epsilon\to0}\epsilon^{-2}\EM(t_1)\ge\frac{\lambda^2}2\avg{(\partial_x\tilde A(t_1))^2}\ge\frac{(k\lambda)^2}2\avg{\cos^2kx}\,(1-O(\eta)).\qed
\]

\section{The torus inequality: Lemma~\ref{lem:B} and the sharp constant}\label{app:sharp}

\begin{proof}[Proof of Lemma~\ref{lem:B}]
Write $\phi=\bar\phi+\eta$ with $\bar\phi=\avg\phi$, $h=\eta^2$, and $\beta_j=|\hat\eta_j|^2$ for $j\ge1$, so that $\mathcal P=2\sum j^2\beta_j$ and $\avg{\eta^2}=2\sum\beta_j$. For $n\neq0$, $(\widehat{\phi^2})_n=2\bar\phi\hat\eta_n+\hat h_n$. The right side minus the left side equals $4\bar\phi^2\mathsf A-4\bar\phi\mathsf T+\mathsf B$ with
\[
\mathsf A=\sum_n(n^2-|n|)|\hat\eta_n|^2,\quad \mathsf T=\mathrm{Re}\sum_n|n|\hat\eta_n\overline{\hat h_n},\quad \mathsf B=4\mathcal P^2+4\mathcal P\avg{\eta^2}-\mathsf S,\quad \mathsf S=\sum_n|n||\hat h_n|^2 .
\]
It suffices that $\mathsf A\ge0$, which is clear, $\mathsf B\ge0$, and $\mathsf T^2\le\mathsf A\mathsf B$.

\emph{Bound on $\mathsf S$.} By the Cauchy--Schwarz inequality $|\hat h_n|^2\le C_n\sum_{j+l=n}j^2l^2|\hat\eta_j|^2|\hat\eta_l|^2$, where
\[
C_n=\sum_{\substack{j+l=n\\ j,l\neq0}}\frac1{j^2l^2}=\frac1{n^2}\Big(\frac{2\pi^2}3-\frac6{n^2}\Big).
\]
Hence $|n|C_n\le\pi^2/3$ for $|n|\ge2$, and $C_{\pm1}=2\pi^2/3-6<1$. Summing over $n$ gives $\mathsf S\le\frac{\pi^2}3\mathcal P^2\le4\mathcal P^2$, so $\mathsf B\ge4\mathcal P\avg{\eta^2}$.

\emph{Bound on $\mathsf T$.} $\mathsf T$ is the real part of $\sum_{q+r+s=0}|q|\hat\eta_q\hat\eta_r\hat\eta_s$. Symmetrize the weight to $(|q|+|r|+|s|)/3$. In each triple one index has the sign opposite to the other two, so $\mathsf T=4\,\mathrm{Re}\sum_{j,l\ge1}(j+l)\hat\eta_j\hat\eta_l\overline{\hat\eta_{j+l}}$. With $s_n=\sum_{j+l=n;\,j,l\ge1}\hat\eta_j\hat\eta_l$, a sum of $n-1$ terms,
\[
\mathsf T^2\le16\sum_{n\ge2}(n^2-n)|\hat\eta_n|^2\ \sum_{n\ge2}\frac{n|s_n|^2}{n-1}\le8\mathsf A\sum_{j,l\ge1}(j+l)\beta_j\beta_l=16\mathsf A\sum_jj\beta_j\sum_l\beta_l\le4\mathsf A\mathcal P\avg{\eta^2}\le\mathsf A\mathsf B .\qedhere
\]
\end{proof}

\begin{theorem}[Sharp coefficients on the torus]\label{thm:sharptorus}
For every density $p$ on $\T\times\T$ with $D=D(p)<\infty$,
\begin{equation}\label{eq:sharptorus}
\frac12\sum_{k\neq0}\frac{|\hat p_k|^2}{|k|^2}\le D+\frac5{12}D^2 ,
\end{equation}
and neither coefficient can be lowered while the other one is kept.
\end{theorem}

\emph{Optimality.} For $p=1+a(\cos x+\cos y)+a^2\big[\frac13(\cos2x+\cos2y)+2\cos x\cos y\big]$ the left side is $\frac{a^2}2+\frac{19}{72}a^4$ and $D=\frac{a^2}2+\frac{23}{144}a^4+O(a^6)$. The difference is $\frac5{48}a^4+O(a^6)=\frac5{12}D^2(1+O(a^2))$. The coefficient of $D$ was treated after Theorem~\ref{thm:torus}.

The proof keeps the chain rule of Theorem~\ref{thm:torus} and improves each of its one-dimensional ingredients. As there, it is enough to treat smooth positive densities: the heat flow does not increase $D$, and Fatou's lemma gives the general case. We use the notation of Section~\ref{sec:torus}. For real $\phi$ on the circle, $S=\avg{\phi^2}$ and $\mathcal P=\avg{\phi'^2}$.

\emph{Step 1. A sharper Lemma~\ref{lem:B}.} With $c=\frac{\pi^2}4-\frac{27}{64}=2.0455\ldots$,
\begin{equation}\label{eq:sharpB}
\sum_n|n|\,|(\widehat{\phi^2})_n|^2\le4\mathcal PS+c\,\mathcal P^2 .
\end{equation}
In the notation of the proof of Lemma~\ref{lem:B} the left side is $4\bar\phi^2(\mathcal P-\mathsf A)+4\bar\phi\,\mathsf T+\mathsf S$, where $\bar\phi=\avg\phi$. Since $\mathsf T^2\le4\mathsf A\mathcal P\avg{\eta^2}$, it is at most $4\bar\phi^2\mathcal P+4\mathcal P\avg{\eta^2}+\mathsf S=4\mathcal PS+\mathsf S$. In the bound for $\mathsf S$ we now count pairs. Let $X_j=j^2|\hat\eta_j|^2$ for $j\ge1$, so $\mathcal P^2=4\sum_{j,l}X_jX_l$. The Cauchy--Schwarz estimate gives
\[
\mathsf S\le2\sum_{j,l\ge1}X_jX_l\big[(j+l)C_{j+l}+|j-l|C_{|j-l|}\big]\le\frac{\mathcal P^2}2\max_{j,l}\big[(j+l)C_{j+l}+|j-l|C_{|j-l|}\big],
\]
where a term with index zero is zero. The values $nC_n=\frac1n\big(\frac{2\pi^2}3-\frac6{n^2}\big)$ are $0.58$, $2.54$, $1.97$, $1.55$ for $n=1,\dots,4$ and decrease from $n=2$ on, because $n^2>27/\pi^2$. The two indices have the same parity and differ by at least two, so the maximum is at $j+l=4$, $|j-l|=2$, and equals $2c$.

\emph{Step 2. The kernels.} For a density $q$ on the circle with $d=D(q)$ let $\lambda_n$ be the supremum of $\avg{q\bar f\,K_n*(qf)}/\avg{q|f|^2}$, which is the supremum of $\avg{q\phi^2}/(\mathcal P+n^2S)$ over real $\phi$. For $s>0$ the inequalities of Gibbs and of Lebedev--Milin give
\begin{equation}\label{eq:lams}
\avg{q\phi^2}\le\frac1s\Big[d+sS+s^2R\Big],\qquad R=\sum_{m\ge1}m\,|(\widehat{\phi^2})_m|^2 .
\end{equation}
By \eqref{eq:sharpB}, $R\le2\mathcal PS+\frac c2\mathcal P^2$. Also
\begin{equation}\label{eq:RSP}
R\le C_\pi\,S\mathcal P,\qquad C_\pi=\pi\coth\pi=3.1533\ldots
\end{equation}
For $(\widehat{\phi^2})_m=\sum_{j+l=m}\hat\phi_j\hat\phi_l$, and by the Cauchy--Schwarz inequality with the weight $j^2+l^2$
\[
2R=\sum_m|m|\,|(\widehat{\phi^2})_m|^2\le\max_{m\ne0}\Big(\sum_{j+l=m}\frac{|m|}{j^2+l^2}\Big)\sum_{j,l}(j^2+l^2)|\hat\phi_j|^2|\hat\phi_l|^2=\max_{m\ne0}\Big(\sum_{j+l=m}\frac{|m|}{j^2+l^2}\Big)\,2S\mathcal P .
\]
Since $j^2+l^2=2(j-\frac m2)^2+\frac{m^2}2$, the sum in brackets is $\pi\coth\frac{\pi m}2$ for even $m>0$ and $\pi\tanh\frac{\pi m}2$ for odd $m>0$. The maximum is at $m=2$.

For $n=1$ let $\mathcal P+S=1$ and insert $S=1-\mathcal P$ and the first bound. For $s\ge\frac12$ the maximum over $\mathcal P$ of $sS+s^2R$ is at most $s+K(s-\frac12)^2$ with $K=(2-\frac c2)^{-1}=1.0232\ldots$, and the best $s$ satisfies $K(s^2-\frac14)=d$. This gives
\begin{equation}\label{eq:ell}
\lambda_1\le\ell(d):=1+\varpi(d),\qquad \varpi(d)=K\Big(\sqrt{1+\tfrac{4d}K}-1\Big).
\end{equation}
Since $K_n\le K_1/n$ (pointwise; the kernels are positive, so nonnegative $f$ suffice), $\lambda_n\le\ell(d)/n$. For $n\ge2$ we also use \eqref{eq:RSP}. The best $s$ in \eqref{eq:lams} gives $\avg{q\phi^2}\le S+2\sqrt{C_\pi d\,S\mathcal P}$, and the supremum is the larger eigenvalue of a symmetric matrix with two rows:
\begin{equation}\label{eq:lam2}
\lambda_n\le\frac1{2n^2}\Big(1+\sqrt{1+4C_\pi n^2d}\Big),\qquad\text{so}\qquad n\lambda_n\le\frac1{2n}+\sqrt{\frac1{4n^2}+C_\pi d} .
\end{equation}

\emph{Step 3. A gain in the Lebedev--Milin inequality.}
\begin{lemma}\label{lem:weights}
Let $\omega_1=1$, $0<\omega_n<1$ for $n\ge2$, and let $0<\mathsf c<1$ be such that
\begin{equation}\label{eq:gaincond}
\frac1{n\,(1-\omega_n)}\sum_{j=1}^{n-1}j\,\omega_j\le\mathsf c\qquad\text{for all }n\ge2 .
\end{equation}
Then for every density $r$ on the circle, with $\alpha=\frac12(1-\mathsf c)$ and $\mathsf x=\sum_{n\ge1}\omega_n|\hat r_n|^2$,
\begin{equation}\label{eq:gainLM}
D(r)\ge \Theta(\mathsf x),\qquad \Theta(z):=2z-\ln\Big(1+\frac{e^{\mathsf cz}-1}{\mathsf c}\Big)\ge z+\alpha z^2-\tfrac13\alpha(1+2\alpha)z^3\quad(z\ge0),
\end{equation}
and $\Theta$ is convex and increasing.
\end{lemma}
\begin{proof}
Let $h=\sum_{n\ne0}h_ne^{in\vartheta}$ be a real trigonometric polynomial and $X_n=|h_n|^2/\omega_n$. We first show
\begin{equation}\label{eq:dualweights}
\avg{e^h}\le1+\frac1{\mathsf c}\Big(\exp\Big(\mathsf c\sum_{n\ge1}X_n\Big)-1\Big) .
\end{equation}
Let $\beta_n$ be the Taylor coefficients of $\exp\sum_{n\ge1}h_nz^n$. Then $\avg{e^h}=\sum_{n\ge0}|\beta_n|^2$, $\beta_0=1$, and $n\beta_n=\sum_{j=1}^njh_j\beta_{n-j}$. So $\beta_n=h_n+y_n$ with $n\,y_n=\sum_{j=1}^{n-1}jh_j\beta_{n-j}$, and $y_1=0$. For $n\ge2$
\[
|\beta_n|^2\le\frac{|h_n|^2}{\omega_n}+\frac{|y_n|^2}{1-\omega_n},\qquad
|y_n|^2\le\frac1{n^2}\Big(\sum_{j=1}^{n-1}j\,\omega_j\Big)\sum_{j=1}^{n-1}j\,X_j|\beta_{n-j}|^2 .
\]
With \eqref{eq:gaincond} we have for all $n\ge1$
\[
|\beta_n|^2\le X_n+\frac{\mathsf c}n\sum_{j=1}^{n-1}j\,X_j|\beta_{n-j}|^2 .
\]
The Taylor coefficients of $\frac1{\mathsf c}(\exp(\mathsf c\sum_{n\ge1}X_nz^n)-1)$ satisfy the same relation with equality. By induction they are not smaller than $|\beta_n|^2$, and their sum gives \eqref{eq:dualweights}.

Now take $h_n=\omega_n\hat r_n$ for $1\le n\le N$ and no other terms with $n>0$. Then $\avg{rh}=2\mathsf x$ and $\sum X_n=\mathsf x$ for the partial sum $\mathsf x$, and $D(r)\ge\avg{rh}-\ln\avg{e^h}\ge \Theta(\mathsf x)$. Let $N\to\infty$. With $\sigma=(1-\mathsf c)e^{-\mathsf cz}$ the first three derivatives of the logarithm in $\Theta$ are $\frac{\mathsf c}{1-\sigma}$, $-\frac{\mathsf c^2\sigma}{(1-\sigma)^2}$ and $\frac{\mathsf c^3\sigma\,(1+\sigma)}{(1-\sigma)^3}$. The first one is at most $1$, the second one is negative, and the third one decreases with $z$. At $z=0$ they are $1$, $-2\alpha$ and $2\alpha(1+2\alpha)$. So $\Theta$ is convex and increasing, and the last inequality in \eqref{eq:gainLM} follows.
\end{proof}

Inequality \eqref{eq:dualweights} follows from a norm inequality of Burbea for exponentials in spaces with a reproducing kernel~\cite{Burbea1982}; for earlier cases see~\cite{Saitoh1979,Burbea1981}, and for a general form~\cite[eq.~(2)]{Yamada2009}. With $K(z)=\sum_{n\ge1}\omega_nz^n$ and the numbers $X_n$ and $\beta_n$ of the proof it reads
\[
\sum_{n\ge1}\frac{|\beta_n|^2}{k_n}\le\frac1{\mathsf c}\Big(\exp\Big(\mathsf c\sum_{n\ge1}X_n\Big)-1\Big),\qquad\sum_{n\ge1}k_nz^n=\mathsf c\,\big(e^{K(z)/\mathsf c}-1\big),
\]
and \eqref{eq:gaincond} gives $k_n\le1$ by induction, because $k_1=\omega_1=1$ and $n\,k_n=n\,\omega_n+\frac1{\mathsf c}\sum_{j=1}^{n-1}j\,\omega_j\,k_{n-j}$. The proof above is direct.

For the weights $\omega_n=n^{-2}$ condition \eqref{eq:gaincond} holds with $\mathsf c=\frac23$, so $\alpha=\frac16$: it says $\sum_{j=1}^{n-1}\frac1j\le\frac23\cdot\frac{n^2-1}n$. This is an equality for $n=2$, and if $n$ grows by one, the right side grows by $\frac23(1+\frac1{n(n+1)})\ge\frac1n$.

\emph{Step 4. The chain.} Let $q$ be the marginal of $p$, $p(x,y)=q(x)r_x(y)$, $d=D(q)$ and $t=D-d=\avg{qD(r_x)}$. As in Theorem~\ref{thm:torus}, the left side of \eqref{eq:sharptorus} is at most
\[
H+\ell(d)\,\Avg{q\sum_{n\ge1}\omega_n|(\hat r_x)_n|^2},\qquad H=\sum_{m\ge1}\frac{|\hat q_m|^2}{m^2},
\]
for all weights with $\omega_1=1$ and $\lambda_n/\ell(d)\le\omega_n\le\frac1n$; they exist because $n\lambda_n\le\ell(d)$. By the dual form of \eqref{eq:LM}, $\sum_n\frac1n|\hat r_n|^2\le D(r)$ for every density $r$ on the circle. So $H\le d$, and the average is at most $t$. Lemma~\ref{lem:weights} gives more:
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
\item $H\le d-\kappa_qd^2$ with $\kappa_q=\frac16-0.13\,d$, if $d\le\frac14$.
\item If $d\le\frac18$ and $t\le2.38\,d$, the average is at most $t-\kappa t^2$ with $\kappa=\max(\alpha-0.13\,t,0)$. Here $\alpha$ is a number with
\begin{equation}\label{eq:alphad}
\alpha\le\tfrac16,\qquad\ell(d)\,\alpha\ge\begin{cases}\frac16-1.2\,d&(d\le0.06),\\\frac16-0.57\,d&(0.06\le d\le\frac18).\end{cases}
\end{equation}
\end{enumerate}
\emph{Proof of (i).} Let $z=d-\kappa_qd^2$ and $\alpha=\frac16$. Since $d-\alpha d^2\le z\le d$, \eqref{eq:gainLM} gives $\Theta(z)-d\ge d^3\big[0.13-2\alpha^2-\frac13\alpha(1+2\alpha)\big]=d^3\,[0.13-\frac7{54}]>0$. So $\Theta(H)\le d<\Theta(z)$ and $H\le z$.

\emph{Proof of (ii).} The function $\varpi(d)/d=4/(1+\sqrt{1+4d/K})$ decreases. Its values at $0.06$, $\frac18$, $0.15$ and $\frac14$ are $1.8947\ldots$, $1.8017\ldots$, $1.7703\ldots$ and $1.6624\ldots$ So $\ell(d)\ge\ell_0$ with $\ell_0=1+1.89\,d$ for $d\le0.06$ and $\ell_0=1+1.8\,d$ for $d\le\frac18$. For $n\ge3$ let $\omega_n=\frac2{3n}$. This is allowed: by \eqref{eq:lam2}, $n\lambda_n\le\frac16+\sqrt{\frac1{36}+C_\pi d}$. This is concave in $d$, at $d=\frac18$ it is $0.8162\ldots$ with the slope $2.42\ldots$, and $\frac23(1+1.8\,d)$ has the value $0.8166\ldots$ there and the slope $1.2$. So the concave function stays below this line for $d\le\frac18$. By \eqref{eq:lam2} for $n=2$, which is concave in $d$, $\lambda_2\le\Lambda$ with $\Lambda=\frac14+3.16\,d$ and with $\Lambda=0.2987+1.34\,d$ (the tangents at $d=0$ and $d=0.09$, rounded up). We take the first one for $d\le0.06$ and the second one for $d\ge0.06$, and $\omega_2=\Lambda/\ell_0$. Then $\frac14\le\omega_2<0.4$, so $\omega_n\le\frac1n$ for all $n$. With $\mathsf c=\frac1{2(1-\omega_2)}\ge\frac23$ condition \eqref{eq:gaincond} is an equality for $n=2$. For $n\ge3$ its left side is
\[
\frac{1+2\omega_2+\frac23(n-3)}{\frac73+(n-3)} .
\]
This lies between $\frac37(1+2\omega_2)$ and $\frac23$, and both are at most $\mathsf c$, because $2(1-\omega_2)(1+2\omega_2)\le\frac94$. So $\alpha=\frac12-\frac1{4(1-\omega_2)}\le\frac16$. Further
\[
\ell_0\,\alpha=\frac{\ell_0}2-\frac{\ell_0^2}{4\,(\ell_0-\Lambda)} ,
\]
a linear function minus the square of a linear function divided by a positive linear one, is concave in $d$. At $d=0$ it is $\frac16$, at the two ends of $[0,0.06]$ it is at least $\frac16-1.2\,d$, and at the two ends of $[0.06,\frac18]$ at least $\frac16-0.57\,d$. This proves \eqref{eq:alphad}. Since $\Theta$ is convex, $t=\avg{qD(r_x)}\ge\avg{q\,\Theta(\mathsf x_x)}\ge \Theta(\avg{q\mathsf x_x})$ with $\mathsf x_x=\sum_n\omega_n|(\hat r_x)_n|^2$. If $\kappa>0$, let $z=t-\kappa t^2$. As in (i), $\Theta(z)-t\ge t^2\big[\alpha-\kappa-(2\alpha^2+\frac13\alpha(1+2\alpha))\,t\big]\ge0$, so $\avg{q\mathsf x_x}\le z$.

It remains to show for $d,t>0$ and $\varrho=t/d$, with $\kappa_q$ or $\kappa$ replaced by zero where (i) or (ii) does not apply,
\begin{equation}\label{eq:chain}
\varpi(d)\,t\le\kappa_qd^2+\ell(d)\,\kappa\,t^2+\tfrac5{12}(d+t)^2 .
\end{equation}
For $d=0$ or $t=0$ the claim is clear.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item If $d\ge\frac14$ then $\varpi(d)\le\frac53d$, and $\frac53dt\le\frac5{12}(d+t)^2$.
\item If $\varrho\le0.42$ or $\varrho\ge2.38$ then $\varpi(d)t\le2dt\le\frac5{12}(d+t)^2$.
\item If $\frac18\le d\le\frac14$, the maximum over $t$ of $\varpi t-\frac5{12}(d+t)^2$ is $\frac35\varpi^2-\varpi d$. Divided by $d^2$ it is $\frac35g^2-g$ with $g=\varpi(d)/d$, which decreases with $d$ because $g$ does and $g>\frac56$. It is at most $0.1461$ for $d\ge\frac18$ and at most $0.1102$ for $d\ge0.15$, and $\kappa_q\ge0.147$ for $d\le0.15$ and $\kappa_q\ge0.134$ for $d\le\frac14$.
\item Let $0<d\le\frac18$ and $0.42\le\varrho\le2.38$. The number $(2-\varpi/d)/d=8/\big(K(1+\sqrt{1+4d/K})^2\big)$ decreases with $d$. So $\varpi\le2d-1.75\,d^2$ for $d\le0.06$ and $\varpi\le2d-1.58\,d^2$ for $d\le\frac18$. Also $0.13\,\ell(d)\le0.145$ and $0.16$ there. With \eqref{eq:alphad} the right side of \eqref{eq:chain} minus the left side, divided by $d^2$, is at least $\frac7{12}(\varrho-1)^2+d\,J(\varrho)$, where
\[
J=\begin{cases}-0.13+1.75\,\varrho-1.2\,\varrho^2-0.145\,\varrho^3&(d\le0.06),\\-0.13+1.58\,\varrho-0.57\,\varrho^2-0.16\,\varrho^3&(0.06\le d\le\frac18).\end{cases}
\]
Both polynomials are concave for $\varrho>0$. The first one is positive at $0.42$ and $1.19$, and so between them. For $\varrho\ge1.19$, $\frac7{12}(\varrho-1)^2+0.06\,J$ is a convex function of $\varrho\le2.38$ which is positive and increasing at $1.19$, so it is positive. The second polynomial is positive at $0.42$ and $1.7$. For $1.7\le\varrho\le2.38$ it is at least $-1.76$, and $\frac7{12}(\varrho-1)^2\ge0.28>\frac{1.76}8$.\qed
\end{enumerate}

\section{Relativistic beams in two dimensions}\label{app:unsym}

\subsection*{Proof of Theorem~\ref{thm:relbox}(a): symmetric drifts}
We follow the proof of Theorem~\ref{thm:two}. For relativistic electrons the cost of heating depends on $P$, so we compare each beam at time $t$ with a state of its own temperature $\theta T$, where $\theta\ge1$ depends on the drift and on the field. In exchange the heated beam moves more slowly along $z$, and therefore it releases less energy. This helps the bound, and it pays for the additional cost of the heating.

\emph{Step 1. Heating one beam.} Let $\mu_u(P)=Z_b(P)e^{b\,uP}/N(u)$ be the distribution of $P$ in the beam with drift $u$, and $\mathbb E_u$ its average, so $\Eg=\int\nu(\mathrm du)\,\mathbb E_u$. For every $P$ and every $\theta\ge1$, the Gibbs inequality with inverse temperature $b/\theta$ gives for the kinetic energy $K_P$ at time $t$
\[
K_P\ge-\frac\theta b\Big[S_P+\ln\avg{Z_{b/\theta}(P-A)}\Big] .
\]
This holds for every $\theta$, so we may use a different one for each beam. $S_P$ does not increase. With the definitions of $h_P$ and $\FE$, energy conservation gives, for any choice of $\theta=\theta(u)\ge1$ that does not depend on $P$,
\begin{equation}\label{eq:relrelease}
\begin{gathered}
\EM(t)\le \FE+\frac1b\int\nu(\mathrm du)\Big\{(\theta-1)\,\mathbb E_uh_P+\theta\,C_u(\theta)+\theta\,\mathbb E_u\ln\Avg{\frac{Z_{b/\theta}(P-A)}{Z_{b/\theta}(P)}}\Big\},\\
C_u(\theta)=\mathbb E_u\Big[\ln\frac{Z_{b/\theta}(P)}{Z_b(P)}-b\big(1-\tfrac1\theta\big)U_b(P)\Big].
\end{gathered}
\end{equation}

\emph{Step 2. The shift.} Let $\beta=b/\theta$ and $v_\beta=-\beta^{-1}\partial_P\ln Z_\beta=P/(\theta T+M)$, the mean velocity along $z$ at given $P$ and inverse temperature $\beta$. Let $u_\theta=\mathbb E_uv_{b/\theta}$ be the mean velocity of the beam after heating. An integration by parts gives $u_1=u$. We claim that for all real $a$
\begin{equation}\label{eq:relshift}
\mathcal R(a):=\mathbb E_u\frac{Z_\beta(P-a)}{Z_\beta(P)}\le e^{\beta u_\theta a} .
\end{equation}
Since $\mathcal R(0)=1$ and $\mathcal R'(0)=\beta u_\theta$, it is enough that $\ln\mathcal R$ is concave. Now $\mathcal R(a)$ is the integral over $P$ of $Z_\beta(P-a)\cdot\mu_u(P)/Z_\beta(P)$. By Pr\'ekopa's theorem~\cite[Theorem~6]{Prekopa1973} it is log-concave in $a$ if both factors are log-concave. With $\alpha=1/\beta$ and $M^2-P^2=1$,
\[
-\partial_P^2\ln Z_\beta=\beta\,\partial_Pv_\beta=\frac{1+1/(\alpha M)}{(\alpha+M)^2}>0 .
\]
This decreases with $\alpha$, so it is not larger for $\beta$ than for $b\ge\beta$. Hence $\ln Z_\beta$ and $\ln Z_b-\ln Z_\beta$ are concave in $P$, and \eqref{eq:relshift} follows. By Jensen's inequality the last term in \eqref{eq:relrelease} is at most $\theta\ln\avg{e^{\beta u_\theta A}}$.

\emph{Step 3. The two signs of $u$.} Let $u>0$ and choose the same $\theta=1+t$ for $u$ and $-u$. Then $u_\theta$ changes sign with $u$. Write
\[
q_\alpha=\frac1{\alpha+M},\qquad c=Tq_T=\frac T{T+M}\in(0,1),\qquad\bar c=\mathbb E_uc ,
\]
so that $u_\theta=\mathbb E_u[Pq_{\theta T}]$ and $u=\mathbb E_u[Pq_T]$; $\bar c$ is the same for $u$ and $-u$. We show in Step 5 that heating slows the beam at least by the following factor:
\begin{equation}\label{eq:relslow}
0<u_\theta\le\frac u{1+\frac12t\bar c}\qquad(t\ge0).
\end{equation}
Let $f=b\,u\,(A-\avg A)$ and $X=\avg{|\nabla f|^2}^{1/2}/k_1$. Choose $t\ge0$ such that
\begin{equation}\label{eq:relchoice}
(2t+t^2)\big(1+\tfrac12t\bar c\big)^2=X^2 .
\end{equation}
The left side increases from $0$ to $\infty$, so there is exactly one such $t$. It depends on $u$ and, through $X$, on the field at the time considered, but not on the densities $p$ below, so no exchange of an infimum with a supremum is needed. The contributions of $\avg A$ to $\theta\ln\avg{e^{\beta u_\theta A}}$ are $\pm b\,u_\theta\avg A$ and cancel. For the rest let $r=u_\theta/u$. Theorem~\ref{thm:torus} on the rectangle and the Cauchy--Schwarz inequality give
\[
\theta\ln\avg{e^{\pm rf/\theta}}=\sup_p\big\{\pm r\avg{pf}-\theta D(p)\big\}\le\sup_{D\ge0}\big\{rX\sqrt{2D+D^2}-\theta D\big\}\le t .
\]
In the last step $r^2X^2\le2t+t^2=\theta^2-1$, by \eqref{eq:relslow} and \eqref{eq:relchoice}, and $\theta(1+D)-\sqrt{\theta^2-1}\sqrt{(1+D)^2-1}\ge1$. For $u=0$ take $\theta=1$; this beam contributes nothing.

\emph{Step 4. The cost of the heating.} Let $\omega(t)=\int_0^t(\tau-\ln(1+\tau))\dd\tau=t+\frac12t^2-\theta\ln\theta$. From \eqref{eq:relZ}, $b\,U_b=b(M-1)+1+c$ and $Z_{b/\theta}/Z_b=\theta\,(1+tc)\,e^{b(1-1/\theta)(M-1)}$. Hence $\theta\,C_u(\theta)=\theta\ln\theta+\theta\,\mathbb E_u\ln(1+tc)-t(1+\bar c)$. With $\ln(1+tc)\le tc$,
\begin{equation}\label{eq:relstar}
t+\theta\,C_u(\theta)+\omega(t)\le t+\tfrac12t^2+t^2\bar c\le\big(t+\tfrac12t^2\big)\big(1+\tfrac12t\bar c\big)^2=\tfrac12X^2 .
\end{equation}
For every real $h$, $\sup_{t\ge0}\{th-\omega(t)\}=\kappa_1(h)$. So $t\,\mathbb E_uh_P-\omega(t)=\mathbb E_u[t\,h_P-\omega(t)]\le\mathbb E_u\kappa_1(h_P)$ for each sign of $u$. The integral in \eqref{eq:relrelease} is therefore at most
\[
\Eg\kappa_1(h_P)+\int\nu(\mathrm du)\,\frac{X^2}2=\Eg\kappa_1(h_P)+\frac{b^2\avg{u^2}_\nu}{2k_1^2}\avg{|\nabla A|^2} ,
\]
and $\frac{\lambda^2}2\avg{|\nabla A|^2}\le\EM(t)$ gives \eqref{eq:relbox}.

\emph{Step 5. Heating slows the beam.} We prove \eqref{eq:relslow}. For a function $\phi$ of $M$, $\mathbb E_u[P\phi]$ is an integral over $P>0$ with the positive weight $\frac2{N(u)}Z_b(P)\,P\sinh(b\,uP)$. So $u_\theta>0$. Since $q_T-q_{\theta T}=tT\,q_Tq_{\theta T}$ and both $q_T$ and $q_{\theta T}$ decrease with $P>0$, Chebyshev's inequality for this weight gives
\[
u-u_\theta=tT\,\mathbb E_u[P\,q_Tq_{\theta T}]\ge tT\,\frac{\mathbb E_u[Pq_T]\,\mathbb E_u[Pq_{\theta T}]}{\mathbb E_uP}=\frac{tT\,u\,u_\theta}{\mathbb E_uP} .
\]
It remains to show $T u/\mathbb E_uP\ge\frac12\bar c$, that is
\begin{equation}\label{eq:relturan}
\mathbb E_uP\;\mathbb E_uq_T\le2u .
\end{equation}
Here $\mu_u$ is proportional to $(T+M)e^{-b(M-uP)}$. With $\gamma=(1-u^2)^{-1/2}$, $\zeta=b/\gamma$ and the rapidity as variable of integration, one finds $\int(T+M)e^{-b(M-uP)}\dd P=2\gamma^2K_2$ and, in terms of modified Bessel functions at $\zeta$,
\[
\mathbb E_uq_T=\frac{K_1}{\gamma K_2},\qquad\mathbb E_uP=\gamma u\,\frac{K_3}{K_2} .
\]
So \eqref{eq:relturan} is $K_1K_3\le2K_2^2$. By the recurrences $K_3=K_1+\frac4\zeta K_2$ and $K_2=K_0+\frac2\zeta K_1$,
\[
2K_2^2-K_1K_3=2K_0K_2-K_1^2>0 ,
\]
since $K_1^2\le K_0K_2$ by the Cauchy--Schwarz inequality in $K_n(\zeta)=\int_0^\infty e^{-\zeta\cosh\eta}\cosh(n\eta)\dd\eta$, written as $K_1^2\le\big(\int e^{-\zeta\cosh\eta}\cosh^2\eta\big)K_0=\frac12(K_0+K_2)K_0\le K_0K_2$.
\qed

\subsection*{Proof of Theorem~\ref{thm:relbox}(b): drifts up to $0.9\,c$}
No symmetry of $\nu$ is needed, but the drift velocities are limited to Lorentz factors up to $2.29$. We use the notation of the proof of (a), $a=\frac65$, and all modified Bessel functions $K_n$ are taken at $\zeta=b/\gamma$, with $\gamma$ the Lorentz factor of the drift in question.

\emph{The idea.} In part (a) the mean of $A$ dropped out by symmetry. In general it remains, because heating slows different beams by different factors. We therefore compare the beam with drift $u$ with a beam of another drift $v$, and choose $v$ such that all beams are slowed by one common factor. Then the mean of $A$ is multiplied by $\avg u_\nu=0$. The price is a relative entropy, and what remains is an inequality in four real variables, which we prove by interval arithmetic.

\emph{Step 1. Comparison with a beam of another drift.} Let $\mu_v$ be the distribution of $P$ in a beam with drift $v$, defined like $\mu_u$. For $\psi(P)=\ln\avg{Z_\beta(P-A)/Z_\beta(P)}$ the Gibbs inequality $\mathbb E_u\psi\le D(\mu_u|\mu_v)+\ln\mathbb E_ve^\psi$ and \eqref{eq:relshift}, which holds for a beam with any drift $v\in(0,1)$, whether or not $\nu$ contains it, give
\begin{equation}\label{eq:twodrifts}
\mathbb E_u\ln\Avg{\frac{Z_\beta(P-A)}{Z_\beta(P)}}\le\mathcal D(u,v)+\ln\avg{e^{\beta v_\theta A}},\qquad v_\theta=\mathbb E_v\frac P{\theta T+M},
\end{equation}
where $\mathcal D(u,v)=\ln N(v)-\ln N(u)-b(v-u)\mathbb E_uP$ is the relative entropy $D(\mu_u|\mu_v)$.

\emph{Step 2. One slowing factor for all beams.} For $z\ge0$ let
\begin{equation}\label{eq:gz}
\varsigma(z)=\tfrac1{10}\,s\,\omega+\tfrac1{50}\,s^2\omega(\omega+2),\qquad \omega=\sqrt{1+z}-1,\quad s=\frac{10}{10+b}.
\end{equation}
Let $z\ge0$ be the solution of $z(1+\varsigma(z))=b^2\avg{|\nabla A|^2}/(ak_1^2)$, which exists and is unique because the left side increases from $0$ to $\infty$. Let $\hat r=(1+\varsigma(z))^{-1/2}$, and for the beam $u$
\[
\theta=\sqrt{1+zu^2},\qquad t=\theta-1 .
\]
These numbers depend on the field at the time considered and on $u$, not on densities. For $u>0$ choose $v\in(0,1)$ with $v_\theta=\hat ru$. This is possible in exactly one way, and $v$ depends continuously on $u$ and the field, because $v_\theta$ is continuous in $v$, increases strictly and has the limits $0$ and $1$. Its derivative is $b$ times the covariance of the increasing functions $P$ and $P/(\theta T+M)$ under $\mu_v$, and for $v\to1$ the weight $Z_b(P)e^{bvP}$ moves to $P\to\infty$, where $P/(\theta T+M)\to1$. For $u<0$ take the mirror image, for $u=0$ nothing is needed. In \eqref{eq:relrelease} the mean of $A$ now contributes $\int\nu(\mathrm du)\,b\,\hat r\,u\avg A=0$. For the rest let $f=bu(A-\avg A)$ and $X=\avg{|\nabla f|^2}^{1/2}/k_1$, so $\hat r^2X^2=azu^2=a(\theta^2-1)$. By Theorem~\ref{thm:sharptorus},
\[
\theta\ln\avg{e^{\hat rf/\theta}}\le\sup_{D\ge0}\Big\{\hat rX\sqrt{2D+D^2/a}-\theta D\Big\}\le at ,
\]
since $(\theta^2-1)(Y^2-a^2)\le(\theta Y-a)^2$ for $Y=D+a$. Further $\frac12X^2=\frac a2zu^2(1+\varsigma)=at+\frac a2t^2+\frac a2\varsigma zu^2$, and $th\le\frac1{20}t^2+5(h^+)^2$. So the theorem follows, as in Step 4 of the proof of (a), if for $0<u\le\frac9{10}$
\begin{equation}\label{eq:unsymstar}
\theta\,C_u(\theta)+\theta\,\mathcal D(u,v)\le\tfrac{11}{20}t^2+\tfrac35\,\varsigma(z)\,z\,u^2 .
\end{equation}

\emph{Step 3. Bounds with Bessel functions.} The ratios $K_0/K_1$, $K_1/K_2$, $K_2/K_3$ increase with $\zeta$: for $n<m$ the derivative of $\ln(K_n/K_m)$ is $\avg{\cosh}_m-\avg{\cosh}_n$ with the weights $e^{-\zeta\cosh\eta}\cosh(n\eta)$, and $\cosh(m\eta)/\cosh(n\eta)$ increases. Hence $K_1K_3/K_2^2=2-2\frac{K_0}{K_1}\frac{K_1}{K_2}+\big(\frac{K_1}{K_2}\big)^2$ decreases, because $K_1^2\le K_0K_2$. For a drift $v$ put
\[
\chi=\mathbb E_v\frac T{T+M}=\frac{K_1}{\zeta\gamma^2K_2},\qquad m=\frac\chi{1+\chi},\qquad p=(1+\chi)\frac{K_2^2}{K_1K_3} .
\]
$\chi$, $m$ and $p$ do not increase with $v$. Indeed $K_1K_3/K_2^2$ does not decrease, since $\zeta=b/\gamma$ decreases. With $y=K_0/K_1<1$ we have $1/\chi=\gamma^2(2+\zeta y)=2\gamma^2+b\,\gamma y$, and the derivative of $\gamma y$ with respect to $\gamma$ is $\zeta(1-y^2)>0$.

(i) \emph{Heat.} Let $c_1(\sigma)=-\ln(1-\sigma)-\sigma$, $\tau=1-\frac1\theta$ and $c=\frac T{T+M}$. Then $1-\tau\,\frac M{T+M}=\frac{1+tc}\theta$, and so $2c_1(\tau)-c_1\big(\tau\frac M{T+M}\big)=\ln\theta+\ln(1+tc)-\tau(1+c)$. Hence $C_u(\theta)=\mathbb E_u\big[2c_1(\tau)-c_1\big(\tau\tfrac M{T+M}\big)\big]\le2c_1(\tau)-c_1(\tau(1-\chi))$, by \eqref{eq:relZ} and Jensen's inequality, with $\chi$ at the drift $u$.

(ii) \emph{Slowing.} We claim $v(1+tm)^{-1}\le v_\theta\le v(1+tm)^{-p}$. Let $\avg\cdot_*$ be the average over $P>0$ with the weight $P\sinh(bvP)e^{-bM}$. Then $v_\theta/v=\avg{(1+tT/(T+M))^{-1}}_*$, because $\mu_v$ is proportional to $(T+M)e^{-b(M-vP)}$ and $v_1=v$. With the rapidity as variable of integration, $\int_{P>0}P\sinh(bvP)e^{-bM}\dd P=\gamma^2v\,K_2$. An integration by parts gives $\avg{1/M}_*=K_1/(\gamma K_2)=\chi/T$. Since $\xi\mapsto T\xi/(1+T\xi)$ is concave, $\avg{T/(T+M)}_*\le m$, and $\xi\mapsto(1+t\xi)^{-1}$ is convex and decreasing. This is the lower bound. Let $q=1/(\theta T+M)$, so $v_\theta=\mathbb E_v[Pq]$ and $\partial_\theta v_\theta=-T\,\mathbb E_v[Pq^2]$. These are integrals over $P>0$ with the positive weight $Z_b(P)\,P\sinh(bvP)$, up to a constant, so the Cauchy--Schwarz inequality gives $\mathbb E_v[Pq]^2\le\mathbb E_v[Pq^2]\,\mathbb E_vP$. Hence
\[
-\frac{\mathrm d\ln v_\theta}{\mathrm d\theta}\ge\frac{T\,v_\theta}{\mathbb E_vP}\ge\frac{Tv/\mathbb E_vP}{1+tm}=\frac{pm}{1+tm},
\]
since $\mathbb E_vP=\gamma vK_3/K_2$ gives $Tv/\mathbb E_vP=K_2/(b\gamma K_3)$, and this is $pm=\chi K_2^2/(K_1K_3)$. Integration gives the upper bound.

With $\chi,m,p$ at the drift $u$ and the monotonicity above, (ii) shows for the $v$ of Step 2
\begin{equation}\label{eq:vrange}
v\le u_+:=\hat ru\,(1+tm)\ \text{ if }v\ge u,\qquad v\ge u_-:=\hat ru\,(1+tm)^p\ \text{ if }v\le u .
\end{equation}

(iii) \emph{Relative entropy.} $\mathcal D(u,v)=\int_u^v(v-x)(\ln N)''(x)\dd x$, and with $h=K_3/K_2=K_1/K_2+4/\zeta$ and $\rho=K_1/K_2$
\[
(\ln N)''(v)=\gamma^4\big[\zeta h+v^2(4-\zeta^2\rho')\big]\le\Lambda(v):=\gamma^4(4+4v^2)+b\gamma^3 ,
\]
because $\rho'\ge0$ and $\rho\le1$. $\Lambda$ increases, so $\mathcal D(u,v)\le\frac12\Lambda(\max(u,v))(v-u)^2$.

(iv) \emph{Algebraic bounds.} $K_1/K_2=\zeta/(2+\zeta y)$ with $y=K_0/K_1$, and
\begin{equation}\label{eq:ybounds}
\frac\zeta{\sqrt{\zeta^2+\zeta+\frac1{10}}}\le y\le\sqrt{\frac\zeta{\zeta+1}} .
\end{equation}
Here $y'=y^2+y/\zeta-1$. For the function $w$ on the right $w'<w^2+w/\zeta-1$, because $(2\zeta+1)^2>4\zeta(\zeta+1)$. If $y\ge w$ at some point, then from there on $y-w$ would grow exponentially, but $y<1$. For the function on the left the opposite inequality holds, because $(\zeta+c)^2(\zeta^2+\zeta+c)>\zeta^2(\zeta+\frac12)^2$ for $c=\frac1{10}$, and the same argument applies.

\emph{Step 4. The elementary inequality.} By Step 3, \eqref{eq:unsymstar} holds if
\begin{equation}\label{eq:unsymfinal}
\theta\big[2c_1(\tau)-c_1(\tau(1-\chi))\big]+\tfrac\theta2\Lambda(u_*)\,\Delta^2\le\tfrac{11}{20}t^2+\tfrac35\varsigma(z)zu^2
\end{equation}
both for $u_*=\max(u,u_+)$, $\Delta=(u_+-u)^+$, where $u_+<1$ is part of the claim if $\Delta>0$, and for $u_*=u$, $\Delta=(u-u_-)^+$. The variables are $b>0$, $z>0$, $0<u\le\frac9{10}$, and $y$ in the interval \eqref{eq:ybounds}. We proved this by interval arithmetic and bisection, with a program that is published with this paper (Appendix~\ref{app:numerics}).

\emph{Variables.} We use $s$, $\omega$ and $u$, and divide \eqref{eq:unsymfinal} by $t^2$. Let $w=s(\omega+2)$, $R=(t+2)/(\omega+2)$, $\kappa=\frac{1+t}{2+t}$ and $e=(\frac1{10}+\frac w{50})R$. Then $\varsigma=s\omega(\frac1{10}+\frac w{50})$ and $s\theta=\kappa wR$. With $t(t+2)=u^2\omega(\omega+2)$ one finds
\[
\begin{gathered}
\frac{\varsigma zu^2}{t^2}=\mathcal Q:=\frac{wRe}{u^2},\qquad\frac{u_+-u}{st}=\delta_+:=\frac{u\hat rm}s-\frac{e\,\hat r^2}{(1+\hat r)\,u},\\
\frac{u-u_-}{st}=\frac eu\,\delta_-,\qquad\delta_-:=\frac{\hat r^2}{1+\hat r}-\frac{u^2\hat rm}{s\,e}\,\varphi,\qquad\varphi:=\frac{(1+tm)^p-1}{tm} .
\end{gathered}
\]
So \eqref{eq:unsymfinal} says for the two choices of $\Delta$
\[
H+\tfrac12\kappa wR\,s\Lambda(u_*)\,(\delta_+^+)^2\le\tfrac{11}{20}+\tfrac35\mathcal Q,\qquad
H+\tfrac12\kappa\,s\Lambda(u)\,e\,(\delta_-^+)^2\,\mathcal Q\le\tfrac{11}{20}+\tfrac35\mathcal Q .
\]
Here $H=2\xi(t)-(1-\chi)^2c(\tau(1-\chi))/\theta$ with the functions $\xi(t)=((1+t)\ln(1+t)-t)/t^2=\int_0^1\frac{1-x}{1+tx}\dd x$, which decreases, and $c(\sigma)=c_1(\sigma)/\sigma^2=\sum_{n\ge2}\sigma^{n-2}/n$, which increases. Both have the value $\frac12$ at zero. With $\bar\zeta=s\zeta=10(1-s)/\gamma$ and $N=2s+\bar\zeta y$,
\[
\begin{gathered}
\frac\chi s=\frac1{\gamma^2N},\qquad\frac{K_1K_3}{K_2^2}=\frac{\bar\zeta^2}{N^2}+\frac{4s}N,\qquad\frac{\bar\zeta}{\sqrt{\bar\zeta^2+s\bar\zeta+s^2/10}}\le y\le\sqrt{\frac{\bar\zeta}{\bar\zeta+s}},\\
s\Lambda(v)=s\gamma_v^4(4+4v^2)+10(1-s)\gamma_v^3,\qquad\gamma_v=(1-v^2)^{-1/2} .
\end{gathered}
\]
These expressions are regular for $0\le s\le1$, so the limits $b\to\infty$ and $b\to0$ are included. The program also uses that $u\le R\le1$, because $(1+t)^2-u^2(1+\omega)^2=1-u^2$ and $t\le\omega$; that $p\le1$, because both bounds in (ii) hold for all $t\ge0$; that $1\le K_1K_3/K_2^2\le2$; and that $H\le\xi(t)+\chi$, because $c_1$ is convex and $c_1'(\tau)=t$.

\emph{Regions.} The first region is $\omega\le2$, with the variables $s,\omega,u$. The second one is $\omega\ge2$, $x:=s\omega\le32$, with the variables $\eta=1/\omega$, $x$, $u$. There $t/\omega=\rho:=\sqrt{\eta^2+u^2(1+2\eta)}-\eta$, $R=(\rho+2\eta)/(1+2\eta)$, $st=x\rho$ and $w=x(1+2\eta)$, so that every term has finite bounds on the boxes that touch $\eta=0$. The third one is $x\ge32$, with the variables $\iota=1/x$, $s$, $u$ and $\eta=s\iota$. There $w$ and $\mathcal Q$ tend to infinity as $\iota\to0$. Of $\mathcal Q$ only the lower bound $\mathcal Q\ge\frac w{10}+\frac{w^2}{50}$ with $w\ge x$ is used, which holds because $R\ge u$. On the left sides we use $\delta_+\le u\hat rm/s$ and $\delta_-\le\hat r^2$. What remains contains only the products
\[
\begin{gathered}
x\hat r=\Big(\iota^2+\frac\iota{10}+\frac{1+2\eta}{50}\Big)^{-1/2},\qquad w\hat r^2=\iota\,(1+2\eta)\,(x\hat r)^2,\\
e\,\hat r^2\le\iota,\qquad u_+=u\Big(\hat r+x\hat r\,\rho\,\frac ms\Big),
\end{gathered}
\]
which are regular at $\iota=0$. So on each region the program works on a bounded box, whose boundary contains the limits. At a corner of a region a limit may depend on the direction, for example if $u$ and $\eta$ tend to zero together. No such limit is needed: the bounds on a box that touches the boundary hold at all its inner points. As $u\to0$ only $\mathcal Q$ and the negative term of $\delta_+$ can be unbounded. The latter has the favourable sign. For the second choice of $\Delta$ the terms with $\mathcal Q$ are collected with the coefficient $\frac35-\frac12\kappa\,s\Lambda(u)\,e\,(\delta_-^+)^2$. If its lower bound on a box is not negative, a lower bound of $\mathcal Q$ is enough. Otherwise the program needs an upper bound of $\mathcal Q$ and accepts the box only if $u$ is bounded away from zero on it.

\emph{Rounding.} The program uses only the operations $+,-,\times,/$ and the square root, which are correctly rounded by the IEEE standard. After each one the lower end of the result is moved to the next smaller floating-point number and the upper end to the next larger one. No other library function is used. For the logarithm, five substitutions $\ln(1+y)=2\ln(1+y')$, $y'=y/(1+\sqrt{1+y})$, are followed by the series of $2\,\mathrm{artanh}\frac{y'}{2+y'}$ with a geometric bound of its remainder. The function $\xi$ is bounded above by an alternating series or by this logarithm. The increasing function $c$ is bounded below by a partial sum of its series, which has positive terms, for arguments up to $\frac12$, and by this logarithm for larger ones, where the argument may be replaced by $1-2^{-9}$ if it is larger than that. The function $\varphi$ is bounded below by this logarithm and a partial sum of the exponential series, or by zero. The three regions need $5927$, $54\,495$ and $931$ boxes. By direct quadrature, without the bounds of Step 3, the largest ratio of the two sides of \eqref{eq:unsymstar} that we found is $0.91$, for cold beams and weak fields.\qed

\begin{remark}
With $\frac12$ instead of $\frac5{12}$ in the torus inequality we have $a=1$ in Step 2, and with $th\le\delta t^2+\frac{(h^+)^2}{4\delta}$ the right side of \eqref{eq:unsymstar} becomes $(\frac12-\delta)\,t^2+\frac12\,\varsigma(z)\,z\,u^2$. Divide by $t^2$ and let first $z\to0$ at fixed $b$ and then $b\to\infty$. The left side tends to $\frac12$ and the right side to $\frac12-\delta$. So the argument fails for every $\delta>0$: for cold beams nothing is left for the term with $h_P$. Quadrature at sample points suggests that better estimates could raise the bound $\frac9{10}$ a little: the largest ratio that we found for $|u|\le0.93$ is below $0.92$. For faster beams the same quadrature gives violations of \eqref{eq:unsymstar} with the function $\varsigma$ of \eqref{eq:gz}. For $|u|=0.95$ the ratio reaches $1.3$, for hot beams and weak fields, and at $b=6$, $z=10^{-3}$ and $|u|=0.98$ it is $3.6$. So faster beams need another comparison, and Open Question 1 remains.
\end{remark}

\section{Complements to Sections \ref{sec:one}, \ref{sec:two}, \ref{sec:cold} and \ref{sec:scope}}\label{app:complements}

\subsection{Magnetic seeds (Theorem~\ref{thm:one}(b))}\label{app:seed}
We show $\FE\le\EM(0)$ for the initial state of Theorem~\ref{thm:one}(b). Let $f_1$ be the density of $p$, and $p_P(x)=f_1(P-A_0(x))/g(P)$ the density in $x$ at fixed $P$. The electrons are Maxwellian in $w$, and in \eqref{eq:budget} the terms with $w$ cancel. What remains is
\[
\FE-\EM(0)=\tfrac12\avg{p^2}+\tfrac1b\Eg\avg{p_P\ln p_P}-\tfrac12\Eg P^2=\tfrac1b\Eg\avg{p_P\ln p_P}-\tfrac12\avg{A_0^2} .
\]
Here $\Eg\avg{p_P\ln p_P}$ is the average over $x$ of the relative entropy of $f_1(\cdot-A_0(x))$ with respect to its own average $g$. Write $D(\cdot\,|\,\cdot)$ for relative entropy. Then
\[
\Eg\avg{p_P\ln p_P}=\big\langle D\big(f_1(\cdot-A_0)\,|\,g\big)\big\rangle=\big\langle D\big(f_1(\cdot-A_0)\,|\,f_1\big)\big\rangle-D(g\,|\,f_1)\le\tfrac b2\avg{A_0^2}.
\]
The last step uses the convexity of relative entropy, beam by beam, and its value $\frac b2A_0^2$ for two Maxwellians of variance $1/b$ whose means differ by $A_0$.\qed

\subsection{Every wavelength (Theorem~\ref{thm:all}(b) and (c))}\label{app:long-box}
(b) Let $a$ be as in Theorem~\ref{thm:all}(b). Let $\varrho_P=\frac{Z(P-a)}{N\,Z(P)}$ for $|P|\le R$ and $\varrho_P=0$ otherwise, with $N$ such that $\Eg\varrho_P=1$. For large $R$ we have $N>1$, and $\varrho_P$ is bounded. Let $\vartheta$ be $k=2\pi/L$ times the coordinate along the side of length $L$. For small $\epsilon,\delta>0$ let $\chi(\vartheta)$ be smooth with values in $[0,1]$, equal to one on an interval that is the fraction $(1-\epsilon)\delta$ of the circle, and zero outside a larger interval that is the fraction $\delta$. Take the potential $A=a\chi$, no other fields, and
\[
\rho_P=r_P\,\frac{e^{-b\,\eps(w,P-A)}}{Z(P-A)},\qquad r_P=1+(\varrho_P-1)\,(\chi-\avg\chi) .
\]
For small $\delta$ this is not negative. Since $\avg{r_P}=1$ and $\Eg r_P=1$, the state is admissible and neutral. By \eqref{eq:budget}, with $\chi'=\mathrm d\chi/\mathrm d\vartheta$,
\[
b\,\FE=\tfrac{b\,(k\lambda)^2a^2}2\avg{\chi'^2}+\Avg{\Eg\Big[r_P\ln r_P-r_P\ln\frac{Z(P-A)}{Z(P)}\Big]} .
\]
Where $\chi=1$ we have $r_P=\varrho_P+(1-\varrho_P)\avg\chi$, and the function in the average is at most $-\ln N+C\delta$; for $|P|>R$ the term $r_P\ln r_P$ is not of order $\delta$, but it is negative. Where $\chi=0$ it is $\Eg r_P\ln r_P=O(\delta^2)$, because $\Eg(\varrho_P-1)=0$. Elsewhere it is bounded, since $|\ln\frac{Z(P-A)}{Z(P)}|\le C(1+|P|)$. So $b\,\FE\le\delta\,\big[-(1-\epsilon)\ln N+C\epsilon+C\delta\big]+C(\epsilon,\delta)\,k^2$. Choose $\epsilon$, then $\delta$, and then $k$ small.

(c) If $u_1=u_2$, the condition is $\cosh(b\,au_1)\le e^{b\,a^2/2}$, which holds for all $a$ exactly when $bu_1^2\le1$. If $u_1<u_2$, let $q=\frac{u_1}{u_1+u_2}$, the density fraction of the faster beam, and $\ell=\ln\frac{u_2}{u_1}=\ln\frac{1-q}q$. At $a=2\ell/(b(u_1+u_2))$ one finds $\Eg e^{b\,aP}=e^{(1-2q)\ell}$. This exceeds $e^{b\,a^2/2}$ if and only if $b\,(u_1+u_2)^2(1-2q)>2\ell$, that is, if \eqref{eq:twobeams} fails. Conversely, up to its sign $P$ is $(u_1+u_2)(\xi-q)$, where $\xi=1$ with probability $q$ and $\xi=0$ otherwise. For such a variable Kearns and Saul~\cite[Lemma~1]{KearnsSaul1998} prove $\Eg e^{hP}\le\exp\big(\frac{1-2q}{4\ell}(u_1+u_2)^2h^2\big)$ for all real $h$, and with $h=b\,a$ this is at most $e^{b\,a^2/2}$ if \eqref{eq:twobeams} holds.\qed

\subsection{Two dimensions (Theorem~\ref{thm:two} and Remark~\ref{rem:total})}\label{app:spread}
We prove \eqref{eq:gainP} and the other statements of Theorem~\ref{thm:two}, in the notation of its proof. If we drop the term with $A^2$ and use the torus inequality at each $P$, as in the idea at the beginning of Section~\ref{sec:two}, we find $\Eg P^2=\avg{u^2}_\nu+\frac1b$ in place of $\avg{u^2}_\nu$. To gain the difference we keep this term and average over the thermal part of $P$ before we use the torus inequality.

\emph{Proof of \eqref{eq:gainP}.} 
We write $P=P_1+u$ with $P_1$ Gaussian of variance $1/b$ and $u$ distributed by $\nu$. We fix $u$ and put
\[
f=b\,u\,(A-\avg A),\qquad X=\frac{\avg{|\nabla f|^2}^{1/2}}{k_1},\qquad\beta=\sqrt{1+X^2}\ge1 .
\]
The number $\beta$ depends on $u$ and on the field at the time considered, but not on $P_1$ and not on $p$. It is chosen such that a linear function of $D$ can replace $D+\frac12D^2$ at the value of $D$ that matters; then the supremum over $p$ becomes the logarithm of an average of an exponential, and we can average over $P_1$. We have $D+\frac12D^2\ge\beta D-\frac12(\beta-1)^2$, because the difference of the two sides is $\frac12(D-\beta+1)^2$. We also use that $\sup_p\{\avg{p\psi}-\beta D(p)\}=\beta\ln\avg{e^{\psi/\beta}}$ for every bounded function $\psi$. Together they give
\[
\mathcal G_P\le\beta\ln\Avg{e^{b(AP-A^2/2)/\beta}}+\tfrac12(\beta-1)^2 .
\]
Now we average over $P_1$ and use Jensen's inequality for the logarithm. Since $P_1$ has the variance $1/b$ and $\beta\ge1$, the average of the exponential is, at each point of the box,
\[
\exp\Big(\frac{b\,uA}\beta+\frac{b\,A^2}{2\beta}\Big(\frac1\beta-1\Big)\Big)\le e^{b\,uA/\beta} .
\]
So for the beam with drift $u$ the average of $\mathcal G_P$ over $P_1$ is at most
\begin{equation}\label{eq:onebeam}
b\,u\avg A+\beta\ln\avg{e^{f/\beta}}+\tfrac12(\beta-1)^2 .
\end{equation}

\emph{The torus inequality.} For a density $p$ on the rectangle with $D=D(p)$, the Cauchy--Schwarz inequality and Theorem~\ref{thm:torus} give $\avg{pf}\le X\sqrt{2D+D^2}$. Here $X^2=\beta^2-1$ and $2D+D^2=(1+D)^2-1$. Hence
\[
\beta\ln\avg{e^{f/\beta}}=\sup_p\big\{\avg{pf}-\beta D(p)\big\}\le\sup_{D\ge0}\Big\{\sqrt{\beta^2-1}\,\sqrt{(1+D)^2-1}-\beta D\Big\}\le\beta-1 .
\]
For the last step let $y=1+D$. The claim is $\sqrt{\beta^2-1}\sqrt{y^2-1}\le\beta y-1$, and after squaring both sides it says $(\beta-y)^2\ge0$. So \eqref{eq:onebeam} is at most
\[
b\,u\avg A+(\beta-1)+\tfrac12(\beta-1)^2=b\,u\avg A+\tfrac12X^2=b\,u\avg A+\frac{b^2u^2}{2k_1^2}\avg{|\nabla A|^2} .
\]
We average over $u$. The first term vanishes, because $\avg u_\nu=0$, and we have \eqref{eq:gainP}.

\emph{The other statements of Theorem~\ref{thm:two}.} We have $S_P(0)+\ln Z(P)=h_P-1-\frac b2P^2$, so $\mathcal N=\FE+\frac1b\Eg[1-h_P-e^{-h_P}+\kappa(h_P)]$, and $h+e^{-h}\ge1$. For a magnetic seed, $\FE\le\EM(0)$ as in the proof of Theorem~\ref{thm:one}(b), which does not depend on the dimension of the box. For bounded $A_0$ and bounded drifts $\Eg\kappa(h_P)$ is finite. Indeed $\kappa(h)\le C(1+h^2)$ for every $h$, and $h_P=D(p_P)\le\max_{x,x'}\ln\frac{f_1(P-A_0(x))}{f_1(P-A_0(x'))}\le C(1+|P|)$ with $p_P$ and $f_1$ as in Appendix~\ref{app:seed}, because $|(\ln f_1)'(p)|\le b(|p|+\sup|u|)$.

\emph{The function $\kappa$ in \eqref{eq:kappa}.} The derivative of the bracket is $1+D-e^{D-h}$. For $h\le0$ it is not positive, so $\kappa(h)=0$. For $h>0$ it changes sign once, at the solution $D_*>0$ of $D_*-\ln(1+D_*)=h$, because the left side of this equation increases. So $\kappa(h)=\frac12D_*^2-1+e^{-h}=\frac13D_*^3+O(D_*^4)$ with $h=\frac12D_*^2+O(D_*^3)$.

\emph{Optimality (Remark~\ref{rem:opttwo}).} The initial states of Appendix~\ref{app:limit} equal the uniform state for all $P$ outside a compact set, and on it the expansion of the entropy is uniform. So $h_P=O(\epsilon^2)$ uniformly, $\Eg\kappa(h_P)=O(\epsilon^3)$ and $\mathcal N=\FE+O(\epsilon^3)$. As in Theorem~\ref{thm:sharp}, the statement is about solutions that keep the symmetries of the initial state, here also the independence of the second coordinate, and the existence statement is that of Theorem~\ref{thm:sharp}.

\emph{Small $\FE$ alone is not enough.} Choose a set of canonical momenta that holds a fraction $h^{-2}$ of the electrons, and cool all of these electrons in the plane from $T$ to $Te^{-h}$, without fields. As $h\to\infty$, $\FE=(h-1+e^{-h})/(bh^2)\to0$, but $\mathcal N=\kappa(h)/(bh^2)\to1/(2b)$. Such a uniform state does not by itself produce fields.

\emph{The total entropy is not enough (Remark~\ref{rem:total}).} We construct the state of the remark. (The entropies at each $P$ forbid a solution that connects it with the reference state.) Let $k_1=1$ and $f=a(\cos x+\cos y)+a^2\cos x\cos y$. Expanding in $a$, $\ln\avg{e^f}-\frac12\avg{|\nabla f|^2}=\frac{3}{32}a^4+O(a^6)$. Fix $a$ so small that this is positive, and then $r$ with $1<r<\ln\avg{e^f}/\frac12\avg{|\nabla f|^2}$. A fraction $\epsilon$ of the electrons has the drift $s$, the others have $-\epsilon s/(1-\epsilon)$, so $\avg{u^2}_\nu=\epsilon s^2/(1-\epsilon)$. Choose $\lambda$ such that $\lambda^2=r\,b\avg{u^2}_\nu$. Take $A=f/(bs)$, the electrostatic field from Poisson's equation, $p_P\propto\exp(b(AP-\frac{A^2}2))$, and in the plane Maxwellians with the same temperature $Te^{\delta}$ for all $P$, $\delta=\Eg D_P$. Then $\Eg S_P$ is that of the reference state, and the kinetic energy is lower by $G[A]-(e^\delta-1-\delta)/b$. As $s\to\infty$ at fixed $\epsilon$, the limit of $b\,G[A]$ is at least $\epsilon\ln\avg{e^f}$, since in this limit the slow electrons contribute at least zero by Jensen's inequality. The exponent in $p_P$ is $\frac Psf-\frac{f^2}{2bs^2}$, so $D_P\le C(1+\frac{|P|}s)$ and $p_P\le e^{C(1+|P|/s)}$ with $C$ independent of $s\ge1$. In the limit $P/s$ is $1$ for the fast and $-\frac\epsilon{1-\epsilon}$ for the slow electrons. Hence $\delta$ tends to $\epsilon D(e^f/\avg{e^f})+O(\epsilon^2)$, the density in $x$ stays bounded, and the electrostatic energy is $O(\lambda^{-2})$ and tends to zero, while $b$ times the magnetic energy is $\frac{r\epsilon}{1-\epsilon}\,\frac12\avg{|\nabla f|^2}$. So for small $\epsilon$, and then large $s$, the released energy exceeds the field energy.

\subsection{The free energy of the pinched states (Proposition~\ref{prop:pinch})}\label{app:pinch}
Let the beams have the drift velocities $-u_1$ and $u_1/q$ and the density fractions $\frac1{1+q}$ and $\frac q{1+q}$, so $\Eg P^2=u_1^2/q$. For $0<r<1$ let $h(\vartheta)=(1-r^2)/|1-re^{i\vartheta}|^2=1+2\sum_{n\ge1}r^n\cos n\vartheta$, $\vartheta=kx$. Give the fast beam the density $h$ and the slow beam the density $1+q-qh$, relative to their means, with a Maxwellian of temperature $T$ in $w$. This is positive if $2qr<1-r$, and the total density is one, so there is no electric field. The free energy \eqref{eq:budget} of such a state is
\[
b\,\FE=\tfrac b2\avg{\lambda^2A'^2+A^2}-b\,u_1\avg{(h-1)A}+\tfrac q{1+q}\avg{h\ln h}+\tfrac1{1+q}\avg{(1+q-qh)\ln(1+q-qh)} .
\]
The $A$ that minimizes it solves $-\lambda^2A''+A=u_1(h-1)$, which is Amp\`ere's law. The integrals of the entropy follow from $\avg{h\ln|1-ae^{i\vartheta}|^2}=2\ln(1-ar)$ for $0\le a<1$, because $h$ is the Poisson kernel. With $1+q-qh=c\,|1-ae^{i\vartheta}|^2/|1-re^{i\vartheta}|^2$, where $a<1$ solves $(1+q)\,r\,(1+a^2)=a\,(1+r^2+2qr^2)$ and $c=(1+q)r/a$, one finds
\begin{equation}\label{eq:pinch}
b\,\FE=\frac1{1+q}\Big[q\ln\frac1{1-r^2}+\ln c+2q\ln\frac{1-r^2}{1-ar}\Big]-b\,u_1^2\sum_{n\ge1}\frac{r^{2n}}{1+n^2(k\lambda)^2} .
\end{equation}
For $q=\frac1{10}$ and $r=\frac45$ we have $a=\frac{10}{11}$ and $c=\frac{121}{125}$. With $b\,u_1^2=\frac9{100}$ and $(k\lambda)^2=\frac1{20}$ the first term is less than $0.11379$, and the first eight terms of the sum give more than $0.11849$. This proves the statement about the example.

For the first statement put $b\,u_1^2=qs$ and let $q\to0$ at fixed $r$. The entropy of the slow beam is $O(q^2)$, so $b\,\FE/q$ tends to $\ln\frac1{1-r^2}-s\sum r^{2n}/(1+n^2(k\lambda)^2)$. For $k\lambda\to0$ this tends to $\ln\frac1{1-r^2}-s\,r^2/(1-r^2)$, which is negative if $r$ is close enough to one. For electrons at rest and two opposite beams, each with the density fraction $\frac q2$, take the densities $h(\vartheta)$ and $h(\vartheta+\pi)$ for the beams. In the same limits $b\,\FE/q$ tends to the same expression with odd $n$ only in the sum, that is to $\ln\frac1{1-r^2}-s\,r^2/(1-r^4)$, which is also negative for $r$ close to one.\qed

\subsection{Small disturbances stay small (Proposition~\ref{prop:persist}(b))}\label{app:small-disturbances}
We write $A=a+f$ with $\avg f=0$, and put $\varsigma=\sup|f|$ and $\Phi(v)=\ln\avg{e^{b(vf-f^2/2)}}$. Since $\Eg P=0$, we have $b\,G[A]=-\frac b2a^2+\Eg\Phi(P-a)$. We need two bounds for $\Phi$. The first one is \eqref{eq:dropsquare} with $f$ in place of $A$:
\begin{equation}\label{eq:Phifar}
\Phi(v)\le\frac{b^2v^2}{2k^2}\avg{f'^2}\qquad\text{for every real }v .
\end{equation}
The second one keeps the square of $f$. Let $R>0$, $|v|\le R$ and $\varsigma\le1$. In what follows $C$ denotes constants that depend only on $b$, $R$ and $\Eg P^2$. The exponent $r=b(vf-\frac12f^2)$ satisfies $|r|\le C|f|$ and $r^2\le b^2v^2f^2+C|f|^3$, so $e^r\le1+r+\frac12b^2v^2f^2+C|f|^3$. We average this, and use $\avg f=0$ and $\ln y\le y-1$. The result is
\begin{equation}\label{eq:Phinear}
\Phi(v)\le\tfrac b2\,(b\,v^2-1)\avg{f^2}+C\varsigma\avg{f^2}\qquad\text{for }|v|\le R .
\end{equation}

Let first $|a|\le1$. Let $\tau(R)$ be the supremum over $|a|\le1$ of the average of $(P-a)^2$ over the part of $g$ with $|P-a|>R$. It tends to zero as $R\to\infty$, because $\Eg P^2<\infty$, and this part of $g$ has at most the mass $\tau(R)/R^2$. We use \eqref{eq:Phinear} where $|P-a|\le R$ and \eqref{eq:Phifar} elsewhere. Since $\Eg(P-a)^2=\Eg P^2+a^2$, we obtain
\[
b\,G[A]\le\tfrac b2\,(b\,\Eg P^2-1)\avg{f^2}+C\varsigma\avg{f^2}+\frac{b\,\tau(R)}{2R^2}\avg{f^2}+\frac{b^2\tau(R)}{2k^2}\avg{f'^2}-\tfrac b2\big(1-b\avg{f^2}\big)a^2 .
\]
If $|a|>1$, we use \eqref{eq:Phifar} for all $P$. Since $\Eg P^2+a^2\le(\Eg P^2+1)\,a^2$,
\[
b\,G[A]\le-\tfrac b2a^2\Big(1-\frac b{k^2}\,(\Eg P^2+1)\avg{f'^2}\Big),
\]
which is negative if the magnetic energy is small. Now $\avg{f^2}\le\avg{f'^2}/k^2$ and $\varsigma\le2\avg{f'^2}^{1/2}/k$. So there are constants $\mathcal M_0$ and $C'$, which depend also on $k$ and $\lambda$, such that
\[
G[A]\le\Big(1-\delta+\frac{(b+R^{-2})\,\tau(R)}{(k\lambda)^2}+C'\mathcal M^{1/2}\Big)\mathcal M\qquad\text{if }\mathcal M\le\mathcal M_0 .
\]
We choose first $R$ and then $\mathcal M_0$ such that the last two terms in the bracket are at most $\delta/4$ each. With \eqref{eq:free} and $\mathcal M\le\EM$ this gives $\frac\delta2\mathcal M\le \FE$. So if $\mathcal M\le\mathcal M_0$, then $\mathcal M\le2\FE/\delta$. Let $\eta=\min(\mathcal M_0,\delta\mathcal M_0/2)$. Then $2\FE/\delta<\mathcal M_0$. The magnetic energy $\mathcal M(t)$ is continuous, because the fields of a classical solution are continuously differentiable. It starts below $\mathcal M_0$, so it can never reach $\mathcal M_0$. Hence $\mathcal M\le2\FE/\delta$ at all times, and $\EM\le \FE+(1-\frac\delta2)\,\mathcal M\le2\FE/\delta$.\qed

\subsection{The inequality in the coordinate $\tau$ (Proposition~\ref{prop:tau})}\label{app:tau}
\begin{proof}[Proof of Proposition~\ref{prop:tau}]
We look at the difference of the two sides, slightly changed so that it has a minimum. At a minimum the derivative in every direction vanishes. We name one direction in which the derivative is negative unless $x$ is constant. So only constants can be minimizers, and for constants the inequality is clear.

We write everything in the coordinate $\tau$, and a dot is the derivative with respect to it. Since $\avg W_\tau=1/Z_0$, we have $\mathrm d\vartheta=(W/\avg W_\tau)\dd\tau$ and $\avg{x'^2}=\avg W_\tau\avg{\dot x^2/W}_\tau$. So the claim is $\Phi(x)\ge s\,\mathcal L(x)$ for all real $x\in H^1$ of the circle with coordinate $\tau$, where
\[
\Phi(x)=\ln\avg W_\tau+\tfrac\kappa2\,\avg W_\tau\avg{\dot x^2/W}_\tau .
\]

\emph{Step 1. A minimum.} Fix an integer $N\ge\max(1,s/\kappa)$, and let $\mathcal A$ multiply the $n$-th Fourier coefficient by $a_n=\min(|n|,N)$. By the assumption on $s$ and $\kappa$ for $n\le N$, and because $N\kappa\ge s$ for $n>N$,
\begin{equation}\label{eq:an}
a_n(1+\kappa n^2)\ge s\,n^2\qquad\text{for all integers }n\ge1 .
\end{equation}
The operator $1-\mathcal A/N$ multiplies the coefficients by $\max(1-|n|/N,0)$. It is the convolution with the Fej\'er kernel $\mathcal K$, which is nonnegative and has mean one. So for real $y$ and every nondecreasing function $f$
\begin{equation}\label{eq:monotone}
\avg{f(y)\,\mathcal Ay}=\tfrac N2\Avg{\!\Avg{\mathcal K(\vartheta-\bar\vartheta)\,\big(f(y)-f(\bar y)\big)(y-\bar y)}\!}\ge0 ,
\end{equation}
where the bar denotes an independent second point. Let $\mathcal L_N(x)=\frac12\avg{x\,\mathcal Ax}_\tau=\sum_{n\ge1}a_n|\hat x_n|^2$. We show that for all $\delta>0$ and every such $N$
\[
\Phi_\delta(x)=\Phi(x)-s\,\mathcal L_N(x)+\delta\avg{e^{x^2}-1}_\tau\ge0 .
\]
Then $\delta\to0$ and $N\to\infty$ prove the proposition. First, $\Phi_\delta$ has a minimum on $H^1$. Let $\Phi_\delta(x)\le C$. Since $\mathcal L_N(x)\le\frac N2\avg{x^2}_\tau$, the averages $\avg{e^{x^2}}_\tau$ and $\avg W_\tau\avg{\dot x^2/W}_\tau\ge\avg{|\dot x|}_\tau^2$ are bounded, because $\delta(e^r-1)-\frac{sN}2r$ is bounded from below for $r\ge0$, also with $\frac\delta2$ in place of $\delta$, and the other terms are not negative. So the oscillation of $x$ is bounded, then $\sup|x|$, and then $\avg{\dot x^2}_\tau$. Hence a minimizing sequence has a subsequence that converges weakly in $H^1$ and uniformly. The first term of $\Phi$, $\mathcal L_N$ and the last term are continuous under this convergence, and the second term of $\Phi$ is lower semicontinuous.

\emph{Step 2. A derivative.} Let $x$ be a minimizer and suppose that it is not constant. Let $\vartheta$ be the coordinate with $\mathrm d\vartheta=(W/\avg W_\tau)\dd\tau$. From now on primes and averages without index belong to $\vartheta$. Let $\beta=1+\frac\kappa2\avg{x'^2}>1$ and
\[
y=\int_0^xe^{r^2/4}\dd r,\qquad Y=x\,e^{x^2/4},\qquad\phi=-e^{x^2/4}\,\psi
\]
with a function $\psi\in H^1$. We change $x$ to $x+h\phi$ at fixed $\tau$. At $h=0$
\[
\tfrac{\mathrm d}{\mathrm dh}\ln\avg W_\tau=\avg{x\phi},\qquad
\tfrac{\mathrm d}{\mathrm dh}\big(\avg W_\tau\avg{\dot x^2/W}_\tau\big)=\avg{x'^2}\avg{x\phi}+\avg{2x'\phi'-x\,x'^2\phi} ,
\]
and $\phi'=-e^{x^2/4}(\psi'+\frac12x\,x'\psi)$, so that $2x'\phi'-x\,x'^2\phi=-2e^{x^2/4}x'\psi'=-2y'\psi'$. Hence
\begin{equation}\label{eq:dPhi}
\tfrac{\mathrm d}{\mathrm dh}\Phi(x+h\phi)\big|_{h=0}=-\beta\avg{Y\psi}-\kappa\avg{y'\psi'} .
\end{equation}
For $\mathcal L_N$ we have, because $a_n\le|n|$,
\[
\Big|\tfrac{\mathrm d}{\mathrm dh}\mathcal L_N\Big|^2=\avg{\phi\,\mathcal Ax}_\tau^2\le\avg{\phi^2}_\tau\avg{\dot x^2}_\tau=\avg W_\tau\avg{\psi^2}\cdot\frac{\avg{W x'^2}}{\avg W_\tau}=\avg{\psi^2}\avg{y'^2} .
\]
The derivative of the last term of $\Phi_\delta$ is $\delta\avg{2x\,e^{x^2}\phi}_\tau=-2\delta\avg W_\tau\avg{x\,e^{3x^2/4}\psi}$.

\emph{Step 3. The direction.} Take $\psi=\mathcal Ay$ with $\mathcal A$ in the coordinate $\vartheta$. The functions $x\,e^{3x^2/4}$ and $Y-y$ are nondecreasing functions of $x$, and so of $y$; for the second one, $\frac{\mathrm d}{\mathrm dx}(Y-y)=\frac{x^2}2e^{x^2/4}$. By \eqref{eq:monotone} the derivative of the last term is not positive, and $\avg{Y\psi}\ge\avg{y\psi}$. With the Fourier coefficients $\hat y_n$ of $y$ in $\vartheta$, $\avg{\psi^2}\le\avg{y'^2}$ and \eqref{eq:an},
\[
\tfrac{\mathrm d}{\mathrm dh}\Phi_\delta(x+h\phi)\big|_{h=0}\le-2\sum_{n\ge1}a_n(\beta+\kappa n^2)|\hat y_n|^2+2s\sum_{n\ge1}n^2|\hat y_n|^2\le-2(\beta-1)\sum_{n\ge1}a_n|\hat y_n|^2<0 .
\]
So $x$ is not a minimizer. Hence every minimizer is a constant $c$, and there $\Phi_\delta(c)=\frac{c^2}2+\delta(e^{c^2}-1)$ is not negative.
\end{proof}

\subsection{The barrier \eqref{eq:barrier}}\label{app:barrier}
The maximum in \eqref{eq:F} is attained for every $g$ with mean zero and finite second moment. Indeed, let $A=a+f$ with $\avg f=0$. If $\mathcal M_A\le\mathcal M$, then $|f|\le C$ with a constant that depends on $\mathcal M$, and $PA-\frac12A^2\le Pa-\frac12a^2+C|P-a|$. Since $\Eg P=0$, $G[A]\le-\frac12a^2+C\,\Eg|P-a|$, which tends to $-\infty$ as $|a|\to\infty$. So $a$ is bounded along a maximizing sequence, a subsequence converges uniformly, the limit satisfies $\mathcal M_A\le\mathcal M$, and $G$ is continuous under uniform convergence: $|G[A]-G[\tilde A]|\le(\Eg|P|+L)\sup|A-\tilde A|$ if $|A|,|\tilde A|\le L$, because this bounds the difference of the exponents. (At a prescribed magnetic energy there may be no maximum, because a ripple of very short wavelength adds magnetic energy and hardly changes $G$. For example, if all electrons have $P=0$, then $G[A]<0$ for every $A\ne0$, but $G$ tends to zero for $A=\frac{2\sqrt{\mathcal M}}{\lambda kN}\cos Nkx$ as $N\to\infty$, at the fixed magnetic energy $\mathcal M$.)

\begin{proof}[Proof of \eqref{eq:barrier}]
Let $b=1$, $\vartheta=kx$, and let the prime be the derivative with respect to $\vartheta$. Write $A=a+f$, $\avg f=0$, $S=\avg{f^2}$ and $D=\avg{f'^2}$. The magnetic energy is $D/40$, so $D\le D_1:=0.028$, and $|f|\le\pi\sqrt{D/3}<0.31$. Since $\Eg P=0$, $G[A]=-\frac{a^2}2+\Eg\ln\avg{e^{(P-a)f-f^2/2}}$. By \eqref{eq:LM} this is at most $-\frac{a^2}2+\frac12(\frac9{10}+a^2)D$, which is negative for $|a|\ge0.17$. So let $|a|\le0.17$. The fast beam has the fraction $q=\frac1{11}$. Use $\ln X\le X-1$ for the average $X$ that belongs to the slow beam and $\ln X\le e^{-4S}X-1+4S$ for the fast one, and let $\Psi=q\,e^{-4S}\psi_3+(1-q)\,\psi_{-0.3}$ with $\psi_v(r)=e^{vr-r^2/2}$. Then
\[
G[A]\le-\tfrac{a^2}2+\avg{e^{-af}\,\Psi(f)}-1+4qS .
\]
For $|r|\le0.31$, $|\Psi(r)-\Psi(0)|\le0.029\,|r|+0.24\,r^2$, and $\avg f=0$. So the terms with $a$ add up to at most $-\frac{a^2}2+0.53\,a^2S+0.11\,|a|S\le0.007\,S^2$. For $|r|\le0.31$ also
\[
q\,\psi_3+(1-q)\,\psi_{-0.3}\le1-0.05\,r^2+0.405\,r^3+0.212\,r^4,\qquad\psi_3\ge1+3r+4r^2+3r^3 .
\]
Up to $r^3$ these are the exact Taylor coefficients: for the mixture they are $\Eg P=0$, $\frac12(\Eg P^2-1)=-\frac1{20}$ and $\frac16\Eg P^3=\frac{81}{200}$.
With $\mu=q\,(1-e^{-4S})$ and $q\,(4S-1+e^{-4S})\le8qS^2$ this gives
\[
G[A]\le-(0.05+4\mu)S+(0.405-3\mu)\avg{f^3}+0.212\avg{f^4}+8qS^2+0.007\,S^2 .
\]
Here $\avg{f^4}\le\frac{\pi^2}3DS$, and $\avg{f^3}\le\sqrt{\frac32}\,S\sqrt{D-S}$: with the Fourier coefficients $\hat f_n$ and $s_n=\sum_{j+l=n;\,j,l\ge1}\hat f_j\hat f_l$, a sum of $n-1$ terms,
\[
\avg{f^3}=6\,\mathrm{Re}\sum_{n\ge2}s_n\overline{\hat f_n}\le6\Big(\sum_{n\ge2}(n^2-1)|\hat f_n|^2\Big)^{1/2}\Big(\sum_{n\ge2}\frac{|s_n|^2}{n^2-1}\Big)^{1/2}\le6\Big(\frac{D-S}2\Big)^{1/2}\Big(\frac13\cdot\frac{S^2}4\Big)^{1/2} .
\]
The bound increases with $D$, because $3\mu<0.405$. At $D=D_1$ it is an explicit function of $S\in[0,D_1]$, and its maximum is less than $2.8\cdot10^{-4}$. This maximum and the numerical constants above were verified with interval arithmetic, by a second program that is published with this paper (Appendix~\ref{app:numerics}). It uses only $+,-,\times,/$, integer powers and the square root from the interval arithmetic of the library mpmath, which round outwards; the exponential function is computed from its Taylor series with a bound of the remainder.
\end{proof}

\emph{The numerical barrier.} A numerical search for the maximum in \eqref{eq:F} suggests a higher barrier: $\FE_*$ rises to $8.5\cdot10^{-4}\,T$ at $\mathcal M=1.7\cdot10^{-3}\,T$ and then falls to negative values. A search can miss a better potential, so it gives estimates from above. As a second method we searched for the solutions of the Euler--Lagrange equation of this maximum, which is Newton's equation in one dimension, with one maximum and one minimum per period. Besides the constants only these matter, because an even decreasing rearrangement of $A$ keeps $G[A]$ and does not raise the magnetic energy (P\'olya and Szeg\H o; see~\cite{Baernstein2019}). The solutions that we found form one family, none of them has a magnetic energy below $4.0\cdot10^{-4}\,T$, and they give the same curve. The search does not prove that there are no others.

\subsection{States of small amplitude near the linear threshold}\label{app:small}

Let $g$ have mean zero and bounded support, and let $s=b\,\Eg P^2>1$, $\mu_3=b^{3/2}\,\Eg P^3$ and $\mu_4=b^2\,\Eg P^4$. We construct neutral states of small amplitude $\alpha$, without electric field, whose free energy at $(k\lambda)^2=s-1$ is
\begin{equation}\label{eq:smallbudget}
\FE=\frac{\alpha^4}{64\,b}\Big[\mu_4+s^2-\frac{\mu_3^2}{3\,(s-1)}\Big]+O(\alpha^6) .
\end{equation}
It is negative for small $\alpha\ne0$ if
\begin{equation}\label{eq:subcrit}
\mu_3^2>3\,(s-1)\,\big(\mu_4+s^2\big) .
\end{equation}
Since the free energy is continuous in $k$, there are under this condition also states of negative free energy for $(k\lambda)^2$ slightly larger than $s-1$, where no mode grows. In a family of distributions with bounded $\mu_4$ and with $|\mu_3|$ bounded away from zero, \eqref{eq:subcrit} holds as soon as $s-1$ is small enough. By Theorem~\ref{thm:cold} this is only possible with some $|u|<(T-T_\parallel)^{1/2}$.

\emph{Theorem~\ref{thm:allg}(c) for $1<s<\frac32$.} Let $b=1$, and take beams with the velocities $-u_1$ and $u_2=s/u_1$ and mean zero. With $d=u_2-u_1$ we have $\Eg P^2=s$, $\mu_3=sd$ and $\mu_4=s(d^2+s)$. So \eqref{eq:subcrit} says $(3-2s)\,d^2>6s(s-1)$, which holds if $u_1$ is small. Then there are states of negative free energy for some $(k\lambda)^2>s-1$, as shown above.

\emph{Proof of \eqref{eq:smallbudget}.} Let $b=1$, $(k\lambda)^2=s-1$ and $c_n=\cos nkx$. With a number $\beta$ that we choose below, let
\[
r_P=1+\alpha P\,c_1+\alpha^2g_P\,c_2,\qquad g_P=\beta P+\tfrac14(P^2-s) .
\]
Since $g$ has bounded support, $r_P$ is positive for small $\alpha$. We take for $\rho_P$ the Maxwellian of temperature $T$ in $w$ times $r_P$. Then $\avg{r_P}=1$, and $\Eg r_P=1$ because $\Eg P=0$ and $\Eg P^2=s$. So the state is admissible and neutral, and we give it no electric field.

\emph{The field.} Let $J=\Eg[P\,r_P]$. By \eqref{eq:budget} the free energy of this state with a potential $A$ is
\[
\FE=\tfrac12\avg{\lambda^2A'^2+A^2}-\avg{JA}+\Eg\avg{r_P\ln r_P},\qquad
J=\alpha s\,c_1+\alpha^2\big(\beta s+\tfrac14\mu_3\big)\,c_2 .
\]
We choose the $A$ that minimizes $\FE$. It solves $-\lambda^2A''+A=J$, which is Amp\`ere's law. The operator on the left multiplies $c_1$ by $1+(k\lambda)^2=s$ and $c_2$ by $1+4(k\lambda)^2=4s-3$. So the terms with $A$ add up to
\[
-\tfrac12\avg{JA}=-\frac{\alpha^2s}4-\frac{\alpha^4}{4\,(4s-3)}\big(\beta s+\tfrac14\mu_3\big)^2 .
\]

\emph{The entropy.} With $e_P=r_P-1$ we have $\avg{r_P\ln r_P}=\avg{\frac12e_P^2-\frac16e_P^3+\frac1{12}e_P^4}+O(\alpha^5)$, uniformly on the support of $g$. The averages that we need are $\avg{c_1^2}=\avg{c_2^2}=\frac12$, $\avg{c_1^2c_2}=\frac14$ and $\avg{c_1^4}=\frac38$, while $\avg{c_1c_2}=\avg{c_1^3}=0$. Hence
\[
\Eg\avg{r_P\ln r_P}=\frac{\alpha^2s}4+\alpha^4\Big[\tfrac14\,\Eg g_P^2-\tfrac18\,\Eg[P^2g_P]+\tfrac1{32}\,\mu_4\Big]+O(\alpha^5),
\]
\[
\Eg g_P^2=\beta^2s+\tfrac12\beta\mu_3+\tfrac1{16}(\mu_4-s^2),\qquad\Eg[P^2g_P]=\beta\mu_3+\tfrac14(\mu_4-s^2) .
\]

\emph{The sum.} The terms of order $\alpha^2$ cancel. If we replace $\alpha$ by $-\alpha$, the state is shifted by half a wavelength and $\FE$ does not change, so there are no odd powers of $\alpha$. We obtain
\[
\FE=\alpha^4\Big[\frac{\mu_4+s^2}{64}+\frac{\beta^2s}4-\frac{\big(\beta s+\frac14\mu_3\big)^2}{4\,(4s-3)}\Big]+O(\alpha^6) .
\]
The coefficient of $\beta^2$ in the bracket is $\frac{3s(s-1)}{4(4s-3)}>0$, and the bracket is smallest at $\beta=\frac{\mu_3}{12\,(s-1)}$. There $\beta s+\frac14\mu_3=(4s-3)\,\beta$, and the last two terms add up to
\[
\tfrac14\beta^2\big(s-(4s-3)\big)=-\tfrac34\,(s-1)\,\beta^2=-\frac{\mu_3^2}{192\,(s-1)} .
\]
This proves \eqref{eq:smallbudget}.

\subsection{The ceiling (Corollary~\ref{cor:finite} and Proposition~\ref{prop:ceiling})}\label{app:ceiling}
We first show that $U(\FE)/\FE$ tends to the factor of Theorem~\ref{thm:one} as $\FE\to0$. Let $A=a\cos kx$ with $|a|\le1$. There is a constant $C$ with $\big|\ln\avg{Z(P-A)/Z(P)}\big|\le C(1+P^2)\,a^2$ for every $P$, and in the relativistic case even $\le C\,a^2$, because $|v_z|<1$. We expand at each $P$ and use dominated convergence, and find $G[A]=\frac b4\avg{u^2}_\nu\,a^2+o(a^2)$ as $a\to0$. So
\[
\tfrac{\lambda^2}2\avg{A'^2}-G[A]=\tfrac14\big((k\lambda)^2-b\avg{u^2}_\nu\big)\,a^2+o(a^2) .
\]
The left side is continuous in $a$. Hence for every small $\FE>0$ there is an $a>0$ for which it equals $\FE$, and $a\to0$ as $\FE\to0$. For this potential $U(\FE)\ge \FE+G[A]=\frac{\lambda^2}2\avg{A'^2}$, and the quotient of $\frac{\lambda^2}2\avg{A'^2}$ and $\FE$ tends to the factor of Theorem~\ref{thm:one}.\qed

\begin{proof}[Proof of Proposition~\ref{prop:ceiling}]
For a bounded potential $A$ let $Q(P)=\avg{e^{b(PA-A^2/2)}}$ and
\[
n_A(a)=e^{-ba^2/2}\int\frac{e^{bPa}}{Q(P)}\,g(\mathrm dP),
\]
so $n_A(A(x))$ is the density in $x$ of the state $\rho^*_P$ of Proposition~\ref{prop:free}. Let $L=\sup|A|$ and let $\sigma^2>1/b$ be the variance of the Gaussian $g$. Since $e^{-bL|P|-bL^2/2}\le Q(P)\le e^{bL|P|}$, the integral converges locally uniformly for complex $a$, so $n_A$ is analytic. It is not constant, because $\ln n_A(a)\ge\frac12(b^2\sigma^2-b)\,a^2-C(1+|a|)\to\infty$ as $a\to\infty$. The supremum in \eqref{eq:ceiling} is attained. The potentials allowed there are bounded in $H^1$: $\avg{A'^2}$ is bounded by the last inequality in \eqref{eq:ceiling}, and $G[A]\to-\infty$ if the mean of $A$ grows and $\avg{A'^2}$ is bounded. So a maximizing sequence has a subsequence that converges weakly in $H^1$ and uniformly. $G$ is continuous under this convergence, as shown in Appendix~\ref{app:barrier}, and $\avg{A'^2}$ is lower semicontinuous, so the limit is allowed and is a maximizer. Let $A$ be any maximizer. It is not constant, since $G[A]\le0$ for constants and $G[A]>0$ for small cosines. If $\frac{\lambda^2}2\avg{A'^2}<\FE+G[A]$, the first variation $\avg{h\,n_A'(A)}/b$ of $G$ would vanish for all $h$, so $n_A'$ would vanish on the range of $A$, an interval, and $n_A$ would be constant. Hence $\frac{\lambda^2}2\avg{A'^2}=U(\FE)$. Now suppose that states, at any times, of solutions with free energy $\FE$ have energies $\EM\to U(\FE)$. Their potentials are allowed in \eqref{eq:ceiling}, so as before a subsequence converges uniformly, to a maximizer $A$. Since its magnetic energy is already $U(\FE)$, the electric energies tend to zero. By Proposition~\ref{prop:free} also $\mathcal D\to0$, so the distance in $L^1$ between each density and that of the state $\rho_P^*$ with the same potential tends to zero. The latter tends to $n_A(A(x))$, by dominated convergence. The electric energies tend to zero, so by Poisson's equation the densities tend to one as distributions. Hence $n_A(A(x))=1$ for all $x$, which is impossible for the same reason as before.
\end{proof}

\section{Numerical methods and accuracy}\label{app:numerics}

\paragraph{Codes.} We solved the nonrelativistic Vlasov--Maxwell equations, with displacement current, with the three codes of Table~\ref{tab:codes}. The speed of light is $5$ thermal velocities.

The \emph{grid code} works in phase space and in double precision. It represents the distribution of $P$ by streams at Gauss--Hermite nodes, so $g$ is conserved exactly. Each stream is advanced, as in the multi-stream model of~\cite{Inglebert2012}, by symmetric splitting with spectral shifts in $x$ and $w$, and the longitudinal electric field is computed from the density at every step. Its spatial mean stays zero, because the initial states of these runs are symmetric under $(x,w)\to(-x,-w)$. At each shift in $w$ the highest velocity frequencies are damped, by the factor $\exp(-36\,(\varkappa/\varkappa_{\max})^{24})$ in one dimension and with the exponent $16$ in two. The filter removes structure finer than the grid. It does not conserve entropy or positivity exactly. The free energy $\FE$ is computed from the initial state, and the energy error in Table~\ref{tab:checks} is a diagnostic that does not measure every effect of the filter on the currents; for these we rely on refined grids and on the other two codes.

The \emph{particle code} and the \emph{Hermite code} are one-dimensional and were written separately. Both work in ordinary velocities and do not use the canonical momentum, so its conservation is a test. The particle code uses a Boris push and quadratic particle shapes. The Hermite code expands the density in Hermite functions of the velocity and uses fourth-order Runge--Kutta steps. It keeps the Fourier modes below one third of the number of points in $x$, and it damps the upper half of the velocity modes in $v_x$ and in $v_z$, with a rate that rises smoothly from zero to $20\,\omega_p$ at the last one, to absorb the fine structure made by free streaming.

\begin{table}[ht]
\centering
\caption{Codes and settings. Ranges of $w$ are in thermal velocities, time steps in $\omega_p^{-1}$.}\label{tab:codes}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}l@{}}
\toprule
Code and use & Space & Momentum or velocity & Step\\
\midrule
Grid, 1D & $48$ points & $1152$ points in $w$ ($|w|<9$), $36$ streams & $0.05$\\
Grid, 2D & $24^2$ points & $64^2$ points in $w$ ($|w|<12$), $12$ streams & $0.1$\\
Particles, 1D & $64$ or $128$ cells, field and source modes up to $12$ & $4$ to $34$ million weighted particles & $0.02$ to $0.04$\\
Hermite, 1D & $12$ to $48$ points & $192$ to $6500$ modes in $v_x$, $10$ to $72$ in $v_z$ & $0.01$ to $0.04$\\
\midrule
\multicolumn{4}{@{}l}{Two unequal cold beams}\\
Grid & $96$ points & $1536$ points in $w$ & $0.05$\\
Grid, coarser & $48$ points & $768$ points in $w$ & $0.1$\\
Particles & $512$ cells, field modes up to $32$ & $4$ million particles & $0.05$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Initial states and output.} All runs except the magnetic seeds and the two unequal cold beams start with $A=0$. Plasma disturbances have $p_P(x)\propto\exp(\alpha P\,\psi(x))$ and the undisturbed Maxwellian in $w$, with $\psi=\cos k_1x$ or $\cos k_1x+\cos k_2y$: $\alpha=0.001$ for the weak seeds in one dimension, and $0.05$ (weak) or $0.5$ (strong) in two. The field kick starts from the uniform plasma with $\partial_tA=\psi$. We report the largest \emph{magnetic} energy, because it is the part that the instability feeds. The bounds hold for the total field energy, and so for the magnetic part. In two dimensions $\mathcal N$ is computed with the momentum nodes of the run. The peaks are short crests of light waves, so all peaks are taken over all steps.

\paragraph{Accuracy.} Table~\ref{tab:checks} collects the comparisons and the energy errors. For stronger disturbances in one dimension, at $\xi=1.15$, the grid code on a refined grid gives the peaks $1.883\,\mathcal N$ and $1.492\,\mathcal N$ for $\alpha=0.1$ and $0.5$, and $0.619\,\mathcal N$ for the field kick. The particle code and the Hermite code agree with these values within $0.1\,\%$; the Hermite code is limited to early times at the two larger amplitudes. In the four stable two-dimensional runs of Table~\ref{tab:sims} the largest total field energy also stays within the bound; it uses at most $0.30$ of it. In two dimensions particle number is conserved to $10^{-12}$.

\begin{table}[ht]
\centering
\caption{Comparisons and errors. The settings in brackets are the numbers of points in $x$ and in $w$, the number of streams, and the time step.}\label{tab:checks}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.60\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Comparison & Result\\
\midrule
Grid code, 1D, coarser grid ($32$, $768$, $24$, $0.1$) & peaks change by at most $2\,\%$\\
Grid code, 2D, finer grid ($32^2$, $80^2$, $16$, $0.05$): strong plasma disturbance at $\xi=1.15$, square and 1.6:1 box, to $t=60\,\omega_p^{-1}$ (peaks at $t=2.1$ and $1.7\,\omega_p^{-1}$) & peaks change by less than $0.4\,\%$\\
Hermite code and linear dispersion relation, growth rates at $\xi=0.50$ and $0.85$ & agree to better than $0.1\,\%$\\
Weak seed at $\xi=1.15$, Hermite code and grid code & $1.907$ and $1.905$\\
Two unequal cold beams, grid code and particle code, magnetic energy at the common output times (every $10\,\omega_p^{-1}$) & differ by at most $1\,\%$ of the peak\\
The same, means from $t=450$ to $600\,\omega_p^{-1}$ & differ by at most $0.4\,\%$\\
\midrule
Error in total energy & Largest value\\
\midrule
Grid code, 1D, runs of Table~\ref{tab:sims} (coarser grid) & $0.06\,\%$ ($0.21\,\%$) of the peak magnetic energy\\
Grid code, 2D, unstable runs (stable runs) & $0.31\,\%$ ($0.5\,\%$) of the peak magnetic energy\\
Hermite code, runs of Table~\ref{tab:sharp} & below $10^{-4}$ of $\FE$\\
Particle code (magnetic seeds) & $0.09\,\%$ ($0.12\,\%$) of $\FE$\\
Two unequal cold beams (coarser grid) & $0.1\,\%$ ($0.4\,\%$) of $|\FE|$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Initial states that reach the bound.} Table~\ref{tab:sharp} shows nonlinear runs from the states constructed in the proof of Theorem~\ref{thm:sharp}, in the positive form $\rho_P(0)\propto\rho_P^0e^{\epsilon y}$ of Appendix~\ref{app:limit} and with their exact entropy in $\FE$. For the smallest one at $\xi=1.15$ two resolutions ($5000$ and $6500$ Hermite modes in $v_x$, steps $0.015$ and $0.01\,\omega_p^{-1}$) both give $0.9998$ of the bound. These states have fine structure in velocity. In the two-dimensional run of Section~\ref{sec:sims} at $\xi=2$, with a state of size $0.01$ that uses $0.986$ of the bound, the energy is read at every step within $0.6\,\omega_p^{-1}$ of the crest that linear theory predicts.

\begin{table}[ht]
\centering
\caption{Peak magnetic energy in nonlinear runs from the optimal initial states of Theorem~\ref{thm:sharp}. ``Size'' is the amplitude of $A$ that linear theory reaches, in thermal momenta. Size $1.0$ is from the particle code, the rest from the Hermite code.}\label{tab:sharp}
\begin{tabular}{@{}lcccc@{}}
\toprule
$\xi$ & Size & Peak$/\mathcal N$ & Bound $\xi/(\xi-1)$ & Used\\
\midrule
2.00 & 0.001 & 1.9999 & 2 & 0.9999\\
2.00 & 0.1 & 1.9042 & 2 & 0.9521\\
2.00 & 1.0 & 0.8694 & 2 & 0.4347\\
1.30 & 0.0003 & 4.3328 & 4.3333 & 0.9999\\
1.30 & 0.01 & 3.9313 & 4.3333 & 0.9072\\
1.15 & 0.0001 & 7.6651 & 7.6667 & 0.9998\\
1.15 & 0.001 & 7.5088 & 7.6667 & 0.9794\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The ceiling and optimized initial states (Figure~\ref{fig:use}, Open Question 3).} The values of $U(\FE)$ come from two separate programs, one by constrained optimization over Fourier series and one from the Euler equation, which agree within $10^{-4}$. Apart from rounding and quadrature errors they can only be too low. The ratio $U(\FE)/\FE$ falls over the range of $\FE$ that we examined. At $\xi=2$ and $\FE=0.0025$, $0.0222$ and $0.219$ (in units of $T$ per electron) it is $1.982$, $1.867$ and $1.457$. The best initial states that we found by optimization reach $1.979$, $1.858$ and $1.454$, and the particle code gives $1.975$, $1.855$ and $1.453$ from the same states. On the refined grid all of our best initial states at $\xi=2$ reach at least $99.4\,\%$ of the computed $U(\FE)$. Closer to the threshold the best initial states reach $88\,\%$ and $92\,\%$ of it at $\xi=1.3$ ($\FE=0.0025$ and $0.022$), and $85\,\%$ and $99.9\,\%$ at $\xi=1.15$ ($\FE=0.022$ and $0.22$). If the initial state may hold a magnetic field, every state can serve; at the values of $\FE$ in Figure~\ref{fig:use} we found states whose field energy is at least $98.9\,\%$ of the computed $U(\FE)$. These percentages are estimates, because the computed $U(\FE)$ is not proved to be an upper bound.

The optimization is gradient-based (L-BFGS) and works through a differentiable version of the grid code. It varies Fourier modes up to $5$ in $x$ and the lower half of the velocity frequencies. The results in Figure~\ref{fig:use} are evaluated on a grid refined twofold, and the particle code agrees with them within $0.3\,\%$. This grid code damps the highest velocity frequencies as above, with the exponent $16$, and reads the energy at its end time. Poisson's equation does not determine the spatial mean of $E_x$, and the searches kept it at zero. We then repeated every run from the states that they found on the refined grid, with the mean evolved by the mean current, which changes the results of Figure~\ref{fig:use} by less than $10^{-8}$. The particle code evolves the mean in the same way, and the Hermite code evolves all of $E_x$ with the current. In the runs of Figure~\ref{fig:use} the mean, which is initially zero, stays below $2\cdot10^{-4}$ in units of $T^{1/2}\omega_p$, and its energy below $10^{-7}$ of $\FE$.

\paragraph{Magnetic seeds.} Four runs of the particle code to $t=60\,\omega_p^{-1}$ start from uniform beams and a field $A_0=a\cos k_1x$ that satisfies the condition of Theorem~\ref{thm:one}(b): the bi-Maxwellian with $b\avg{A_0^2}=0.25$ and $0.5$ at $\xi=2$ and $0.15$ at $\xi=1.3$, and two equal beams with $bu^2=1$ and $b\avg{A_0^2}=0.5$ at $\xi=2$. A fifth run has a stronger seed that violates the condition, $b\avg{A_0^2}=2$ at $\xi=2$ for the bi-Maxwellian (results in Section~\ref{sec:sims}).

\paragraph{Two unequal cold beams.} The runs go to $t=600\,\omega_p^{-1}$, and to $t=1500\,\omega_p^{-1}$ on the coarser grid. They start from the potential $aA_1$ of Section~\ref{sec:sims} and the beam densities of least free energy for it at uniform total density. At $a=0.1$ the free energy is $3.9\cdot10^{-4}\,T$ and the magnetic energy $3.8\cdot10^{-4}\,T$.

The dashed curve in Figure~\ref{fig:beams} holds for every speed of light. In the solid one $-G[A]$ is replaced by the least free energy, without the magnetic part, of all states with the potential $A$; this includes their electrostatic energy, for the speed of light of the runs ($5$ thermal velocities). Between the uniform plasma and the magnetized states the two curves have a maximum, which we call the barrier.

At $a=0.4$ the free energy, $8.36\cdot10^{-4}\,T$, is positive but $2\,\%$ below the numerical barrier, $8.53\cdot10^{-4}\,T$, and the run starts on the far side: the magnetic energy stays between $0.0053\,T$ and $0.0068\,T$. On the coarser grid the runs with $a\ge0.4$ keep their field to the end. At $a=0.2$ and $0.3$ the free energy is above the barrier, and the field loses about half and a quarter of its energy. A run with $a=0.25$, with the particle code only, starts beyond the barrier, at $0.0024\,T$; from $t=450$ to $600\,\omega_p^{-1}$ its magnetic energy varies about a mean of $0.0015\,T$, below the barrier, which it still passes at times.

The run of Section~\ref{sec:sims} that starts without any field crosses the barrier in the other direction, in the time average. The averages from $t=450$ to $600\,\omega_p^{-1}$ on the finer grid and in the particle code give the same magnetic energy, $0.0025\,T$.

\paragraph{Programs.} The two interval-arithmetic programs are published with this paper, in the folder \texttt{programs} of its public repository: one for Theorem~\ref{thm:relbox}(b) and one for the barrier \eqref{eq:barrier}. The simulation programs and their logs are not published.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}